\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,margin=1.05in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath,graphicx,booktabs,microtype,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{12384E}
\definecolor{teal}{HTML}{03695C}
\hypersetup{pdftitle={Optimal one-pass prediction in Gaussian multi-index models},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=teal,linkcolor=ink,urlcolor=teal}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\Law}{\mathcal L}
\newcommand{\1}{\mathbf 1}
\newcommand{\cH}{\mathcal H}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\dd}{\mathrm{d}}

\newcommand{\su}[1]{\langle #1\rangle}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\fin}{\hfill\ensuremath{\blacksquare}\par}
\allowdisplaybreaks[1]
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ess}{\operatorname{ess\,span}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\HH}{\mathsf{He}}

\title{\bfseries Optimal one-pass prediction in Gaussian multi-index models}
\author{Joshua Nunley}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A learner processes independent Gaussian rows once and retains $B$ bits between rows.
Training responses depend on a fixed number of unknown orthogonal projections.
At a fixed sample-to-dimension ratio and $B=o(d^2)$, we characterize the optimal
risk for every bounded loss on finitely many fresh projections. The result compares
experiments. A revealed mixture of Gaussian observations simulates the reader of
any learner in joint total variation, and a one-pass learner attains each component.
The available precision increments depend on the observation channel and a trace
budget of $2B/(d\log_2 d)$. This gives a sharp memory threshold for one state to
serve all prediction tasks. It also determines the optimal questions for a binary
sensor and the optimal use of a limited supply of sign labels. For real phase
retrieval with more than half as many examples as dimensions in the limit,
weak recovery requires and admits memory of order $d^2$ bits.
\end{abstract}

\section{Introduction}
A learner receives $d$ exact linear equations in $d$ unknowns, one at a time.
After the last equation it must predict the answer on a fresh row. A learner
that keeps the whole system can solve it almost surely. A learner with
subquadratic memory has mean squared prediction error at least $1/e$ in the
limit, even if it can use unlimited computation on each incoming equation.

More precisely, the unknown vector $\theta$ is uniform on the sphere of radius
$\sqrt d$, the rows $g$ are independent $\N(0,I_d/d)$, and the labels are
$y=g^\top\theta$. If $n/d\to T\in(0,\infty)$ and $B=o(d^2)$ bits persist
between rows, the optimal mean squared error is
\begin{equation}\label{eq:opening}
  \exp\!\left(-T\min\!\left\{1,\frac{2B}{d\log_2 d}\right\}\right)+o(1).
\end{equation}
This is both the normalized estimation error and the prediction error. The
conditional mean of the fresh answer is the dot product of the fresh row
and the conditional mean of $\theta$ given the state and public randomness.

Why does the logarithm appear? Consider the update
$z\leftarrow z+g(y-g^\top z)$ starting from zero. The entries of $z$ become
order one, while a typical change in each entry is of order $1/\sqrt d$.
Resolving those changes costs about $\tfrac12\log_2 d$ bits per entry. Call
$d\log_2 d/2$ bits a \emph{vector unit}. Below one unit, the exponent in
\eqref{eq:opening} scales with the fraction available. At one unit the
learner already matches the limiting error of the unrounded update.
The hard direction of this assertion is the bound on \emph{every} way of
encoding the past. In particular, the learner can store selected equations,
retain higher moments or replace its representation at every step.

\subsection{From a single error to a prediction experiment}
Suppose now that the learner is told only the magnitude of each answer.
Even a positive limiting correlation with the signal, up to sign, is
impossible with subquadratic memory at any fixed $T$. At $T>1/2$,
quadratic memory suffices. The upper bound uses finite indices into
public lists of Gaussian rows. Its search time can be exponential.
Theorem~\ref{th:phase} determines the order of memory in bits and leaves
the best constant open.

Both examples fit a model with $r$ unknown orthogonal signals and a
known response channel acting on the $r$ clean projections of each row.
The learner can be allowed to select the channel after seeing the row,
subject to quotas. The reader sees the final state, public randomness and
a fixed number of independent fresh rows. Its task can be specified after
training. Which tasks can it perform, and can one state be best for all of them?

Theorem~\ref{th:decision} replaces the learner's data by a Gaussian experiment.
For a single fresh row with clean projections $X\sim\N(0,I_r)$, the
experiment reveals a covariance $P$ chosen independently of $X$, then gives
a noisy observation whose posterior error covariance is $P$. The same $P$
applies to all the test rows. Its possible values are the endpoints of a
control problem in $r$ dimensions. The observation is rich enough to simulate
the actual reader data jointly with the clean test projections, with error
vanishing in total variation. Conversely, a learner can produce each fixed
endpoint. Consequently the comparison holds simultaneously for bounded
losses. It concerns the specified prior and fresh Gaussian rows. An
arbitrary probe chosen after training is outside the comparison.

The precision updates depend on two quantities. Given a current prediction, the learner can
correct it by the conditional mean of the missing projection given the
response. The covariance of the resulting score measures how much precision
could be gained. A matrix with eigenvalues between zero and one selects how
much of that gain to keep in each direction. Its trace cannot exceed the
number of vector units. When the sensor uses the current row, one averages
the score information over its choices \emph{before} applying this trace
constraint. Section~\ref{sec:experiment} makes this prescription precise.

\subsection{Consequences and proof outline}
\lead{One state or several specialists.}
Corollary~\ref{cor:shared} computes the smallest worst-case excess risk
over a family of tasks. For one training channel, let $m$ be the dimension
reached by successively adding the conditional first moments that become
available when previously discovered projections are given.
If $m\ge2$ and the limiting number of vector units is positive, a single
state can be optimal for all tasks exactly when there are at least $m$
units. Below that threshold the signs along any basis of the learnable
subspace already witness a positive loss (Theorem~\ref{th:universal}).

\lead{Choosing the observation.}
If the sensor can answer one binary question about a scalar projection,
the optimal question asks whether the answer exceeds the current prediction.
For several signals and larger alphabets,
Theorem~\ref{th:design} reduces joint design of the observation and the
memory to a static Gaussian quantization problem. For three signals and two
bits per pair of rows, one binary answer on each row dominates at one
vector unit. At three units, spending both bits on a single row can give
smaller average squared error. The construction encodes three signs by
flipping the least certain one when their product is negative.

\lead{Choosing when to ask.}
A sensor restricted to the sign of the clean projection can still decide
when to spend a label. Theorem~\ref{th:active} determines the optimal
tradeoff between examples and labels. At one vector unit, matching the
all-label error in relative terms as $T$ grows requires $\pi\log T$ labels
per dimension plus a diverging excess. Any such excess suffices. This is
a statement about the limiting curve, with the dimension limit taken first.

\lead{Proof.}
Section~\ref{sec:related} places these results in the literature.
Section~\ref{sec:guide} explains how the constants arise and lists the order
of limits. Section~\ref{sec:writer} implements the precision path with a
finite state. The converse first bounds what a compressed record can reveal
about a block of examples. It then uses a Gaussian comparison to identify
the part of a score sum that the state must retain. The bit bound at
\emph{each} step limits that retained part. Section~\ref{sec:finish}
converts the result into the simulation of the reader.
Section~\ref{sec:phase} gives the separate construction at quadratic memory.

\section{The optimal experiments}\label{sec:experiment}

Fix $r\ge1$. The unknown matrix $\Theta$ is uniform on the scaled Stiefel manifold
\[
               \{\theta\in\R^{d\times r}:\theta^\top\theta=dI_r\}.
\]
For a concrete example, let $r=1$ and allow any yes/no question about $g^\top\Theta$. The learner sees $g$ and may choose the question using its memory, such as whether the answer exceeds its current prediction. It may instead be restricted to a fixed label, such as the sign. We define a common model for these and other observations.

\lead{Observation.}
Fix a collection $\mathcal K$ of channels, each a probability kernel from $\R^r$ to a common standard Borel response space. A finite collection of different response spaces can use their disjoint union. At time $i$ the learner receives a row $g_i$, selects a channel $a_i$ and receives $Y_i$ with
\begin{equation}\label{eq:model}
       g_i\sim\N(0,I_d/d),\qquad
       Y_i\sim K_{a_i}(\cdot\mid\Theta^\top g_i).
\end{equation}
Rows and response coins are fresh and independent of the signal and past. An iid mixture with the source identity returned along with its label can be specified as \emph{one} channel. The learner may also have a blank channel that always returns the same symbol.

\lead{State and timing.}
The initial state depends only on an independent public tape $U$, say a sequence of independent uniforms. The choice of channel uses $(i,S_{i-1},U,g_i)$. In the \emph{before-row} version it can use only $(i,S_{i-1},U)$. The new state $S_i$ is computed from these variables, the row and the response. The state has at most $2^B$ possible values. No other data-dependent information persists, including any pointer on the tape. The program may depend on the model and $d,n,B$. Computation and temporary workspace within each transition are unrestricted.

All operations are measurable. For a choice from a possibly infinite collection this means that the response kernel, including its dependence on all the choice variables and the latent input, is jointly measurable and that each selected section belongs to the collection. This convention permits all jointly Borel rules for asking questions with finitely many answers. We impose no bound on the size of a list from which the learner may choose.

Channels have a category $c(a)$ in a fixed finite set $\mathcal I$. The category of a choice is also measurable. We either impose no quota or require exact counts $n_j$ in the categories, with $n_j/d\to s_j>0$ for $j\in\mathcal I$, using nonnegative integer quotas summing to $n$. Each category is nonempty. A quota for the blank channel can fix the number of paid labels. Our asymptotics are
\begin{equation}\label{eq:asym}
       n/d\to T\in(0,\infty),\qquad B=o(d^2),\qquad
       \alpha_d=\min\!\left(r,\frac{2B}{d\log_2 d}\right)\to\alpha .
\end{equation}
The latent dimension and collection of available channels stay fixed. We use natural logs except for bit counts. We will see that $r$ vector units suffice for any attainable experiment in this regime.

\lead{The reader.}
Let $G_*$ contain a fixed number $h\ge1$ of fresh Gaussian rows, independent of training and of $\Theta,U$. The clean test projections are $X_*=G_*\Theta$, with iid standard Gaussian entries. A reader receives $\mathsf D_d=(S_n,U,G_*)$. An estimation procedure instead returns a matrix $f(S_n,U)$ of the size of $\Theta$.

\subsection{Computing attainable noise levels}

Given $0\prec P\preceq I_r$, take independent $q\sim\N(0,I_r-P)$ and $e\sim\N(0,P)$, and draw $Y$ through source $a$ at $q+e$. Set
\begin{equation}\label{eq:score}
 b_{a,P}(q,Y)=\E[e\mid q,Y],\qquad
 J_a(P)=P^{-1}\E[b_{a,P} b_{a,P}^\top]P^{-1}.
\end{equation}
For each \emph{fixed} $q,P,a$ we use the conditional mean under $e\sim\N(0,P)$ followed by the channel at $q+e$. Section~\ref{sec:score} constructs a version simultaneously for all $q,P$ for each channel, with a fixed default on its exceptional response set. All score second moments at a specified $q$ integrate over this fixed-$q$ experiment. The vector $P^{-1}b_{a,P}$ is the score for the mean of a Gaussian observation after it passes through the channel. Its second moment averages also over $q$. Section~\ref{sec:score} shows that $J_a(P)$ is locally Lipschitz and nonincreasing in the PSD order, and that $0\preceq J_a(P)\preceq P^{-1}$. We write $F_a(v)=J_a(v^{-1})$ for a precision $v\succeq I_r$.

For a positive semidefinite (PSD) matrix $J$, the available increments are
\begin{equation}\label{eq:price}
 \cD_\alpha=\{D:0\preceq D\preceq I_r,\ \tr D\le\alpha\},\qquad
 \cA_\alpha(J)=\{J^{1/2}D J^{1/2}:D\in\cD_\alpha\}.
\end{equation}
Equivalently, $C\in\cA_\alpha(J)$ if and only if $0\preceq C\preceq J$ and $\tr(J^\dagger C)\le\alpha$, using the Moore--Penrose inverse. Indeed the least-trace choice of $D$ is $J^{\dagger/2}C J^{\dagger/2}$, the compression to $\im J$. On $0\preceq C\preceq J$ the price equals the limit of $\tr((J+\epsilon I)^{-1}C)$ as $\epsilon\downarrow0$. Thus increasing $J$ preserves affordability, even at rank changes.

\lead{A gate on the prediction.}
For the control problem a policy $\pi$ uses only a finite list of channels. Draw a standard normal $\xi\in\R^r$ and form $q=(I-P)^{1/2}\xi$. Choose $a$ from the list using measurable probabilities $\pi_a(\xi)$. The residual $e$ is independent of this decision and $\xi$. Extra information in $\xi$ at singular $I-P$ is just an independent randomization given $q$. Define
\begin{align}
 F_a^\circ(q,P)&=\E[h_a h_a^\top\mid q],\qquad h_a=P^{-1}b_{a,P}(q,Y_a),
              \quad Y_a\sim K_a(\cdot\mid q+e),\nonumber\\
 J_\pi(P)&=\E_\xi\sum_a\pi_a(\xi) F_a^\circ(q,P),\qquad
          p_{\pi,j}=\E_\xi \sum_{a:c(a)=j}\pi_a(\xi).             \label{eq:gate}
\end{align}
The before-row version uses only policies constant at a single channel. In either version form the closed convex hull
\begin{equation}\label{eq:body}
        \mathcal C_\alpha(P)=
             \overline{\operatorname{conv}}\{(p_\pi,C):
                           C\in\cA_\alpha(J_\pi(P))\}.
\end{equation}
Within one policy, \emph{average information first}, then spend the trace budget in~\eqref{eq:price}. The convex hull permits time sharing among policies. Section~\ref{sec:stability} shows that these compact sets vary continuously and increase by inclusion as $P$ decreases in PSD order.

Let $\cE$ consist of the residuals $P=v(T)^{-1}$ from absolutely continuous precision paths with measurable proportions $p$ satisfying
\begin{equation}\label{eq:control}
 v(0)=I_r,\qquad (p(t),\dot v(t))\in\mathcal C_\alpha(v(t)^{-1})
                    \quad\text{almost everywhere}.
\end{equation}
With quotas require $\int_0^T p_j(t)\,\dd t=s_j$. The bounds $0\preceq\dot v\preceq v$ imply $I\preceq v(t)\preceq e^t I$. Thus $\cE$ is compact. Indeed take uniformly convergent subsequences of the paths and weak-* limits of the proportions and velocities. Every supporting inequality of~\eqref{eq:body} passes to the limit by continuity after integration against nonnegative continuous time tests. Use a countable dense family of supporting directions.

For a finite menu with one category per channel and choice before the row, the condition is simply $\dot v=\sum_a p_a C_a$ with $C_a\in\cA_\alpha(J_a(P))$. With choice after the row, the following formula helps compute the set. Write $\sigma_\alpha(A)$ for the sum of the largest $\alpha$ eigenvalues of $A\succeq0$, using the corresponding fraction of the last eigenvalue. For $L\succeq0$ and arbitrary category prices $l$,
\begin{align}
 \max_{(p,C)\in\mathcal C_\alpha(P)} (l^\top p+\tr(LC))
   &=\sup_\pi \{l^\top p_\pi+\sigma_\alpha(L^{1/2}J_\pi(P)L^{1/2})\}
                                                        \label{eq:pricebody}\\
   &=\max_{D\in\cD_\alpha}\E_q\sup_{a\in\mathcal K}
      \{l_{c(a)}+\tr(D L^{1/2} F_a^\circ(q,P)L^{1/2})\} .\nonumber
\end{align}
Only the first equality applies to both timings. It follows by maximizing a trace over $\cD_\alpha$ and interchanging the two Gram products. For the second, interchange the suprema over policies and $D$ and select the first maximizing channel pointwise on each finite list. The bounded matrix functions $F_a^\circ$ are equicontinuous on bounded sets by Section~\ref{sec:stability}. One representative per occupied cell of a finite net of functions on a ball, separately for each category, therefore suffices to arbitrary accuracy, controlling tails by $F_a^\circ\preceq P^{-1}$. This also shows that the pointwise supremum is measurable. The maximum in $D$ exists by continuity. Thus in each positive matrix direction an approximately optimal policy can use the unstandardized prediction alone.

\subsection{Simulation and risk}

For $P\in\cE$ define the Gaussian experiment
\begin{equation}\label{eq:experiment}
          Z_P=X(I_r-P)^{1/2}+N P^{1/2},
\end{equation}
where $X,N$ are independent standard normal $h\times r$ matrices. The reader observes $Z_P$, the latent variable is $X$, and the residual covariance in each row is $P$. A revealed mixture first draws $P$ independently of $X,N$ and reveals $(P,Z_P)$. Simulations may use independent randomization.

\begin{theorem}[Optimal prediction experiments]\label{th:decision}
In the model above, for every sequence of learners there are revealed finite mixtures over $\cE$, possibly depending on $d$, and kernels from $(P,Z_P)$ to simulated reader data $\widehat{\mathsf D}_d$ such that
\[
   \TV\big(\Law(X_*,\mathsf D_d),\,\Law(X,\widehat{\mathsf D}_d)\big)\longrightarrow0 .
\]
Conversely for every fixed $P\in\cE$ there is a learner with a deterministic schedule of nominal policies, a prescribed count-based completion rule for exact quotas and a reader $Z_d$ satisfying
$\TV(\Law(X_*,Z_d),\Law(X,Z_P))\to0$.
\end{theorem}

We use total variation defined by the supremum over events. In particular, for any measurable loss in $[0,1]$ on test projections and actions, the optimal asymptotic risk is the minimum of the Bayes risks in~\eqref{eq:experiment} over $P\in\cE$. Composing decisions with the indicated kernels proves both bounds, since the Bayes risk of a revealed finite mixture averages its component risks. The risk is continuous in $P$ by total variation continuity of nonsingular joint Gaussian laws. The conclusion still holds with the latent target augmented or replaced by a response from a fixed kernel on the clean test projections. Apply that kernel to both joint laws. All finite-dimensional optima over algorithms and decision rules are interpreted as infima. This comparison in the sense of \citet{blackwell} concerns the stated prior, jointly with random test rows. It does not give a uniform comparison conditional on each possible latent value, or allow a reader to choose an arbitrary probe after training.

\begin{theorem}[Estimation]\label{th:estimate}
For any sequence of estimators $f$ and any $\epsilon>0$,
\begin{equation}\label{eq:errors}
    \PP\left\{\exists P\in\cE:\quad
         (\Theta-f)^\top(\Theta-f)/d\succeq P-\epsilon I\right\}
                                   \longrightarrow1 .
\end{equation}
The witness $P$ may depend on the realization. For each fixed $P\in\cE$ a writer $z$ with the scheduling convention of Theorem~\ref{th:decision} satisfies, uniformly in the true frame,
\begin{equation}\label{eq:overlap}
       \Theta^\top z/d,\quad z^\top z/d
                           \longrightarrow I-P\quad\text{in probability},
       \qquad \|z\|_F\le 3\sqrt{rd}.
\end{equation}
For any PSD cost matrix $L$, the limit of the infimum of the expected trace pairing of $L$ with the error Gram in~\eqref{eq:errors} is $\min_{P\in\cE}\tr(LP)$. The minimax value over the frame manifold has the same limit.
\end{theorem}

Indeed the risk assertions follow from nonnegativity, the prior lower bound, uniform attainment and the norm cap. More generally the set of finite limiting expected error Grams is $\operatorname{conv}(\cE)+\mathbb S_+^r$. This closed convex set is characterized by its lower bounds in PSD directions. Finite public randomization among writers and independent centered output noise with any desired row covariance give the reverse inclusion.

The proof of these theorems occupies Sections~\ref{sec:guide}--\ref{sec:finish}. It also works for quotas assigned separately to finitely many predetermined stages of positive limiting lengths, with positive limiting quotas in each applicable category. Impose the integrals in~\eqref{eq:control} on each stage and split both the achieving schedules and proof partitions at stage boundaries.
\subsection{How to compare two designs}\label{sec:compare}

For $P\preceq R\preceq I$, the experiment at $P$ simulates the one at $R$. In column notation there is a contraction $A$ with $(I-R)^{1/2}=A(I-P)^{1/2}$, since the map specified on $\im(I-P)$ is contractive and can be extended by zero. Apply $A$ to the observation and add independent Gaussian noise of covariance $I-AA^\top$. The construction also works for singular $I-P$ and noncommuting matrices.

\begin{corollary}[One test row suffices]\label{cor:compare}
Consider two designs, which may use different budgets, observation rules or horizons with the same latent dimension. The following are equivalent.
\begin{enumerate}
\item The first has at most the second's optimal limiting risk for every bounded loss on one fresh vector of projections $X\in\R^r$.
\item For every residual $P$ of the second there is a residual $Q$ of the first with $Q\preceq P$.
\item The first has at most the second's optimal limiting risk for every bounded loss on any fixed finite number of fresh vectors of projections.
\end{enumerate}
\end{corollary}

\noindent\textbf{Proof.}
The simulation proves sufficiency. If no such $Q$ exists at $P$, compactness gives $b=\min_Q\lambda_{\max}(P^{-1/2}QP^{-1/2})>1$. For an estimate $a$ of the test vector $X$ charge one when $\|P^{-1/2}(X-a)\|>R$. At $P$ the posterior mean has risk $\PP(\chi_r>R)$. At $Q$, conditional on the observation and action, projection on a top eigenvector gives a translated normal with variance at least $b$. Its failure probability is at least $2\Phi(-R/\sqrt b)$ by unimodality, where $\Phi$ is the standard normal cdf. This exceeds the former tail for all sufficiently large fixed $R$, by the different Gaussian exponents. The bound holds for every revealed mixture as well.\fin

\section{Which tasks can share a state?}\label{sec:structure}

We give consequences of the theorems, starting with a single channel. Drop its source subscript. Recall that $F(v)=J(v^{-1})$ is increasing in the PSD order.

\lead{The scalar case.}
For $r=1$ the smallest attainable residual $P_*=P(T)$ solves
\begin{equation}\label{eq:ode}
             \frac{\dd}{\dd t}\frac1{P(t)}=\alpha J(P(t)),
                        \qquad P(0)=1.
\end{equation}
Here $\alpha$ is capped at one. No smaller residual can be reached, by scalar comparison. The experiment at $P_*$ simulates every other one by adding independent noise after scaling. The prediction error on the sign of a standard normal projection is the angle formula
\begin{equation}\label{eq:signloss}
          g(P_*)=\frac{1}{\pi}\arcsin\sqrt{P_*}.
\end{equation}
Indeed the sign of the posterior mean minimizes error, and the correlation of the standardized observation and clean projection is $\sqrt{1-P_*}$. For $P_*=1$ the error is $1/2$.

For a noisy real observation $Y=q+e+\sqrt s\,\xi$ with an independent standard Gaussian $\xi$ and $s\ge0$, Gaussian conditioning gives
\[
        b_P=\frac{P}{P+s}(Y-q),\qquad J(P)=\frac1{P+s},\qquad
                      s(1/P_*-1)-\log P_*=\alpha T .
\]
There is also a uniqueness statement about the path. For $v=1/P$, define $H_s(v)=\log v+s(v-1)$. Every feasible scalar precision satisfies
\[
 \frac{\dd}{\dd t}H_s(v(t))=(1/v(t)+s)\dot v(t)\le\alpha
                       \qquad\text{almost everywhere}.
\]
Here $H_s\circ v$ is absolutely continuous since $v\ge1$ and $H_s$ has bounded derivative there. Thus $\alpha t-H_s(v(t))$ is nondecreasing from zero. Inverting $H_s$ on $[1,\infty)$ gives an admissible path with equality throughout, by differentiation. Any path that ties its terminal error has zero slack at $T$, hence at every earlier time. This identifies the entire precision path, even though many implementations can realize it.

This proves~\eqref{eq:opening} by setting $s=0$, using subsequences if the budget ratio has no limit. The attaining algorithm adds the conditional correction $b_P$ times the part of the row currently active, with the state stored on two grids. For a sign observation $Y=\operatorname{sign}(q+e)$,
\[
      b_P=Y\sqrt P\,\frac{\phi(q/\sqrt P)}{\Phi(Y q/\sqrt P)},
                             \qquad J(1)=2/\pi ,
\]
where $\phi,\Phi$ are the standard normal density and distribution function. Here the conditional expectation gives an update even when the current sign is correct. Its size depends on the margin in units of residual uncertainty.

\subsection{A test for learnable directions}

For a standard normal vector $X\in\R^r$ and its response $Y$, let $T_j(Y)=\E[\HH_j(X)\mid Y]$ be the conditional symmetric Hermite tensors, with generating function
\[
       \sum_{j\ge0}\frac1{j!}\HH_j(X)[t^{\otimes j}]
                        =\exp(t^\top X-\|t\|^2/2).
\]
View a tensor of order $j+1$ as a map to a vector, with $j$ input legs. Starting at $S_0=0$, iterate
\begin{equation}\label{eq:closure}
      S_{l+1}=\mathcal L(S_l),\qquad
      \mathcal L(S)=S+\ess\,\E[X\mid Y,\operatorname{proj}_S X].
\end{equation}
The essential span is the smallest linear subspace containing the random vector almost surely. Equivalently add to $S$ the essential spans of all $T_{j+1}(Y)$ applied to $j$ vectors of $S$, including $j=0$. Indeed for $u\perp S$ the generating function factors on $u$ and $S$. Vanishing of these contractions against $u$ amounts to
\[
      \E[(u^\top X)f(Y)p(\operatorname{proj}_S X)]=0
\]
for all bounded $f$ and polynomials $p$. Polynomials are dense in Gaussian $L^2$ on $S$, and this functional is continuous there by Cauchy--Schwarz. Tests on rectangles prove equivalence. The map is increasing with $S$ and stabilizes after at most $r$ strict enlargements. Denote the final space by $S_\infty$ and its dimension by $m$.

\begin{lemma}[Discovery]\label{lem:closure}
If $\im(I-P)=S$, then $S+\im J(P)=\mathcal L(S)$. For $0<\delta\le1$, let $v_\delta$ solve $\dot v_\delta=\delta F(v_\delta)$ from $I$. At every $t>0$,
\[
        \im(v_\delta(t)-I)=\im F(v_\delta(t))=S_\infty .
\]
Every path in~\eqref{eq:control} for the single channel is dominated in precision by $v_1$.
\end{lemma}

\noindent\textbf{Proof.}
For $u\perp S$, the scalar score along $u$ equals $\E[u^\top X\mid q,Y]$ with $X=q+e$. Given $X$, the Gaussian $q$ has mean $(I-P)X$ and covariance $P-P^2$, independently of $Y$. For every bounded $f$ and every frequency $t$, the test against $f(Y)\exp(\mathrm{i}t^\top q)$ is therefore the test against $f(Y)\exp(\mathrm{i}t^\top(I-P)X)$ times a nonzero Gaussian factor. The frequencies $(I-P)t$ range over $S$. Uniqueness of Fourier transforms of finite measures proves the first assertion.

For comparison, if $v-w\preceq bI$ with $b$ the positive part of the largest eigenvalue of $v-w$, then
$F(v)-F(w)\preceq F(w+bI)-F(w)\preceq C b I$ on the relevant bounded region. Integrate this inequality for $w=v_1$ and use Gronwall. The argument applies also to time-dependent mixtures with integrable nonnegative weights by including their sum in the Lipschitz bound. Existence and uniqueness of each $v_\delta$ follow from the Lipschitz bound and $F(v)\preceq v$.

Euler steps and the first assertion keep the range of $v_\delta-I$ in $S_\infty$. Conversely the integral up to $t$ contains in its range the ranges of both $v_\delta(s)-I$ and $F(v_\delta(s))$ for each $0<s<t$, by continuity and positivity. The first assertion inductively gives inclusion of every $S_l$ at every positive time. Finally $F(v_\delta(s))\preceq F(v_\delta(t))$ implies $\im(v_\delta(t)-I)\subseteq\im F(v_\delta(t))$. The reverse inclusion now follows by closure.\fin
For $\alpha>0$ we can take $\delta=\min(1,\alpha/r)$. For each unit $u$ with nonzero projection on $S_\infty$, the resulting writer gives an estimate $zu/\|zu\|$ with positive limiting correlation $\sqrt{u^\top(I-v_\delta(T)^{-1})u}$ with $\Theta u$. On the other hand, for $u\perp S_\infty$, every attainable $P$ has $Pu=u$. For any estimated unit vector $a$, apply Theorem~\ref{th:estimate} to the matrices $\pm\eta\sqrt d\,a u^\top$ and test in direction $u$. This gives
$|a^\top\Theta u|/\sqrt d\le\eta/2+o_p(1)$ for every fixed $\eta>0$, hence vanishing absolute correlation. For $\alpha=0$ this obstruction holds for all directions.

For instance, let a single channel choose a uniform index from $1,\ldots,r$, reveal it, and report $X_1$ on index one and $X_{i-1}X_i$ on index $i>1$. Then $S_j$ spans the first $j$ coordinates for $j\le r$. A known prefix makes the next coordinate available by division on its type, almost surely. A product of two still unknown coordinates has zero conditional first moments by simultaneous sign reversal. Thus the instantaneous information at initialization has rank one, but all $r$ directions become learnable at every positive time and working fraction.

\subsection{How much does it cost to share a state?}\label{sec:sharing}

Fix the test count. After training the reader learns which task $j$ to solve, from a nonempty family with arbitrary measurable losses in $[0,1]$ and nonempty measurable action spaces. For a writer $w$, let $R_{d,j}(w)$ be its best reader risk for task $j$, and $r_{d,j}$ the infimum of this risk over writers. Write $r_j(P)$ for the Bayes risk at~\eqref{eq:experiment} and $r_j^*=\min_{P\in\cE} r_j(P)$. Readers are probability kernels.

\begin{corollary}[One state for a family of tasks]\label{cor:shared}
Under the assumptions of Theorem~\ref{th:decision}, for either timing of the choice and with or without quotas,
\begin{align}
 \lim_{d\to\infty}\inf_w\sup_j\big(R_{d,j}(w)-r_{d,j}\big)
 &=\inf_{\pi}\sup_j\left(\int_{\cE} r_j(P)\,\dd\pi(P)-r_j^*\right),
 \label{eq:regret}
\end{align}
where $\pi$ ranges over finitely supported probability laws. For $l$ tasks the right side is attained with at most $l+1$ support points.

One sequence of writers is asymptotically optimal for each task if and only if all $r_j$ share a minimizer. Then uniform optimality is possible. Otherwise even a fixed finite subfamily forces positive limiting excess risk.
\end{corollary}

\noindent\textbf{Proof.}
A total variation error $\epsilon$ changes the expectation of any test in $[0,1]$ by at most $\epsilon$, by integration of its level sets. A simulation from one observation to another can be followed by any randomized reader. Revealing a finite mixture index gives exactly the average of the component Bayes risks, by choosing readers within an arbitrary positive tolerance separately at each index.

Theorem~\ref{th:decision} therefore gives, for any sequence of writers, finitely supported $\pi_d$ with
\[
             R_{d,j}(w_d)\ge\int r_j(P)\,\dd\pi_d(P)-o(1)
                            \qquad\text{for all }j
\]
with the \emph{same} error for every task. Conversely, for any fixed finite mixture the matching upper bound holds with $+o(1)$ for a single sequence of writers. Draw the component before training using the public tape and run that writer with fresh tape. The reader can recover the component from the tape. Every branch respects the same memory and quotas. This gives the formula with $r_j^*$ on the left, by applying the first bound to nearly optimal writers and the second to any fixed mixture.

In fact $\sup_j|r_{d,j}-r_j^*|\to0$. A violation on the lower side would give a sequence of writers and possibly varying tasks contradicting the simultaneous lower bound. For the upper side take a fixed finite $\epsilon$-net of the joint Gaussian laws in total variation, possible by compactness and $P\succeq e^{-T}I$. Realize the finitely many net points and let each specialist choose the closest to its minimizing law. Send $\epsilon$ to zero. This proves~\eqref{eq:regret}. For finitely many tasks the convex hull of the compact set of risk vectors is compact. Minimize the largest coordinate excess there and apply Carath\'eodory's theorem.

A common minimizer gives the sufficiency assertion directly. If there is none, the open sets $\{P:r_j(P)>r_j^*\}$ cover $\cE$. Select a finite subcover indexed by $J_0$. The sum over $J_0$ of $r_j(P)-r_j^*$ has a strictly positive minimum. Averaging this inequality over any mixture and using the lower bound proves both necessity and the finite obstruction.\fin

\lead{A test using only signs.}
A writer is optimal for every bounded task precisely when $\cE$ has a least element in PSD order. Sufficiency follows by Gaussian simulation in PSD order as in Section~\ref{sec:compare}. For necessity use the signs of $u^\top X$ on one row, over all unit vectors $u$. The optimal error $\arcsin\sqrt{u^\top P u}/\pi$ is strictly increasing in $u^\top P u$ by the Gaussian angle formula. A common minimizer for these tasks is therefore a least element.

One can choose the obstructing signs quantitatively. If there is no least element let
\[
          \Delta=\min_{P\in\cE}\max_{Q\in\cE}\lambda_{\max}(P-Q)>0 .
\]
For any $\Delta/4$-net of unit vectors and each $P$, some net vector $u$ satisfies $u^\top(P-Q)u\ge\Delta/2$ for some $Q\in\cE$. Indeed $-I\preceq P-Q\preceq I$, so the quadratic form changes by at most twice the distance on the unit sphere. For $0\le x\le y\le1$ one has $g(y)-g(x)\ge(y-x)/\pi$. Indeed $\cos(2\pi g(x))=1-2x$ and cosine is $1$-Lipschitz. The summed regret for those signs is thus at least $\Delta/(2\pi)-o(1)$ for every sequence of writers. The single-channel result below identifies a much smaller witness.

\subsection{A sharp threshold for a single channel}

Call a sequence of writers universal if it attains the limiting optimal risk for every bounded prediction loss, allowing the reader to depend on that loss. The next result concerns a single training channel, possibly itself a revealed iid mixture.

\begin{theorem}[Universal prediction]\label{th:universal}
A universal writer exists if and only if
\[
                \alpha=0,\qquad\text{or}\qquad m\le1,
                         \qquad\text{or}\qquad \alpha\ge m .
\]
In the remaining regime, choose any basis of unit vectors $u_1,\ldots,u_m$ of $S_\infty$. For a fresh row, consider predicting each sign $\operatorname{sign}(u_i^\top X)$ with a separate reader of the same state. The sum of the error probabilities exceeds the sum of the separate limiting optima by at least $\gamma-o(1)$ for some $\gamma>0$ depending on the problem and basis.
\end{theorem}

\noindent\textbf{Proof.}
For $\alpha\ge m$, $v_1$ is affordable by Lemma~\ref{lem:closure} and its experiment simulates every revealed mixture. If $m=1$ each increment is bounded above by $\min(1,\alpha)F(v)$, and that bound is attainable. The same comparison applies. Zero budget fraction or zero learnable dimension gives only the trivial experiment.

Let $m\ge2$ and $0<\alpha<m$. The optimal sign error in~\eqref{eq:experiment} is $g(u_i^\top P u_i)$ with $g$ from~\eqref{eq:signloss}, strictly increasing. If no endpoint minimizes all $m$ variances, apply the summed-regret argument of Corollary~\ref{cor:shared} to this basis.

Suppose instead that a common minimizing endpoint $P=v(T)^{-1}$ exists. Write $J_*=F(v(T))$ and $k=\rank J_*$. By comparison to $v_\delta$ for a small positive $\delta$, the endpoint differs from $I$. By monotonicity,
\[
      0\ne\im(v(T)-I)\subseteq\im J_*\subseteq S_\infty .
\]
If $k=1$, the first two spaces coincide, so that line is closed under~\eqref{eq:closure} by Lemma~\ref{lem:closure}. It would contain $S_\infty$. Thus $k\ge2$.

For $b>0$ small keep the path through $T-b$, then use any constant $D\in\cD_\alpha$ in~\eqref{eq:price}. The new terminal precision is
\[
           v(T-b)+b J_*^{1/2}D J_*^{1/2}+o(b)
\]
by continuity and bounded speed. Existence for these controls is shown in Section~\ref{sec:stability}. Every limit point of the original average velocity over this interval belongs to $\cA_\alpha(J_*)$ by monotonicity and convexity. Write one as $J_*^{1/2}D_*J_*^{1/2}$. Expanding the inverse to first order and using optimality for each basis task gives
\[
              a_i^\top D_*a_i\ge a_i^\top D a_i
             \quad\text{for every }D\in\cD_\alpha,\qquad
                          a_i=J_*^{1/2}P u_i .
\]
Put $c=\min(1,\alpha)$. Every feasible $D$ satisfies $D\preceq c I$ since its largest eigenvalue is bounded by both one and its trace. For each nonzero $a_i$ the competitor $c\,a_i a_i^\top/\|a_i\|^2$ attains that bound in direction $a_i$. Thus $a_i^\top(cI-D_*)a_i=0$, which implies $D_*a_i=c a_i$ by positivity. The $a_i$ span $\im J_*$ because $P$ preserves $S_\infty$ and is invertible there. Thus $k\min(1,\alpha)\le\alpha$. Since $k\ge2$, we have $k\le\alpha$.

Now $F(v(t))$ itself is affordable at each $t$, since its rank never exceeds $k$. The alternative path $v_+(t)=I+\int_0^t F(v(s))\,\dd s$ dominates $v$ and is feasible by monotonicity of affordability. A nonzero improvement at the end decreases the residual by a nonzero PSD matrix supported on $S_\infty$, strictly improving some basis task. Otherwise the PSD slack $F(v)-\dot v$ vanishes almost everywhere, so $v=v_1$ with endpoint score rank $m$, contradicting $k\le\alpha<m$.\fin

\lead{Clean vector regression.}
When $Y=X$, $F(v)=v$. The endpoint set is exactly
\begin{equation}\label{eq:clean}
       e^{-T}I\preceq P\preceq I,\qquad -\log\det P\le\alpha T .
\end{equation}
Necessity follows by integrating $\tr(v^{-1}\dot v)\le\alpha$. Conversely take $D=-(\log P)/T$ and $v(t)=\exp(tD)$. This also shows that the number $m$ of sign tasks in Theorem~\ref{th:universal} cannot in general be reduced. For $r-1\le\alpha<r$ and $r\ge2$, any $r-1$ directions can be jointly optimized by fully updating their span.
\subsection{A change of memory scale}\label{sec:second}

Fix one scalar channel, with $X$ standard normal and $Y$ its response. Write
\[
      \kappa_1=\E\big[\E[X\mid Y]^2\big],\qquad
      \kappa_2=\E\big[\E[X^2-1\mid Y]^2\big].
\]

\begin{theorem}[Weak recovery]\label{th:phase}
If $\kappa_1=0$, then for every $T>0$ and every $B=o(d^2)$, any estimated unit vector has vanishing absolute correlation with the signal in probability. Allowing quadratic memory, whenever $T\kappa_2>1$ there is a one-pass algorithm whose absolute correlation exceeds a positive constant with probability tending to one. In particular, for real phase retrieval $Y=|X|$ or $X^2$, quadratic memory is necessary and sufficient in order for every $T>1/2$.
\end{theorem}

Necessity follows from $S_\infty=0$ and the two-sign argument after Lemma~\ref{lem:closure}. The capped working fraction need not converge. Apply the argument to convergent subsequences of that fraction and use compactness. For either phase retrieval observation $\kappa_2=2$. In Section~\ref{sec:phase} we give an explicit sufficient bit constant. Merely keeping all the original real-valued rows would not establish this upper bound.

\section{Designing the questions and the memory together}\label{sec:design}

Give a learner one bit per training row. It can ask whether the current projection is positive, whether it is larger than predicted, or whether it belongs to any measurable set chosen using the state and the row. With several latent directions even the direction of a threshold is a choice. This section solves the joint design problem for any fixed number of possible answers. The resulting strategies use fixed axes throughout training.

\lead{A static problem.}
Take $Z\sim\N(0,I_r)$. Write $Q_M(w)$ for the reduction in squared error from an optimal $M$-point Gaussian quantizer at nonnegative weights $w$,
\begin{equation}\label{eq:quant}
  Q_M(w)=\sum_i w_i-\inf_{b_1,\ldots,b_M\in\R^r}
                       \E\min_{j\le M}\sum_i w_i(Z_i-b_{ji})^2.
\end{equation}
Zero weights can be omitted. For a nonincreasing nonnegative price vector $\lambda$ define
\[
  d_i=\min(1,(\alpha-i+1)_+),\qquad
  h_{\alpha,M}(\lambda)=Q_M\big((d_i\lambda_i)_{i\le r}\big).
\]
Thus at one and a half vector units the static problem uses just two weights $\lambda_1,\lambda_2/2$, regardless of how many latent directions there are.

\begin{theorem}[Design with finitely many answers]\label{th:design}
After seeing each row, the learner may ask any question about its clean projection with at most $M$ answers, including a randomized question. Allow several alphabet sizes with prescribed uses $s_M$ per dimension, taking $s_M=T$ for a single size. The chosen alphabet size is a category tag, even when a question leaves some of its symbols unused. The endpoint set $\cE$ consists precisely of
\begin{equation}\label{eq:design}
 \begin{gathered}
   P=\exp(-A),\qquad A\succeq0,\qquad
   \sum_i\lambda_i a_i\le\sum_M s_M h_{\alpha,M}(\lambda)
                    \quad(\lambda_1\ge\cdots\ge\lambda_r\ge0),
 \end{gathered}
\end{equation}
where $a_i$ are the descending eigenvalues of $A$. Every endpoint admits a schedule in fixed axes with at most $r+b-1$ intervals for $b$ alphabet sizes. Within each interval the sensor quantizes the standardized prediction error with a fixed quantizer, and the writer updates with the corresponding centroids.

One design is no worse for all bounded prediction losses than another of this form exactly when its right side in~\eqref{eq:design} is at least as large at every such $\lambda$. Equivalently it suffices to compare all task-weighted mean square errors with PSD weights.
\end{theorem}

In particular the optimal mean squared error per task is
\begin{equation}\label{eq:quantmse}
          \min_{P\in\cE}\frac{\tr P}{r}
                  =\exp\!\left[-\frac1r\sum_M s_M Q_M((d_i)_i)\right].
\end{equation}
For a single binary alphabet the entire constraint reduces to
\begin{equation}\label{eq:binary}
          A\succeq0,\qquad \tr A\le (2/\pi)\min(1,\alpha)T .
\end{equation}
Consequently one vector unit suffices to reach every attainable binary experiment at any subquadratic memory, however many fixed tasks there are. This differs from the $r$ units needed to update every direction simultaneously in clean regression. For one scalar task the optimal mechanism asks for $\operatorname{sign}(X-q)$ with $q$ the current prediction and $X$ the true projection. On active coordinates add the corresponding entries of $g$ times that bit times $\sqrt{2P/\pi}$. The residual is $\exp[-(2/\pi)\alpha T]$ for $r=1$. In Section~\ref{sec:active} we will see what happens when the only available bit is $\operatorname{sign}(X)$.
\subsection{Why the static calculation is exact}

For a kernel with $M$ possible outputs $Y$ on $Z$, set $\widehat Z=\E[Z\mid Y]$, $C=\E[\widehat Z\widehat Z^\top]$, and let $\mathcal M_M$ be the set of all such $C$. This compact set is invariant under rotations. Indeed use weak-* compactness of the probability functions in the finite simplex. A cell with function $f$ contributes $(\E Zf)(\E Zf)^\top/\E f$, continuous even at a vanishing denominator by the bound $\E[\|Z\|^2f]$.

Conditional expectation and nearest-centroid assignment give
\begin{equation}\label{eq:qmax}
      Q_M(w)=\max_{C\in\mathcal M_M}\tr(\diag(w)C)
             =\max_{C\in\mathcal M_M}\sum_i w_i c_i
                         \quad (w_1\ge\cdots\ge w_r\ge0)
\end{equation}
where the $c_i$ are descending eigenvalues of $C$. Indeed for fixed reproductions the nearest choice minimizes the distortion pointwise, while for fixed assignments conditional means minimize it. Then use trace rearrangement and rotation. For nonzero weights every optimizer has $M$ positive cells and distinct centers in the positively weighted coordinates. Otherwise merge duplicates and split a cell by a median in a positively weighted coordinate, strictly improving. Thus nearest-center ties are null. On normalizing $\max_i w_i=1$ the graph of optimizers is compact by the continuity just proved, so their explained spectra also form a compact set. Since $\E\widehat Z=0$ these spectra have at most $M-1$ positive entries. Aligning the spectra and integrating out unused inputs reduces the static problem to a Gaussian input of dimension at most $\min(r,M-1,\lceil\alpha\rceil)$.

\lead{Bounding the instantaneous gain.}
Write $\dot v=v^{1/2}H v^{1/2}$. At each prediction $q$, the score covariance from an $M$-answer question is $P^{-1/2}C P^{-1/2}$ for some $C\in\mathcal M_M$, since $P^{-1/2}(X-q)$ is standard normal. Conversely any fixed such $C$ can be realized in standardized units by applying its question to this prediction error. This choice lies in the closure of finite policies. Indeed replace $q$ in the choice of question by grid points on a large ball, using the true $q$ for the score. Translating the input Gaussian mean by the grid error changes the score moment uniformly little by the factor bound of Section~\ref{sec:stability}. Outside the ball use the uniform moment bound and the prediction tail.

A congruence maps $\cA_\alpha(J)$ onto the corresponding set for the transformed $J$ by polar decomposition, including when $J$ is singular. For any PSD price $U$ with descending eigenvalues $\lambda_i$ we therefore have, with $p_M$ the alphabet proportions,
\begin{equation}\label{eq:eig}
       \tr(UH)\le\sum_M p_M\max_{C\in\mathcal M_M}
               \sigma_\alpha(U^{1/2} C U^{1/2})
             =\sum_M p_M h_{\alpha,M}(\lambda).
\end{equation}
The inequality uses convexity of $\sigma_\alpha$ when taking the average of the standardized score covariances before contracting, and persists under time sharing. For the equality, the sum of the largest $j$ eigenvalues of $U^{1/2} C U^{1/2}$ is at most $\sum_{i\le j}\lambda_i c_i$. Indeed maximize $\tr(C U^{1/2} D U^{1/2})$ over projections $D$ of rank $j$. The other factor has rank at most $j$ and its eigenvalues are bounded by those of $U$. Apply trace rearrangement. Alignment of $C$ with $U$ attains all these bounds at once. Interpolate at the last eigenvalue and use~\eqref{eq:qmax}.

\lead{Integrating the bound.}
The ordered log eigenvalues of $v$ are absolutely continuous. Almost everywhere their derivatives are the diagonal entries of $H$ in an eigenbasis of $v$ diagonalizing the velocity on each tied eigenspace. Indeed at an eigenvalue $\gamma$ the first-order eigenvalue increments are the eigenvalues of the compressed velocity. Take subsequential limits of the orthonormal eigenvectors at nearby times and project the eigenvector equations onto the eigenspace before dividing by the time step. The velocity compression is $\gamma$ times the compression of $H$, and the log derivative divides by $\gamma$. Apply~\eqref{eq:eig} to the prices in this basis and integrate. This proves necessity in~\eqref{eq:design}.
\lead{Fixed axes suffice.}
Let $\mathcal D_M$ be the convex hull of permutations of $(e_i c_i)_i$, for spectra from optimizers of~\eqref{eq:qmax} at any normalized weights and $0\le e_i\le1$, $\sum_i e_i\le\alpha$. This compact set is downward closed in the nonnegative orthant. By~\eqref{eq:eig} its support on sorted nonnegative prices is exactly $h_{\alpha,M}$. The bound follows by taking the corresponding diagonal $C$ and working fractions. Equality is realized by an aligned optimizer and $e_i=d_i$. By separation,~\eqref{eq:design} is equivalent to $a\in\sum_M s_M\mathcal D_M$. Negative prices can be truncated to zero by downward closure, and unsorted prices can be sorted against $a$ by permutation symmetry.

Keep the desired final eigenbasis fixed. Give each pure vector in the resulting convex combinations an interval of the indicated duration. A diagonal standardized gain with these entries is feasible by the congruence calculation, using aligned $C$ and diagonal fractions. The log precision grows at this constant rate throughout its interval. In particular, log precision regions add for successive budgets of measurements. This conclusion holds even though the velocity upper bound allowed noncommuting paths.

For the number of intervals, divide by $T$ and append the alphabet indicator to each pure vector. The resulting hull lies in an affine space of dimension $r+b-1$. Increase the target coordinatewise at fixed proportions to a maximal vector, for example by maximizing its sum subject to the given lower bounds. This point lies on a proper face if the hull is full dimensional there. Otherwise the dimension is already at most $r+b-2$. Carath\'eodory's theorem gives at most $r+b-1$ pure vectors. Reduce each coordinate by a common factor across those intervals to recover the desired vector, by reducing its working fractions.

\lead{Direct implementation.}
For a fixed interval in the chosen axes, ask for the cell of $P^{-1/2}(X-z^\top g)$ with $z$ the current estimate and $P$ the scheduled diagonal residual. On receiving $Y$ add to row $j$ the corresponding masked portion of
\[
                   g_j b,\qquad b=P^{1/2}\widehat Z(Y) .
\]
Use the rotating diagonal masks, grids and cap of Section~\ref{sec:cycle}, freezing $P$ for a cycle. These masks have the assigned working fractions. On the target overlaps in~\eqref{eq:overlap}, $X-z^\top g$ is independent of $z^\top g$ with covariance $P$. Thus
$\E[X b^\top]=\E[bb^\top]=P^{1/2}CP^{1/2}$ and $\E[z^\top g b^\top]=0$.
The matrix is diagonal, so masking on both sides equals masking on one side. The two overlap drifts both equal $\diag(P_{ii} e_i c_i)=-\dot P$ after cycling.

For the same convergence argument as in Section~\ref{sec:cycle}, let $\Sigma=(\Theta-z)^\top(\Theta-z)/d$. Near the target $\Sigma$ is uniformly positive definite. Regression on $X-z^\top g$ gives, with $\theta_j,z_j$ as columns,
\[
  \E[g_j b]=d^{-1}\E[b(X-z^\top g)^\top]\,\Sigma^{-1}(\theta_j-z_j).
\]
The needed first and second moments are locally Lipschitz in overlaps and scheduled covariance by differentiating the density of the standardized error at fixed cells. The finite centroids are bounded, using zero for any empty cell. The stopped proof through the first exit from a small neighborhood of the trajectory applies, and the exit probability tends to zero. This construction needs no noise in its gain.
\lead{Comparing the feasible regions.}
Ordering the supports orders all attainable experiments by containment. Conversely, suppose the second design has a strict support advantage at $\lambda$. Choose its maximizing sorted $a$ and use cost matrix $L=\diag(\lambda_i e^{a_i})$. For any endpoint $P_x$ of the first with sorted log precision $x$, trace rearrangement and the scalar tangent bound imply
\[
 \tr(L P_x)\ge\sum_i\lambda_i e^{a_i-x_i}
              \ge\sum_i\lambda_i+\lambda^\top(a-x).
\]
The second attains $\sum_i\lambda_i$ by alignment. This proves strict separation by a weighted squared error, and the same support gap precludes Loewner domination by eigenvalue monotonicity. Apply Corollary~\ref{cor:compare}. The unbounded squared prediction losses here are covered directly by Theorem~\ref{th:estimate}. Given the state and tape, the posterior mean of $\Theta$ applied to the fresh row is optimal even for singular PSD cost. Integrating out that row gives the corresponding weighted parameter error. This proves Theorem~\ref{th:design}.\fin

The equal-weight price bounds $\sum_i a_i$. Jensen's inequality and cyclic permutations of a maximizing vector give~\eqref{eq:quantmse}, also the optimum for the largest residual eigenvalue. For $M=2$ the rank bound is one, so an optimal quantizer for any positive price can use a single threshold on the leading coordinate. Its explained variance is
\[
            f(t)=\frac{\phi(t)^2}{\Phi(t)\Phi(-t)}
\]
at threshold $t$. It is uniquely maximized at zero, with value $2/\pi$. Indeed $4\Phi(t)\Phi(-t)=\E\exp(-A_0 t^2)$ for $A_0=1/(2\cos^2 V)$ with $V$ uniform on $[0,\pi/4]$, by polar integration of the event that the larger absolute coordinate of a planar standard Gaussian exceeds $|t|$. Thus $f(t)=(2/\pi)/\E\exp((1-A_0)t^2)$, proving the claim and~\eqref{eq:binary}. For any $M$ at $\alpha\le1$ the region is again a simplex in $a$, with $Q_M(1)$ replacing $2/\pi$. Additional tasks can change which directions to measure, while the cost of a one-direction question stays the same.

\subsection{When should two bits go on the same example?}\label{sec:two}

Consider two ways of spending two bits per pair of rows. In one design both rows can each return one bit. In the other one row can return any of four answers and the other is blank. Both designs can use feedback and the latter can choose which rows to measure, subject to the total count. Take $r\ge3$ and horizon two.

\begin{proposition}[Separation by working memory]\label{prop:two}
Through $\alpha=3/2$ the two binary measurements are at least as good for every bounded prediction loss. At $\alpha>5/2$ the four-answer design has strictly smaller optimal average squared error, whereas two binary measurements give a strictly better scalar experiment in any one direction (for example, strictly smaller sign error). More generally, for $b\ge2$ and $r\ge b+1$, spending $b$ bits together wins on average squared error over $b$ separate binary measurements whenever $\alpha>b+1/b$.
\end{proposition}

\noindent\textbf{Proof.}
For $b$ binary measurements the log precision region has total rate at most $(2b/\pi)\min(1,\alpha)$ with no other constraint except positivity. Thus binary dominance for $b=2$ is equivalent to $Q_4((d_i)_i)\le (4/\pi)\min(1,\alpha)$. For $\alpha\le1$ use $Q_4(1)\le1$. From one to two units use convexity in the last weight and
\[
 Q_4(1)\le 15/16,\qquad Q_4(1,1)\le 3/2 .
\]
Indeed in $k$ dimensions the Gaussian entropy bound gives $\log 4\ge I(Z;Y)\ge-(k/2)\log(1-Q_4(1^k)/k)$ at the optimum, by maximizing entropy at a given trace and applying Jensen. Interpolation at $3/2$ gives at most $39/32<4/\pi$. In a single direction any one measurement explains at most unit variance, which already proves strict preference for two binary measurements for $\alpha\ge1$.

To prove the reverse average-error comparison, take $u=\min(1,\alpha-b)>1/b$. The weighted problem for $2^b$ answers includes Euclidean quantization of
\[
                 X=(Z_1,\ldots,Z_b,\sqrt u Z_{b+1}).
\]
Consider the $2^b$ sites
\[
     a_s=(c s,c t\textstyle\prod_i s_i/\sqrt u),\qquad
     s\in\{-1,1\}^b,\qquad c>0,\quad t\ge0 .
\]
The sensor takes the signs of the first $b$ standardized prediction errors. If their product disagrees with the sign of the extra error, it flips the sign with the smallest absolute margin whenever that margin is less than $t$ times the absolute extra error. Otherwise it leaves the bits alone. Indeed all sites have the same norm. Changing the parity costs least at this one coordinate. This is the classical least-reliable-bit rule for a single parity check \citep{wagner}, here applied to a weighted quantization problem. The question is evaluable in $O(b)$ scalar operations even though it has $2^b$ possible answers.

Write $m=\sqrt{2/\pi}$, $W=|Z_{b+1}|$, $R=\min_{i\le b}|Z_i|$ and
\[
    F(t)=b m+\E(tW-R)_+ .
\]
The expected maximum of $a_s^\top X$ is $c F(t)$, since the parity disagrees with probability one half and a flip gains $2c(tW-R)$ on disagreement. The distortion reduction with these reproductions, optimized in scale, is
\begin{equation}\label{eq:flip}
        \max_{c>0}\{2c F(t)-c^2(b+t^2/u)\}
                         =\frac{F(t)^2}{b+t^2/u}.
\end{equation}
The density of $R$ is bounded by $bm$ and equals $bm$ at zero. Consequently $F(t)=bm(1+t^2/2+o(t^2))$ as $t\downarrow0$ by integrating that density and using $\E W^2=1$. For $u>1/b$ the right side of~\eqref{eq:flip} exceeds $bm^2$ for all sufficiently small $t>0$. Recentering the cells can only improve the value. Apply~\eqref{eq:quantmse}.\fin

\lead{Tuning the sign flip.}
In this family the onset at $1/b$ is exact. For $u>1/b$ the best $t$ is the unique positive root of
\begin{equation}\label{eq:flipopt}
                    u=\frac{t(F(t)-tF'(t))}{b F'(t)} .
\end{equation}
It increases from zero at the onset to one at $u=1$. At this optimum the sites in~\eqref{eq:flip} are conditional centroids. To see this, the sign changes of the first $b$ coordinates accompanied by the prescribed last sign change act transitively on the cells. Permutations preserve the all-positive cell. Hence its centroid has equal first $b$ coordinates, and the two scale derivatives at the optimum force both centroid parameters to agree with the sites. In particular at $b=2,u=1$ this gives a regular tetrahedron.

For a proof of the root assertion let $h$ and $Q$ be the density and survival function of a standard half-normal variable. Define
\[
 A(t)=\int_0^\infty h(y)^2 Q(y)^{b-2} Q(y/t)\,\dd y,\qquad
 B(t)=\int_0^\infty h(y) h(y/t) Q(y)^{b-1}\,\dd y .
\]
Then $F'(t)=bB(t)$ by integrating $W$ first. Also
\[
 F(t)-tF'(t)=bm-b\int_0^\infty y h(y)Q(y)^{b-1}Q(y/t)\,\dd y
            =b\big((b-1)A(t)+B(t)/t\big)
\]
by parts. The right side of~\eqref{eq:flipopt} is therefore $(1+(b-1)t A(t)/B(t))/b$. It increases strictly because $A$ increases and $B(t)/t$ decreases, as seen by substituting $y=tz$ in the latter. Its limit at zero is $1/b$ and its value at one is one. The derivative of~\eqref{eq:flip} has the sign of $u$ minus this expression, proving the claims. This identifies the best member of a simple family. The exact crossover among all questions in Proposition~\ref{prop:two} remains open.
\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{parity.pdf}
\caption{A two-bit question and its prediction error. \textbf{A.} Use three signs of standardized errors whose product must be positive. Keep a valid triple. Otherwise flip the least certain sign, as shown here with the absolute third error fixed at one. The first two signs specify the triple. \textbf{B.} One bit on every row or this two-bit question on alternate rows. Points use 12 bits per stored scalar. Bars show two standard errors over 16 paired streams. Dashed lines are large-dimension values for the two rules at full working precision.}\label{fig:flip}
\end{figure}

\lead{Size of the effect.}
Take three tasks, $\alpha=3$ and $T=12$. On every row one binary answer is available, or on every other row four answers are available. For the first design spend one third of the stream on each axis. For the second use the tetrahedron with $t=1$. The respective limiting mean squared errors are $0.07836$ and $0.05927$ by~\eqref{eq:binary} and~\eqref{eq:flip}. The first is optimal among all binary rules. The second uses a regular tetrahedron. For this static equal-weight problem in three dimensions, \citet{jandhyala} reports optimality of the tetrahedron. See also \citet{tanaka} for the general simplex value. Our strict comparison uses only the explicit construction.

Figure~\ref{fig:flip} uses the direct writer with three stored vectors, rounding each updated entry to the nearest multiple of $16/4096$ in $[-8,8)$, with saturation. At $d=1024$ the errors are $0.08040$ and $0.06070$ with paired difference $0.01970$ (standard error $0.00093$). Without rounding, in double precision we get $0.07906$ and $0.05861$. A control asking for two separate signs together, rotating the omitted axis on successive measured rows, gives $0.07849$ in double precision. No entry saturated. We calculate the test error exactly from the squared norm of the parameter error divided by $3d$. The cost comparison counts answers. Both designs assume feedback of the prediction to the sensor at no charge and access there to all three clean projections.
\subsection{How much memory makes a joint answer worthwhile?}

The two-bit example admits a broader comparison. Fix $b\ge2$, $r\ge b$. In a horizon $b$ compare $b$ binary measurements with one $2^b$-answer measurement and $b-1$ blanks, in units of rows per dimension. Write $q_b(\alpha)=Q_{2^b}((d_i)_i)$. The binary design dominates for all bounded prediction losses exactly when $q_b(\alpha)\le (2b/\pi)\min(1,\alpha)$, by the same simplex comparison. Otherwise the joint answer wins on average squared error. At $\alpha\le1$ dominance always holds. Above one, $q_b$ is continuous and nondecreasing. Thus there is a threshold $\alpha_c$ up to which binary dominance holds.

\begin{proposition}[Large answers]\label{prop:large}
Take the dimension limit first at each fixed $b,r$. As $b\to\infty$, uniformly for $r\ge b$, the threshold is
\[
    \alpha_c=x_* b+\frac{2^{-2/x_*}}{f'(x_*)}\log b+O(1),
 \qquad f(x)=x(1-2^{-2/x}),\qquad f(x_*)=2/\pi .
\]
The coefficients are approximately $0.75864$ and $0.29499$. The lower bound $\alpha_c\ge x_*b$ holds for every $b\ge2$.
\end{proposition}

\noindent\textbf{Proof.}
The entropy bound used above gives $q_b(j)\le b f(j/b)$ at integer $j\ge1$. Interpolate using convexity in the last weight and concavity of $f$, which is strictly increasing with $f(1)>2/\pi$. This proves the lower bound.

For the refinement we include the spherical code estimate we need. The cap method is classical, see for example \citet{zhou} for related random codebook asymptotics. Let $m/b$ range in a compact subinterval of $(0,\infty)$, $M=2^b$ and choose $s_m$ by
\[
          M m^{-1/2}(1-s_m)^{(m-1)/2}=1 .
\]
For large $m$, $s_m$ stays bounded away from zero and one. For a uniform unit vector $U$ in dimension $m$ and $s_m/2\le s<1$, the cap probability $\PP(U_1>\sqrt s)$ is within constant factors of $m^{-1/2}(1-s)^{(m-1)/2}$. Integrate the density proportional to $(1-t^2)^{(m-3)/2}$ by setting $v=t^2$. The normalizing factor has order $\sqrt m$ and $v^{-1/2}$ is bounded on that interval.

For any $M$ given unit vectors $u_i$, write $W=\max_i U^\top u_i$. A union bound gives $\PP(W>\sqrt s)\le C e^{-c m(s-s_m)}$ above $s_m$. At Gaussian input $RU$ with radius $R$ the reduction in squared error is bounded by $R^2(W_+)^2$ even allowing the radius of each site to depend on the input. Hence $Q_M(1^m)\le m s_m+O(1)$. Conversely take independent uniform $u_i$. For $s_m/2\le s\le s_m$,
\[
             \PP(W\le\sqrt s)\le\exp(-c e^{c' m(s_m-s)}).
\]
Integrating the deficit down to $\sqrt{s_m/2}$ and bounding the remaining interval by this last probability at $s_m/2$ gives $\E W\ge\sqrt{s_m}-O(1/m)$. Give all sites common radius $\E R\,\E W$. The mean reduction is the square of that radius, at least $m s_m-O(1)$ since $\Var R\le\E(R-\sqrt m)^2\le2$. Some fixed code does as well.

Expanding $s_m$ gives
\[
                Q_M(1^m)=m(1-2^{-2b/m})-2^{-2b/m}\log m+O(1).
\]
Near $\alpha=x_* b$, sandwich $q_b(\alpha)$ between the values at adjacent integers. For $x=\alpha/b$ this gives $b f(x)-2^{-2/x}\log b+O(1)$. Taylor expansion and monotonicity give the claim.\fin

Even for $b=3$ a joint answer wins on average at $\alpha=3$ using just three directions. Take the upper square $c(\pm1,\pm1,1)$ and the lower square $c(\pm1,\pm1,-1)$, rotating the lower one by $\pi/4$ about the last axis. Write $A=|Z_1|+|Z_2|$ and $B$ for that sum in the rotated axes. The expected maximum inner product divided by $c$ is
\[
       \E\max(A+Z_3,B-Z_3)=2\sqrt{2/\pi}+\E|Z_3+(A-B)/2|>3\sqrt{2/\pi}.
\]
Indeed $A\ne B$ almost surely, and the independent standard normal has unique median zero. The penalty in squared error is $3c^2$, so optimizing $c$ beats three binary measurements. Appending $b-3$ ordinary signs gives a strict improvement at $\alpha=b$ for every $b\ge3$. This distinguishes the simple parity rule from the larger class optimized in the theorem.

\section{Choosing which examples to label}\label{sec:active}

Suppose the only available question is whether the clean projection is positive. Take one latent direction and $0<\alpha\le1$. The learner sees $Td$ Gaussian rows, may request $Sd$ labels, up to rounding, and must predict the sign on a fresh row. We give the optimal error for every $0\le S\le T$, omitting any category of zero quota. We also determine how many labels one needs to match a learner who sees all the signs at the same memory.

Measure progress by $u=\tfrac12\log(1/P)$ so the error is $E(u)=\arcsin(e^{-u})/\pi$ by~\eqref{eq:signloss}. Write
\[
 k(t)=\frac{\phi(t)^2}{2\Phi(t)\Phi(-t)},\quad k_0=k(0)=1/\pi,\qquad
 a_u=\sqrt{e^{2u}-1},\quad K_u=k(a_u|Z|),\quad Z\sim\N(0,1).
\]
Here $Z$ represents the prediction in units of its own standard deviation, and $a_u|Z|$ its magnitude in units of residual standard deviation. The conditional score second moment given the row for a requested sign is $2K_u/P$. With the other action blank, the feasible rates from~\eqref{eq:control} are exactly
\begin{equation}\label{eq:gaterate}
          0\le\dot u\le\alpha\E[g K_u],\qquad \dot S=\E g
\end{equation}
for measurable request probabilities $g(Z)$. This set is already convex and compact by weak-* compactness. At zero progress a coin can supply $Z$. Every component in the comparison of Theorem~\ref{th:decision} obeys these constraints. Thus optimizing progress suffices even against randomized states and decisions based on the entire row. The attaining overlaps yield the same optimum for worst-case signals on the sphere.

\begin{theorem}[Optimal label requests]\label{th:active}
For a target progress $D>0$ the minimum cost in labels and opportunities at any row price $\lambda>0$ is
\begin{equation}\label{eq:gatedual}
  \min(S+\lambda T)=\frac1\alpha\int_0^D\frac{\dd u}{x_\lambda(u)},
           \qquad \E(K_u-x_\lambda(u))_+=\lambda x_\lambda(u).
\end{equation}
The root is unique in $(0,k_0)$. Request a label exactly when $K_u>x_\lambda(u)$ and use the maximal velocity. This accepts the smallest absolute predicted margins. The accepted fraction decreases with progress, although the accepted band in residual standard deviations widens. For prescribed $T$ the minimum labels per dimension are
\begin{equation}\label{eq:gatecost}
   s(T,D)=\sup_{\lambda>0}
        \left\{\frac1\alpha\int_0^D\frac{\dd u}{x_\lambda(u)}-\lambda T\right\}.
\end{equation}
Infeasible targets have infinite cost. The optimal error at budget $S$ is $E(D)$ for the largest $D\ge0$ with $s(T,D)\le S$, setting $s(T,0)=0$.
\end{theorem}

\noindent\textbf{Proof.}
The defining difference decreases strictly in the cutoff, giving existence, uniqueness and continuity of the root. For $x=x_\lambda(u)$ and $g_*=\1_{\{K_u>x\}}$ the exact price gap is
\[
  x(\lambda+\E g)-\dot u/\alpha
         =\E[|K_u-x|\,|g-g_*|]+\E[gK_u]-\dot u/\alpha .
\]
Both terms are nonnegative. Divide by $x$ and integrate for~\eqref{eq:gatedual}. Equality requires full velocity and the stated gate almost everywhere in this control problem. Define $A_u=e^u\PP(K_u>x)$, $G_u=e^u\E[K_u\1_{\{K_u>x\}}]$ and $G_u^0=e^u\E K_u$, suppressing $\lambda$. At equality the costs are
\begin{equation}\label{eq:gatetime}
   T_\lambda(D)=\frac1\alpha\int_0^D\frac{e^u}{G_u}\,\dd u,\qquad
   S_\lambda(D)=\frac1\alpha\int_0^D\frac{A_u}{G_u}\,\dd u .
\end{equation}
As $\lambda$ increases the time decreases continuously and strictly from infinity to $T_{\min}(D)$, the integral with $G_u^0$ replacing $G_u$. Indeed the cutoff decreases from $k_0$ to zero, and at each positive $u$ the law of $K_u$ has full support in $(0,k_0)$ with no atoms. The integrals are continuous at positive prices by continuity and strictly positive gain on compact progress intervals. Thus solve for $\lambda$ when $T>T_{\min}(D)$. At equality all labels are needed since skipping positive mass strictly lowers the gain. The dual formula follows there by taking $\lambda\to\infty$ in $S_\lambda+\lambda(T_\lambda-T)$, since $S_\lambda\to T$ and $T_\lambda\ge T$. Below $T_{\min}$ this expression diverges. Surplus quota can be spent on ignored labels.

Since $k=f/2$ for the binary function in Section~\ref{sec:design}, it decreases strictly on positive arguments and $\log k(\sqrt y)$ is decreasing and concave in $y$. Thus $x_\lambda(u)$ decreases in $u$, so $k^{-1}(x_\lambda(u))$ increases. On writing $x_\lambda(u)=k(a_u b)$ for $u>0$ the equation becomes
\[
             \E\left(k(a_u |Z|)/k(a_u b)-1\right)_+=\lambda .
\]
At fixed $b>0$ the left side increases strictly with $a_u$ by the log concavity. Hence $b$ and the request probability decrease.\fin
\subsection{How many labels replace an entire stream?}

All asymptotics here follow the dimension limit at fixed $T,S$. Put $c_0=\sqrt{2/\pi}$ and $C=c_0\int_0^\infty k(t)\,\dd t\simeq0.36032$. Denote the limiting optimal error by $R_*(T,S)$.

\begin{corollary}[The label transition]\label{cor:labels}
For fixed $\alpha>0$ the all-label error is asymptotic to $1/(\pi C\alpha T)$ as $T\to\infty$. Moreover,
\[
      R_*(T,S)/R_*(T,T)\to1
             \quad\Longleftrightarrow\quad
                    \alpha S-\pi\log(\alpha T)\to+\infty .
\]
If $\alpha S\to\infty$ and $\alpha S-\pi\log(\alpha T)\to-\infty$ then
$R_*(T,S)\sim e^{-\alpha S/\pi}/\pi$.
\end{corollary}

\noindent\textbf{Proof.}
The density of $a_u|Z|$ multiplied by $e^u$ tends on compact intervals to $c_0$. Since $k$ has Gaussian decay we have $G_u^0\to C$, giving $\alpha T_{\min}(D)\sim e^D/C$ and the all-label equivalent.

We prove a more precise formula at any finite excess of labels. Write
\[
 A(x)=c_0 k^{-1}(x),\qquad
 F(x)=c_0\int_0^{k^{-1}(x)} k(t)\,\dd t,\qquad
 F(x(h))-x(h)A(x(h))=h x(h).
\]
The last equation determines a unique $x(h)\in(0,k_0)$ for $h>0$. Put
\[
 \mathcal T(s)=\frac1s\int_0^s\frac{\dd h}{F(x(h))},\qquad
 \mathcal B(s)=\int_0^s\left(\frac{A(x(h))}{F(x(h))}-\pi\right)\frac{\dd h}{h}.
\]
At any fixed $s>0$, take $\lambda=s e^{-D}$ and let $D\to\infty$. We claim
\begin{equation}\label{eq:transition}
       \alpha T_\lambda(D)e^{-D}\to\mathcal T(s),\qquad
       \alpha S_\lambda(D)-\pi D\to\mathcal B(s).
\end{equation}
In~\eqref{eq:gatetime} substitute $h=\lambda e^u$ so $G_u=x_\lambda(u)(A_u+h)$. At fixed $h>0$ the scaled density limit gives $x_\lambda(u)\to x(h)$ by bracketing the root, and $A_u,G_u\to A(x(h)),F(x(h))$. For domination use $e^u\PP(a_u|Z|\le b)\ge c b$ for $0<b\le1$, uniformly even at zero progress. A fixed small interval in the root equation gives $x=x_\lambda(u)\ge c_s>0$ for $h\le s$. Put $\delta=k_0-x$. Since $k_0-k(t)=O(t^2)$ near zero, using an interval of width $c'\sqrt\delta$ gives $h x\ge c''\delta^{3/2}$. Also $h x\le(\delta/k_0)G_u$. Thus near zero
\[
           1/G_u=O_s(h^{-1/3}),\qquad
           0\le A_u/G_u-\pi\le1/x-\pi=O_s(h^{2/3}).
\]
These are integrable against $\dd h$ and $\dd h/h$ respectively. This proves~\eqref{eq:transition}.

The function $\mathcal T$ decreases strictly and continuously from infinity to $1/C$ by the same behavior of its integrand. The function $\mathcal B$ increases strictly from zero to infinity since its integrand in $\log h$ is positive and diverges at infinity. Consequently at any $\rho>1/C$ and $D=\log(\alpha T/\rho)$,
\begin{equation}\label{eq:labelgap}
      \alpha s(T,D)-\pi D\to \mathcal B(\mathcal T^{-1}(\rho)).
\end{equation}
Use~\eqref{eq:transition} at two neighboring fixed $s$ bracketing the desired time. At this $D$ the relative error tends to $C\rho$. Hence matching all labels requires eventually attaining each such target. Conversely meeting each target eventually suffices. As $\rho\downarrow1/C$ the excess required in~\eqref{eq:labelgap} diverges, proving the equivalence. In the label-limited case progress never exceeds $\alpha S/\pi$ by~\eqref{eq:gaterate}. For any fixed slack take $D=\alpha S/\pi-\text{slack}$, then choose $s$ small in~\eqref{eq:transition} to fit the label budget. The time requirement is met since $\alpha T e^{-D}\to\infty$. Let the slack tend to zero.\fin
At finite excess one can read off the entire limiting error ratio. Define
\[
         L(s)=\mathcal B(s)-\pi\log\mathcal T(s),\qquad H(s)=C\mathcal T(s).
\]
Then $L$ increases continuously from $-\infty$ to $+\infty$. If $\alpha S-\pi\log(\alpha T)\to L(s)$, the ratio tends to $H(s)$ by bracketing in~\eqref{eq:labelgap}. The marginal benefit has a simple form,
\[
          s\mathcal T(s)=1/x(s)-\pi,\qquad
                      \frac{\dd\log H}{\dd L}=-x(s).
\]
Indeed $F'=xA'$ gives $\dd h/\dd x=-F/x^2$ from $h=F/x-A$. Integrate to obtain the first identity. The definitions then give $\mathcal B'(s)=-s\mathcal T'(s)$ and the second identity. Thus the log error ratio is strictly convex in the excess label budget.

\subsection{Finite streams}

Table~\ref{tab:stream} compares the limiting calculation with direct simulations on the Gaussian model at $T=20,\ S=8$. We solve~\eqref{eq:gatetime} numerically by Gaussian quadrature and a search over $D,\lambda$. The scalar writer precomputes $P$ and the margin threshold as functions of time, makes the selection from its own prediction and applies the sign correction from Section~\ref{sec:structure}. When the quota is exhausted we stop writing. If remaining requests equal remaining rows we accept all of them. A passive writer labels the first $8d$ rows. With choice before the row this is optimal in the limit because the blank channel contributes no progress, and all paid dates advance the same autonomous equation.

\begin{table}[t]
\caption{Sign prediction error in percent on fresh Gaussian examples. Each entry is the mean over 16 independent streams, paired across methods within a column. Standard errors in percentage points are in parentheses. All methods except the last use exactly $40\%$ of the labels. The last column gives the reference at $\alpha=1$ under the corresponding information constraint.}\label{tab:stream}
\centering\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Requests & Stored value & $d=256$ & $d=512$ & $d=1024$ & Reference \\
\midrule
Passive & float64 & 8.45 (.08) & 8.57 (.06) & 8.46 (.05) & 8.49\\
Passive & 12 bits & 8.48 (.08) & 8.63 (.07) & 8.59 (.05) & 8.49\\
Gate & 10 bits & 5.03 (.07) & 5.62 (.05) & 6.55 (.05) & 4.34\\
Gate & 12 bits & 4.38 (.06) & 4.40 (.05) & 4.64 (.04) & 4.34\\
Gate & 16 bits & 4.37 (.06) & 4.35 (.05) & 4.44 (.04) & 4.34\\
Gate & float64 & 4.37 (.06) & 4.34 (.05) & 4.44 (.04) & 4.34\\
All & float64 & 3.89 (.04) & 3.91 (.04) & 3.97 (.03) & 3.94\\
\bottomrule
\end{tabular}
\end{table}

The finite implementations use $d$ values and a counter. They update all coordinates, using double precision arithmetic and either unrounded storage or rounding after every update to the nearest value on a uniform grid in $[-8,8)$ with saturation. No value saturated in these runs. We integrate the test error exactly by the angle between the estimate and signal. At $d=1024$, with the same 12 bits per value, the mean improvement over passive selection is $3.95$ percentage points with paired standard error $0.05$. The 10-bit implementation deteriorates with dimension. The last column is a reference for a growing working budget. Holding the bit depth per entry fixed would eventually give $\alpha=0$. The tests assess the size of these effects at moderate dimensions in this model only.

\section{Connections and distinctions}\label{sec:related}

\lead{Online Bayesian rules.}
The score update has a long history. Bayesian projection onto a Gaussian family and its further reduction to a scalar uncertainty appear in classic work on perceptrons and online learning \citep{opper,solla}. In the Gaussian regression example, treating uncertainty as $rI$ gives the correction in Section~\ref{sec:structure} when the row has unit norm. Related filtering interpretations of recurrent memories have been developed by \citet{dowling} and \citet{bui}. Our model can justify a scalar uncertainty under a specific cost and distribution. We make no claim of optimality for an entire trained network. In particular, learned keys can depend on previous examples, while the rows here are fresh.

\citet{manoel} analyze generalized linear inference in a mini-batch protocol retaining pointwise marginal information and relate its performance to approximate message passing. The allowed summary in our question is an arbitrary joint code. A strategy may use its bits for a subset of observations, a collection of high-order statistics, or a new representation at each step. The main issue is to show that none improves the projected rule at the stated scale. Our proof also has to account for the bits needed to \emph{update} a vector repeatedly.

\lead{Bits and observations.}
\citet{dagan} give quadratic space lower bounds in streaming linear prediction. \citet{sharan} prove a memory and sample tradeoff in small-error regression with very small uniform noise. Several recent preprints study the more delicate exact-label setting \citep{precision,subsphere,replacing,replicas}. In particular \citet{precision} give an $\Omega_A(d\log(1/\epsilon))$ sample lower bound at angular accuracy $\epsilon$ for every fixed $A d^2$ bits, with a constant allowed to depend on $A$. This addresses very small accuracies beyond the fixed-ratio limit of this paper. Corollary~2.5 of \citet{positivecap} bounds the sample requirement below by a constant times $d\log(1/\epsilon)/(1+B/d^2)$ at constant success probability. Our results concern the proportional-sample regime with subquadratic memory. We identify the exact effect of the working precision in that regime and compare experiments for general channels and fresh prediction tasks.

A closely related online note by \citet{acprk} reports a sharp angular threshold $d\log(1/\sin^2\epsilon)$ with success probability $2/3$ for $0<\epsilon\le 1/10$, including shrinking angles. The matching upper bound there assumes at least $d(\log_2(1/\epsilon)+2\log_2 d)$ bits, still below quadratic. For fixed angles in that range this overlaps our scalar full-rate sample threshold, with a different success criterion. Here we determine the dependence on working precision and the comparison of experiments for general labels. Our limits do not give the note's uniformity at shrinking angles.

We use two specific advances from the exact-label preprints. Moments of posterior mass charge a finite choice of subsets through an inverse Gram determinant, following the projection method of \citet{sharan,precision,replacing}. We also draw independent samples from a common posterior and introduce independent side projections as in \citet{replicas}. In our argument the number of side rows is randomized. This yields an almost Gaussian predictive law and permits an entropy estimate for the heights in a Gram determinant. For nonlinear observations a second, negative quadratic term is essential. It removes the part of the clean projection that remains uncertain after seeing the response.

\citet{wu} establish a minimax rate for Gaussian mean estimation with a finite-state learner. We use their Gaussian smoothing inequality and the sum over possible endpoints of the stream. We need a sharp coefficient on the energy that can be retained from a matrix sum with random amplitudes, including a bound in probability after conditioning on the final state and the source counts. We obtain the separate spectral prices of predictably chosen sources by raising the low eigenvalues of their covariances to a type-dependent threshold and weighting the entropy estimates by that threshold. The unknown here determines the labels rather than the means of the Gaussian rows. Transferring a working-memory bound for independent increments to this problem requires a comparison valid for the actual compressed observations.

\lead{Recovery and computation.}
\citet{benarous} analyze online stochastic gradient dynamics from weak initial alignment. \citet{damian} study computational barriers in Gaussian single-index models. The first two conditional Hermite coefficients in their setting are also relevant here. A second-order signal can be accessible to a spectral algorithm on a batch while remaining invisible to every one-pass algorithm with subquadratic memory and a fixed sample ratio. \citet{tan} obtain convergence from arbitrary initialization for an online phase retrieval algorithm with a larger sample budget. Theorem~\ref{th:phase} is consistent with that result. It concerns all algorithms at $n=O(d)$ and is silent on the optimal growth of $n/d$ beyond this regime.
For several indices, the conditional first-moment hierarchy in~\eqref{eq:closure} is closely related to the chain of conditionally trivial subspaces of \citet{troiani}. They study first-order methods, in particular approximate message passing. Hierarchical recovery and data repetition are studied by \citet{arnaboldi}. The generative leap of \citet{leap} measures sample complexity for low-degree algorithms and is connected to spectral estimators built from conditional Hermite tensors. See also the spectral theory of \citet{spectral}. We do not claim the qualitative hierarchy as new. Our results assign a bit threshold for universal prediction to its dimension and give the full attainable precision region for the streaming model.

\lead{Design of measurements.}
The bit reporting the sign of the innovation is classical in decentralized Kalman filtering \citep{ribeiro}. Multilevel quantization of innovations also has a long history, including Gaussian threshold design and the binary efficiency $2/\pi$ \citep{msechu}. Adaptive thresholds have been developed in compressed sensing \citep{kamilov}, with exponential error decay for sparse recovery \citep{baraniuk}. These precedents concern the form and performance of particular recursions or the achievable rate in other signal models. Theorem~\ref{th:design} gives the full region under a persistent memory constraint. It allows all measurable questions with a fixed number of answers and reduces joint optimization of the question and state to ordinary Gaussian vector quantization. The remaining static problem can itself be difficult. Recent results concern optimal three-point quantizers \citep{gou}, four points in three dimensions \citep{jandhyala} and the simplex value for $M$ points in dimension at least $M-1$ \citep{tanaka}.

\lead{Active learning.}
\citet{kinouchi} studied optimal online learning with selected examples. There are direct precedents for both endpoint constants of Corollary~\ref{cor:labels} at full working precision. See the boundary-query calculation of \citet[Section 7.2]{inouequery} and the all-label dynamics of \citet[equations (86)--(90)]{inouepassive} in the learnable limit. The exponents and the idea of querying near the decision boundary predate our work. Adaptive filtering for the perceptron was studied by \citet{dasgupta}. \citet{balcan} obtain logarithmic label complexity together with inverse-error order unlabeled sample complexity for isotropic log-concave laws. Our proportional-limit result charges both the number of rows and the labels, gives their sharp tradeoff including the transition in~\eqref{eq:labelgap}, and quantifies how both depend on working memory.

\citet{cui} study a closely related Gaussian stream with a fixed stochastic gradient update. For terminal error under a budget, they numerically optimize schedules in a two-threshold family and find a role for intermediate margins. Here the learner can also change its update. The optimal correction for a requested sign uses the posterior mean of the missing projection, including on correctly classified examples. With this freedom the entire high-dimensional policy reduces to requesting the smallest absolute margins at a time-dependent threshold.

\lead{Optimal curricula.}
\citet{saglietti} quantify effects of order in teacher--student networks. \citet{mori} and \citet{mignacco} use optimal control of high-dimensional learning dynamics to optimize training protocols, including switches in the training distribution. These studies motivate a different question about the dependence of optimal schedules on the chosen update algorithm. Here the feasible velocities come from lower and upper bounds over arbitrary state transitions subject to working memory. The schedule competes with prespecified and adaptive choices in the same observation model. The timing in~\eqref{eq:model} also allows choices depending on the current row.

\section{Proof strategy and order of limits}\label{sec:guide}

The two directions of the proof require different accounts of uncertainty. In the construction we prescribe a covariance path and verify it by following the inner products of the estimate and the true frame. In the lower bound there is no prescribed form for the state. A workable covariance emerges only after enlarging the information at the reader.

\lead{How the constants arise in exact scalar regression.}
Here is the calculation that the converse will make rigorous. At a block boundary let $R$ be the squared error per coordinate of the analyst's best estimate $m$. A fresh residual $y-g^\top m$ has variance close to $R$. The formal score for the scalar residual viewed as a location observation is $(y-g^\top m)/R$. Multiplying this by the row gives a vector of expected squared length about $1/R$. In a block of $k$ new rows the vector sum, centered given the true signal, thus has squared length about $k/R$. This is an upper bound on the raw energy available for a change in precision. Only a fraction $\alpha$ can survive as a predictable function of the next stored state.

Why should that energy bound precision? Suppose a vector $U$ built using the true signal and the boundary record satisfies
\[
   (\Theta-m)^\top U/d\simeq1,\qquad \|U\|^2/d=v .
\]
Then $1/R\lesssim v$ by Cauchy--Schwarz. We construct such tests starting with $v$ near one, adding the retained parts of the centered sums with a minus sign. The old test is asymptotically orthogonal to the new increment. Consequently $\Delta v\lesssim \alpha k/(dR)\lesssim \alpha v k/d$, giving $R\gtrsim e^{-\alpha T}$. The first difficulty is that an exact equation has a singular likelihood. The second is that the state need not represent either an estimate or a sum. We address them separately.

\lead{Attainment.}
Section~\ref{sec:writer} realizes~\eqref{eq:price} by writing in a selection of directions of a whitened correction. Directions at which the score becomes singular require care. A factor-distance bound controls the trajectory across changes of rank. Adding a small amount of independent noise to the score gives bounded gains and disappears in the limit. A deterministic cycle over coordinates allows the construction to use only scalar grids.

\lead{Converse.}
First ask what the state can learn in a short block of observations, even if allowed to keep all the raw examples inside that block. Give the analyst the history of states at block boundaries, together with a small number of independent exact projections of the signal. The additional information is hidden from the learner. Sections~\ref{sec:proj} and~\ref{sec:replicas} show that the conditional information surviving in a compressed record is at most half the explained residual variance in whitened units, summed across observations. A determinant estimate gives the cost for clean examples, and a conditional variance term subtracts what the label fails to reveal.

For an arbitrary rule that chooses the observation after seeing the row, the proof treats the next finite state itself as the response. This may still involve extremely fine distinctions in the input. Section~\ref{sec:dither} introduces a second copy of the signal with a small Gaussian perturbation hidden from the learner. This permits a common short description of a smoothed posterior density at each site, even for a family of questions of unbounded complexity. The description is shared by many draws from the same posterior. Neither the questions nor the recorded data are smoothed.

In Section~\ref{sec:comparison} the information bound pays exactly for a change of measure on a record containing both the state and a rounded score statistic. In the new law the signal has a Gaussian posterior with an explicit score. Transferring a test of this score back to the actual law gives a lower bound on posterior error in terms of how much of a matrix-valued martingale the state can retain.

Finally impose the bit constraint after each individual example. In Section~\ref{sec:working} we bound the energy retained from an adaptive sum of independent innovations in every PSD test direction. A spectral threshold gives the appropriate coefficient even if different types are useful on different subspaces. This last step is essential for budgets below $r$ vector units. Section~\ref{sec:finish} converts the bounds into the reachable precision region and simulates the reader.

\begin{table}[t]
\caption{Auxiliary limits in the converse, in the order taken. The number of proof blocks is fixed in the first limit. The attaining construction uses separate approximations.}\label{tab:limits}
\centering
\small
\begin{tabular}{@{}p{0.20\linewidth}p{0.29\linewidth}p{0.43\linewidth}@{}}
\toprule
Limit & Scale & What the limit controls\\
\midrule
$d\to\infty$ & $B=o(d^2)$ & Posterior concentration after side projections, score drift, Gaussian sum bound at each block and entropy of the record per replica.\\[3pt]
$\nu\downarrow0$ & $\lfloor\nu d\rfloor$ replicas & Loss of dimensions when projecting off earlier replicas. Use a fixed truncation for the unresolved variance term here.\\[3pt]
$\mu\downarrow0$ & $k\asymp\mu d$ rows per block & Approximation of the block by independent Gaussian residuals. The remaining error after this limit depends on the score clipping level.\\[3pt]
$L\to\infty$ & Score clipping level & Remove truncation and rounding of the scores used in the likelihood comparison after the block limit.\\[3pt]
$\lambda\downarrow0$ & Fewer than $\lambda d$ side rows & Cost of the auxiliary information in the initial precision and the transferred score test.\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:limits} gives the limit order. At fixed $\lambda$, a block error denoted $o(k)$ is an averaged error divided by $k$ tending to zero in the indicated successive limits through $\mu\downarrow0$ (and then $L\to\infty$ for the clipped comparison). These estimates are uniform over block positions, so they sum to $o(d)$. The working-memory bound and the approximation of each martingale increment will already hold at fixed positive mesh in the dimension limit. In contrast, the score test obtained by the change of measure needs the small-mesh limit. It controls the maximum over reached boundaries directly.

\section{Attaining the experiments}\label{sec:writer}

\subsection{The score of an arbitrary channel}\label{sec:score}

Fix a channel and suppress its subscript. Write $\phi_P$ for the centered Gaussian density with covariance $P$. Use the reference experiment $X\sim\N(0,4I)$ followed by the channel, with response law $\zeta$ and conditional input law $\nu_y$. For $cI\preceq P\preceq I$ put
\[
   M_y=\int\|x\|^2\,\dd\nu_y(x),\quad
   w(x)=\frac{\phi_P(x-q)}{\phi_{4I}(x)},\quad
   p_P(q,y)=\int w(x)\,\dd\nu_y(x).
\]
The predictive law at $q$ has density $p_P(q,\cdot)$ relative to $\zeta$. A normalized tilt of $\nu_y$ by $w$ is the posterior input law there. Hence $P^{-1}b_P=\nabla_q\log p_P$.

\begin{lemma}[Score bounds]\label{lem:smooth}
On one full $\zeta$-measure set for all $q,P$ in the stated range,
$\|b_P(q,y)\|\le C(1+\|q\|+\sqrt{M_y})$, and each fixed derivative in $q,P$ has a polynomial bound in the same variables. If $Y$ has the response marginal from a standard Gaussian input and $q$ has a centered Gaussian marginal of bounded covariance, then $\E\exp(\eta\|b_P(q,Y)\|^2)\le C$ for some $\eta>0$. Dependence between $q,Y$ is allowed. Also $J(P)$ is Lipschitz on this range, nonincreasing in PSD order and bounded by $P^{-1}$. The constants can be chosen independently of the channel.
\end{lemma}

\noindent\textbf{Proof.}
Jensen gives $p_P\ge C^{-1}\exp[-C(\|q\|^2+M_y)]$, while $w(x)\le C\exp(-c'\|x\|^2+C\|q\|^2)$. For $\|x\|$ larger than a sufficiently large multiple of $1+\|q\|+\sqrt{M_y}$, the normalized weight is bounded by $C\exp(-c'\|x\|^2/2)$. This bounds all tilted absolute moments by the indicated polynomials. Differentiate under the integral and apply the quotient rule. The true response marginal is dominated by $2^r\zeta$, so the exponential bound follows from Jensen for $M_y$ and Cauchy--Schwarz.

For $0\prec P'\preceq P$ split the missing input as $e=\delta+e'$ with $\delta,e'$ independent Gaussians of covariances $P-P'$ and $P'$, independent of $q$. Generate the response from $q+e$. Regressing $e'$ on $e$ gives
\[
      \E[(P')^{-1} b_{P'}(q+\delta,Y)\mid q,Y]=P^{-1}b_P(q,Y).
\]
Conditional Jensen proves monotonicity and also $J(P)\preceq P^{-1}$. For Lipschitz continuity draw $X$ standard normal and $Y$ from the channel first. Average the score second moment over $q\mid X\sim\N((I-P)X,P-P^2)$ independently of $Y$ given $X$. Along a straight path in $P$, differentiation of the Gaussian average pairs the gradient with the mean derivative and half the Hessian with the covariance derivative. This follows by integration by parts, first adding $\epsilon I$ to the covariance. The polynomial bounds give a uniform derivative bound and permit passage to the limit even at singular covariances.\fin

\subsection{Stability through changes of rank}\label{sec:stability}

We show that measurable controls can be approximated by a finite schedule of gates and bounded gains. Ordinary Lipschitz continuity of $F_a$ alone need not give Lipschitz continuity of its square root at a change of rank.

For PSD $A,B$ the Bures--Wasserstein distance satisfies
\[
 d_{\rm B}^2(A,B)=\min_{R R^\top=A,\,S S^\top=B}\|R-S\|_F^2
       =\tr(A+B)-2\|A^{1/2}B^{1/2}\|_* ,
\]
where $\|\cdot\|_*$ is the sum of singular values \citep{bures}. Indeed the factors are the principal roots times partial isometries. Their cross trace is at most the nuclear norm shown and the polar alignment attains it. Also
\begin{equation}\label{eq:bures}
 \|A^{1/2}-B^{1/2}\|_F^2\le2d_{\rm B}^2(A,B)\le2\|R-S\|_F^2.
\end{equation}
Choose an optimal orthogonal $O$ and write the cross trace as $\tr((A^{1/4}B^{1/4})(B^{1/4}OA^{1/4}))$. Twice its value is at most the sum of the squared Frobenius norms, bounded by $\tr(A^{1/2}B^{1/2})+\tr(A+B)/2$. This proves~\eqref{eq:bures}. Factors can have any number of columns, including vectors in a common $L^2$ space as rows, by restricting to their finite span.

\lead{Uniformity over gates.}
For a channel $a$ define the factor $S_a(q,P,y)=\nabla_q p_P(q,y)/\sqrt{p_P(q,y)}$ using its own reference $\zeta_a$. Then $F_a^\circ(q,P)=\int S_a S_a^\top\,\dd\zeta_a$. The first derivatives of $S_a$ in $q,P$ have $L^2(\zeta_a)$ norm at most $C_{r,c}$ uniformly in $q$ and the channel. Indeed after extracting $\sqrt{p_P}$ each derivative is a sum of products of conditional moments under the tilted law of polynomials in $X-q$ with bounded coefficients. Integrate the squares using Jensen and H\"older, noting $X-q\sim\N(0,P)$ after integrating also over the predictive response. Pointwise differentiation is justified by Lemma~\ref{lem:smooth} and its proof. Thus $S_a$ is uniformly Lipschitz as an $L^2$ factor by integration on segments. Its norm is bounded by conditional Jensen, so the matrix functions $F_a^\circ$ are uniformly Lipschitz too.

Write $H=v-I$, $P=(I+H)^{-1}$ and $L_P=(I-P)^{1/2}=H^{1/2}(I+H)^{-1/2}$. On bounded sets $P,L_P$ are Lipschitz in $H^{1/2}$. Factor $J_\pi$ by the functions $\sqrt{\pi_a(\xi)} S_a(L_P\xi,P,y)$ on the disjoint union of the product spaces of $\xi$ and $\zeta_a$. The weights sum to one for each $\xi$. Using~\eqref{eq:bures} gives, uniformly over all finite policies,
\begin{equation}\label{eq:rootLip}
       \|J_\pi(P)^{1/2}-J_\pi(\widetilde P)^{1/2}\|_F
                       \le C\|H^{1/2}-\widetilde H^{1/2}\|_F .
\end{equation}
It follows that the sets~\eqref{eq:body} are continuous in Hausdorff distance.

These sets also increase by inclusion when $P$ decreases. For $P'\preceq P$ use the split $e=\delta+e'$ from Lemma~\ref{lem:smooth} and $q'=q+\delta$. Choose $a$ by the old rule on $q$, integrating out any coins conditional on $q$. At $q'$ one can sample from the conditional distribution of $a$ given $q'$ with the same resulting frequencies. Indeed $e'$ is independent of $(q,q',a)$, and the input is $q'+e'$. As in that lemma, the conditional mean of the finer score given $q,a,Y$ equals the old score. Jensen and monotonicity of~\eqref{eq:price} prove the assertion. A before-row pure action remains pure.

\lead{Approximating a path.}
A schedule of finitely many intervals with constant $(\pi,D)$ on each gives a unique trajectory with velocity $J_\pi(P)^{1/2}D J_\pi(P)^{1/2}$. Existence follows by Euler polygons, using the bound by $v$ to get uniformly bounded Lipschitz paths and continuity to pass to the limit. For uniqueness, $H(t)$ is the integral of Gram matrices with factors $J_\pi(P)^{1/2}D^{1/2}$ on $[0,t]$. Compare two solutions by~\eqref{eq:bures} and~\eqref{eq:rootLip}. For $b(t)=\|H(t)^{1/2}-\widetilde H(t)^{1/2}\|_F^2$ we get $b(t)\le C\int_0^t b(s)\,\dd s$. The same proof with a common initial factor applies starting at any positive excess.

Given any admissible path from~\eqref{eq:control}, split time into short intervals. On each, the averaged velocity and proportions are within vanishing distance of the body at the initial precision there, by uniform continuity and convexity. Approximate them there by a finite convex combination from~\eqref{eq:body}, and split the interval in that ratio. The proportions of the resulting schedule have cumulative integrals approaching the prescribed ones uniformly. For velocities first evaluate this schedule along the original path. The integrated error tends to zero uniformly, also within intervals by bounded speed. Its integral therefore has square root uniformly close to $H^{1/2}$ of the original path. Comparing this intermediate integral to the excess of the schedule evaluated at its own precision as above gives $b(t)\le o(1)+C\int_0^t b(s)\,\dd s$ between the original and new paths. Gronwall gives convergence.

\lead{A gate evaluable at rank changes.}
In an after-row policy use an independent standard $\zeta$ from the tape at each step and apply the probabilities $\pi$ at
\begin{equation}\label{eq:smoothed}
         (I-P+\eta I)^{-1/2}(z^\top g+\sqrt{\eta}\,\zeta)
\end{equation}
with the scheduled residual $P$, current estimate $z$ and $\eta>0$. At $q=z^\top g=L_P\xi$ this argument $\xi'$ is standard normal. Let $J^\eta_\pi(P)$ denote the resulting score second moment on the target law, using the usual score at $q$. Couple $\xi,\xi'$ as in~\eqref{eq:smoothed}. Then $\E\|L_P(\xi-\xi')\|^2\le 2r\eta$ by diagonalization. Compare factors $\sqrt{\pi_a(\xi')} S_a$ evaluated at $L_P\xi$ and $L_P\xi'$ on this common space to see that replacing $J_\pi$ by $J^\eta_\pi$ costs $O(\sqrt\eta)$ in the principal root. The category probabilities stay unchanged. At fixed $\eta$ the gate probabilities averaged over $\zeta$ are smooth in $q,P$ with bounded derivatives of any fixed order on the specified covariance range and polynomial bounds in $q$. Indeed differentiate the Gaussian density of~\eqref{eq:smoothed}. Thus $J^\eta_\pi(P)$ is Lipschitz by the conditional Gaussian differentiation in Lemma~\ref{lem:smooth}, summing over a fixed finite list. Pure actions require no smoothing.

Finally replace the root of $J=J^\eta_\pi(P)$ in the velocity by
\[
            G_\epsilon(J)=J(J+\epsilon I)^{-1/2}.
\]
At fixed $\epsilon>0$ this is Lipschitz on bounded PSD sets by the Sylvester equation for a difference of square roots away from zero. Spectral calculus gives $\|G_\epsilon(J)-J^{1/2}\|_F^2\le r\epsilon$. Use the trajectory for the smoothed, regularized velocity. Its comparison with the scheduled trajectory by~\eqref{eq:rootLip} applied to the original factors gives $b(t)\le C_T(\eta+\epsilon)+C_T\int_0^t b(s)\,\dd s$. Thus it suffices to work at fixed finite schedule and fixed positive regularization and smoothing.

\subsection{The update and its bit count}\label{sec:cycle}

We give a construction using scalar grids and no rotations of the $d$-dimensional rows. Fix a stage with policy $\pi$ and control $D$. Let $P$ be the scheduled residual and $J=J^\eta_\pi(P)$, held fixed within short cycles as specified below. Use $z_j,\theta_j\in\R^r$ for rows of the estimate and signal, written as columns. With a fresh standard $\xi\in\R^r$ from the tape shared across the $d$ features of one observation, set
\begin{align}
 w&=P^{-1}b_{a,P}(z^\top g,Y)+\sqrt\epsilon\,\xi ,
 \qquad J_\epsilon=J+\epsilon I,\nonumber\\
 A_j&=PJ J_\epsilon^{-1/2}\Pi_j J_\epsilon^{-1/2},
 \qquad z_j\ \gets\ z_j+g_j A_j w . \label{eq:update}
\end{align}
Here $g_j$ is component $j$ of the current row, $\Pi_j$ is an orthogonal projection in task space, and $z$ on the right is the whole old estimate. Here $a$ is the channel selected by~\eqref{eq:smoothed} or the scheduled pure action. The initial estimate is zero. The identity
\begin{equation}\label{eq:gain}
          PJ A_j^\top=A_j J_\epsilon A_j^\top
                    =P G_\epsilon(J)\Pi_j G_\epsilon(J)P
\end{equation}
makes the cross moment and the squared norm of the estimate track the same matrix. In the scalar model one may instead omit regularization and directly add $g_j b_{a,P}$ on active rows. Then~\eqref{eq:gain} holds with the gain $P$ on those rows, including when $J=0$.

\lead{Cycling the coordinates.}
If $\alpha=0$, use the zero estimate and a predetermined order of categories. This requires no data-dependent bits. Otherwise let $l=\lceil\log d\rceil$. Split each stage of positive limiting duration into $l$ cycles and each cycle into $l$ slots of equal lengths up to rounding. Freeze $P,J$ at their deterministic start-of-cycle values. Divide the $d$ features into $l$ fixed groups of nearly equal size. Diagonalize $D$ with eigenvalues $\rho_b$, and choose integers $n_b$ between zero and $l$ with $n_b/l\to\rho_b$. In slot one, activate eigendirection $b$ on the first $n_b$ groups. Shift the groups cyclically by one in each successive slot. The mask $\Pi_j$ projects onto the active eigendirections in row $j$. Each row receives direction $b$ for exactly $n_b$ of the $l$ slots. The time average of its mask over a cycle is $D+o(1)$ uniformly on every row, while the sum of the ranks in any slot is at most $m_d=\sum_b n_b\lceil d/l\rceil$.

\lead{Encoding.}
At each slot change use an orthonormal basis of task space in each row whose first $\rank\Pi_j$ axes span a space containing $\im A_j$. These bases depend only on the program and clock. Round all entries in the new bases, and after each in-slot update round the active entries only. Use independent unbiased random rounding between neighbors on dyadic grids with
\[
      b_c=\lceil2\log_2\log d\rceil,\qquad
      b_f=\lceil\tfrac12\log_2 d+\log_2\log d\rceil
\]
fractional bits on dormant and active entries respectively. Test the norm after rounding. Return zero on failure if a candidate state ever exceeds $3\sqrt{rd}$ in Frobenius norm. Encode each scalar with a sign bit, the whole part of its magnitude in unary with a terminator, and the prescribed fractional bits. Whole parts sum to at most $\sqrt{rd}\|z\|_F\le3rd$. Including a failure symbol the state uses at most
\begin{equation}\label{eq:bits}
                 \tfrac12 m_d\log_2 d+O_r(d\log\log d)
\end{equation}
bits. To enforce the exact budget even at full trace, put $C_d=\lceil d/l\rceil$ and reserve $H_d=(5+b_c)rd+O(\log d)$ bits. The logarithmic allowance covers the failure flag, category counters and date at which the writer freezes, so that the last basis can be recovered. Set
\[
 \tau_d=\min\left(1,\frac{(B-H_d)_+}{\alpha l C_d b_f}\right),
 \qquad n_b=\lfloor l\tau_d\rho_b\rfloor .
\]
Then $\tau_d\to1$ by~\eqref{eq:asym}, since $H_d=o(d\log d)$, $l C_d/d\to1$ and $\alpha>0$. For all large $d$, the length is at most
$H_d+m_d b_f\le H_d+\alpha l C_d b_f\tau_d\le B$.
Each $n_b$ changes by $o(l)$ from the unscaled floor. Unequal slot lengths change the time fractions by at most $l$ divided by the cycle length, also vanishing. The code uses linear total work for the unary fields. Outside gate and conditional mean evaluation, the precomputed schedule and scalar arithmetic and rounding primitives, the update takes $O_r(d)$ word operations when fields of $O(\log d)$ bits occupy a word. The memory model imposes no assumptions on the time needed to access an arbitrary channel.
\subsection{Following the prescribed trajectory}

Fix the true frame. Put $x=\Theta^\top g$, $q=z^\top g$, $L=\Theta^\top z/d$ and $Q=z^\top z/d$. Conditional on the past $x$ is standard Gaussian, $q\mid x\sim\N(L^\top x,Q-L^\top L)$, and potential responses $(Y_a)_a$ to the finite list can be generated independently of $q$ given $x$. Work through the first cap exit, retaining the candidate at exit before the reset. Lemma~\ref{lem:smooth} gives bounded moments of all fixed orders for $w$ before the update. Regressing $g_j$ on $x$ and using Gaussian integration by parts conditional on $x,(Y_a)_a$ gives
\begin{equation}\label{eq:rowdrift}
  \E[g_j w]=d^{-1}\big[M\theta_j+N(z_j-L^\top\theta_j)\big],
  \quad M=\E[w x^\top],\quad N=\E[\nabla_q\bar w].
\end{equation}
Here $\bar w$ averages $w$ over the channel selection at given $q,(Y_a)_a$. The Jacobian has output rows and differentiates the selection probabilities too. The matrices $M,N,V=\E[ww^\top]$ are bounded and Lipschitz in $L,Q,P$ on the compact feasible region, with constants allowed to depend on $\epsilon,\eta$ and the fixed list. This uses the same Gaussian differentiation as in Lemma~\ref{lem:smooth}, with no inverse of $Q-L^\top L$.

It follows from~\eqref{eq:rowdrift} that the conditional drift of the whole raw update in~\eqref{eq:update} has Frobenius norm $O(d^{-1/2})$. The update has bounded second moment in this norm by Cauchy--Schwarz. Switch-rounding errors have squared norm bounded by $C_r d/\log^4 d$ and active rounding errors by $C_r/\log^2 d$. Over the entire stream their deterministic squared bounds sum to $O_r(d/\log^2d)$. They are centered given their input. In a cycle of length $O(d/l)$ the maximal inequality for the stopped matrix martingale and the drift bound therefore give
\begin{equation}\label{eq:cycle}
       \E\max_{i\text{ in cycle}}\|z(i)-z(\text{start})\|_F/\sqrt d
                                                    =O(l^{-1/2}).
\end{equation}
Use a constant stopped continuation at the candidate if necessary. No bound on the largest coordinate of $\Theta$ has been used.

The linear terms of the conditional drifts of $L,Q$ per unit time $i/d$ are, respectively, sums over $j$ of
\[
       \theta_j\E[g_jw]^\top A_j^\top,\qquad
       z_j\E[g_jw]^\top A_j^\top+A_j\E[g_jw]z_j^\top .
\]
The quadratic drift in $Q$ differs from $d^{-1}\sum_j A_j V A_j^\top$ by $O(d^{-1/2})$, by grouping the at most $2^r$ distinct masks, using $\Var(\sum_{j\in E} g_j^2)\le2/d$ for each group $E$ and applying Cauchy--Schwarz. These drifts are bounded. Replacing $z$ by its value at the start of the cycle in them costs at most $C\|z-z(\text{start})\|_F/\sqrt d$ by~\eqref{eq:rowdrift} and Cauchy--Schwarz. The integrated error over all complete cycles is $o_p(1)$ by~\eqref{eq:cycle}. An incomplete cycle at any prefix costs $O(1/l)$ in integrated drift.

At the frozen state the cycle averages of the linear terms replace $A_j$ by $\bar A=PJ J_\epsilon^{-1/2}D J_\epsilon^{-1/2}$ up to uniform $o(1)$. They become $\E[xw^\top]\bar A^\top$ and $\E[qw^\top]\bar A^\top+\bar A\E[wq^\top]$. On $L=Q=I-P$ the missing $x-q$ is independent of $q$ and the gate coins, with covariance $P$. Thus
\[
        \E[xw^\top]=PJ,\qquad \E[qw^\top]=0,\qquad V=J_\epsilon .
\]
By~\eqref{eq:gain} the averaged quadratic part also equals $PJ\bar A^\top+o(1)$, since the expression becomes linear in $\Pi_j$ there. Both total drifts therefore agree with $-\dot P=P G_\epsilon(J)D G_\epsilon(J)P$ on the prescribed trajectory. Off it the error is bounded by $C(\|L-(I-P)\|_F+\|Q-(I-P)\|_F)+o(1)$ at the cycle start, by the Lipschitz bounds including that for $V$.

Raw Gram martingale differences have summed second moments $O(1/d)$ by bounded fourth and higher moments of $w$, the row norm and the finitely many masked projections of the frame and estimate. Rounding cross terms are centered and have summed variance $o(1)$ since each squared rounding bound is multiplied by at most $C/d$ in this estimate, using the conditional second moment of the unrounded matrix. Purely quadratic rounding terms total $o(1)$. The maximal inequality and discrete Gronwall over cycles now give uniform convergence in probability of $L,Q$ to $I-P(t)$ through the first candidate exit. Since $\tr(I-P(t))\le r$, the exit probability vanishes. All estimates are uniform over the true frame. 
\lead{Meeting quotas.}
For the before-row construction, round schedule lengths and change $o(d)$ dates in the successive approximation limit to meet exact counts. Replace short portions of excess categories in place using a fixed representative per missing category. The stability proof comparing integrated factors at the intended precision shows that changing a small total duration has a vanishing effect.

For the after-row construction, nominal category counts divided by $d$ converge uniformly to the integrated proportions of the chosen schedule. Indeed their conditional expectations have the same Lipschitz continuity in $L,Q,P$ by Gaussian differentiation, take the prescribed values on the target, and the bounded martingale errors divided by $d$ vanish. First mix each policy with probability $\delta>0$ of choosing a fixed representative per category in proportions $s_j/T$, independently of the row. This changes each $J_\pi$ by $O(\delta)$, so the perturbation of the trajectory vanishes with $\delta$ by the factor argument. Plan to stop writing at $T-\tau$, for $0<\tau<T$. Use a schedule with total category errors below $\delta \tau\min_j s_j/(3T)$. At every date before the planned stop each category has a positive limiting reserve, since the mixture assigns at least $\delta\tau s_j/T$ mass to the last interval. If any quota is exhausted early, stop writing and spend the remaining quotas arbitrarily. This early event has probability tending to zero. At the planned stop do the same in any case. Keep the frozen estimate coded in its last basis, recording the stopping date with the counters. On a cap failure output zero and complete all quotas in a fixed priority order. The final freeze costs $O(\tau)$ in overlaps. Category counters need $O(\log d)$ bits, absorbed in~\eqref{eq:bits}. At zero working fraction a fixed ordering suffices. Taking the approximations away by diagonalization proves~\eqref{eq:overlap}.

For prediction, apply $(I-P)^{\dagger/2}$ to $z^\top g_*$ for each test row, adding independent standard Gaussian noise on $\ker(I-P)$. Conditional on $\Theta,z$, the joint Gaussian covariance of the resulting observations and the true test projections converges in probability to that of~\eqref{eq:experiment}. The limit is positive definite since $P\succeq e^{-T}I$. Continuity in total variation and bounded convergence give the attaining direction of Theorem~\ref{th:decision}.\fin

\section{Posterior projections after a finite record}\label{sec:proj}

We turn to the lower bound. Write $\KL$ for relative entropy and $h$ for differential entropy when used as a function. Let $h_{\rm G}=\tfrac12\log(2\pi e)$.

\lead{Observe transitions.}
For the lower bound use the new state itself as a finite response $Y_i$. Given the old state, tape, date and row, push the chosen channel through the actual update. This leaves the trajectory and all category counts unchanged. At each fixed history and row this response has a kernel on the latent input, possibly different for every row. Its conditional mean of the missing vector is denoted by $b^\circ$. Its conditional score second moment cannot exceed that of the original response in PSD order, by conditional Jensen. We will use this inequality at the final comparison of rates.

\subsection{Extra information for the analyst}

Divide the stream into proof blocks of lengths $k\asymp\mu d$ at fixed small $\mu>0$. They are unrelated to the construction in Section~\ref{sec:writer}. Retain for analysis the history $H$ of states at the boundaries so far, including the current state, and the cumulative category counts at each boundary. This record has $o(d^2)$ bits at every fixed mesh. The learner's access to data is unchanged.

Independently draw $\ell$ uniformly in $\{0,\ldots,L_0-1\}$ for $L_0=\lfloor\lambda d\rfloor$, $0<\lambda<1/8$. Take $\ell$ independent Gaussian rows $B_\ell$ with the same law as the design. Use these side rows at all boundaries, hidden from the algorithm. A context and its posterior parameters are
\begin{equation}\label{eq:context}
 C=(U,H,\ell,B_\ell,B_\ell\Theta),\qquad
 m=\E[\Theta\mid C],\qquad R=I-m^\top m/d .
\end{equation}
Then $R=\E[(\Theta-m)^\top(\Theta-m)/d\mid C]$. Write $\Pi$ for projection off the side rows, $p=d-\ell$, $s=p/d$, $m_0=(I-\Pi)\Theta$ and $S_0=dI-m_0^\top m_0$. Given the side data, before conditioning on $H$, the reference law $\gamma$ of $\Theta$ is that of $m_0+V S_0^{1/2}$ with $V$ a uniform orthonormal $r$-frame in the $p$-dimensional complement. This follows by invariance under rotations in the complement. Below $\E_C$ means expectation at a fixed context.

We record two facts uniform in fixed $\ell\le d/4$. First,
\begin{equation}\label{eq:side}
     S_0/d=sI+O_p(d^{-1/2}),\qquad
     \PP(S_0/d\nsucceq I/4)\le e^{-c d}.
\end{equation}
Indeed each fixed unit direction has squared projected length with the beta law of parameters $p/2,\ell/2$ after normalization, or one for $\ell=0$. Use Gaussian chi-square tails and a fixed finite net on the unit sphere of $\R^r$. Second, all fixed moments of $|\log\det(S_0/d)|$ are uniformly bounded. For each successive unit frame column the squared distance of its projection from the preceding projected columns is the squared length off both the side space and the earlier columns. Given the earlier columns, this is a beta projection in the orthogonal complement of those columns, of rank at least $p-r$. Its negative first moment is bounded uniformly. Multiply these distances for the determinant and iterate the conditional estimate.

\subsection{Small posterior sets}

\begin{lemma}\label{lem:small}
For any fixed finite list of deterministic record dates up to $(T+1)d$, let $f_H$ be the posterior density relative to $\gamma$ given the record, side information and tape. There are $A_T,a_T>0$ such that for every fixed $\ell\le d/4$ and all sufficiently large $d$,
\begin{equation}\label{eq:small}
                    \PP\{\log f_H(\Theta)>A_Td\}\le e^{-a_Td}.
\end{equation}
The constants can depend on $r,T$. The starting dimension can also depend on the fixed number of record times.
\end{lemma}

\noindent\textbf{Proof.}
Fix the side data and tape with $S_0/d\succeq I/4$. For sets $E_h$ indexed by records with $\gamma(E_h)\le e^{-A_Td}$ we bound the chance that $\Theta\in E_H$. Taking the sets where the densities exceed $e^{A_Td}$ and using~\eqref{eq:side} will give the claim.

Consider one interval of $k\le d/(32r)$ fresh rows $G$, starting from a prior bounded by $e^{Ad}\gamma$. Any selection based on the data can be made from exact projections and fresh coins, including adaptive choice of types. Center at $m_0$. Temporarily add independent $\N(0,\epsilon^2)$ noises to the $kr$ clean entries, $0<\epsilon\le1$. Write $p_G$ for the resulting predictive density given $G$. At the sampled point $y$, $p_G(y)\ge e^{-Cd}$ except with exponentially small probability. Indeed $\|y\|_F\le C'\sqrt d$ except with exponentially small probability by the Gaussian law at fixed signal, and this ball in $kr$ dimensions has volume at most $e^{C''d}$.
For a fixed set $E$ let $p_{G,E}$ be the subdensity from signals in it. Take $u=\lfloor d/(32r)\rfloor$. On the event of good density the expected $u$th power of the posterior mass of $E$, counting zero outside, is at most
\[
       e^{Cd(u-1)}\E_G\int p_{G,E}(y)^u\,\dd y.
\]
Expand using $u$ independent signals $\Theta_j$. The integral of the product of their conditional densities is the density at zero of the $u-1$ differences from the first noisy projection matrix. After averaging over $G$, each row of concatenated differences has covariance $D^\top D/d$ plus a positive noise covariance, for $D=[\Theta_j-\Theta_1]_{2\le j\le u}$. Dropping the noise increases the density at zero. Bounding each prior by $e^{Ad}\gamma$ gives the upper bound
\begin{equation}\label{eq:mom}
 e^{C_Adu}\E_{\gamma^{\otimes u}}\!\left[
       \prod_{j=1}^u\1_E(\Theta_j)\,\det(D^\top D/d)^{-k/2}\right]
       \le e^{C'_Adu}\gamma(E)^{u/2}.
\end{equation}
For the inequality use Cauchy--Schwarz. Factor out $\det(S_0/d)^{u-1}$ from the normalized Gram determinant, leaving differences of unit frames. In Gram--Schmidt order, each successive height is at least the distance of the new unit column from the span of all prior frames and earlier columns of its own frame. Conditional on preceding columns its law before projection is uniform on a sphere in dimension at least $p-r$, and the remaining projection has rank at least $p-ur$. A squared length on a rank-$a$ subspace in dimension $b$ has negative integer moment of order $k$ equal to $\prod_{j=1}^k(b-2j)/(a-2j)$, at most $C^k$ here. Iteration bounds the determinant moment.

For a list of $\exp(o(d^2))$ sets, bound the expected maximum posterior mass on the good event by the $u$th root of the sum of the moment bounds. If every reference mass is at most $e^{-A'd}$ for sufficiently large $A'$ depending on $A$, the probability of any successful selection is exponentially small. This holds for clean projections by taking $\epsilon\to0$ at each fixed dimension. Indeed for almost every $G$, the projections under the prior have a density since $k+r<p$ and the rows on the residual space have rank $k$. Expose successive unit frame columns, whose projections have densities almost surely, and multiply on the right by $S_0^{1/2}$. Each subdensity convolved with the small noise converges in $L^1$. There are finitely many sets, so success of any fixed measurable selection kernel converges.

Iterate over a bounded number depending only on $T,r$ of intervals of length at most $d/(32r)$, starting with $A=0$. Include each interval's ending state and the requested records so far. Conditional on such a history discard the part of the posterior above the preceding density threshold. Its mass averaged over histories is exponentially small by induction. Histories losing more than half their mass have exponentially small probability as well. On the others renormalization costs at most a factor two in density. Apply the interval result to the sets for possible extended histories, using the original posterior to define these sets. Only their reference masses are needed. Restore the discarded probability to obtain the next threshold. Each list costs $o(d^2)$ bits and the last selection can ignore extra records. The bounds are uniform in these dates. Thus when a calculation needs one extra site, we include its specified date and average the resulting estimates. There is no union bound over the stream. This proves~\eqref{eq:small}.\fin

\lead{Conditional version.}
We will reuse this proof with additional fixed side data. It requires only a reference uniform frame in a known subspace of dimension at least $d/2$, with a known offset and a normalized Gram bounded above and below by positive constants. Overall scaling of the frame can also be changed by a known factor by subtracting the offset from the clean data and rescaling. Given the signal and side data the training rows must still be fresh. The records may use side data fixed in this conditioning. They need only have $\exp(o(d^2))$ possibilities at each of a fixed number of boundaries, and be generatable from the last such record and the intervening data. One may group consecutive short blocks into intervals of length at most $d/(32r)$ without splitting a block. For a sufficiently fine mesh the number of intervals in the induction is then bounded just in terms of $r,T$, so the constants are uniform in that mesh.

\subsection{A fresh projection is nearly Gaussian}

For a fresh row $g$ write $p_{C,g}$ for the conditional density of $u=\Theta^\top g$ given $C,g$. Let $h_j(C)$ be the entropy of a further clean projected vector conditional on its row and on $j$ preceding fresh rows and clean values, averaged at $C$. By exchangeability and conditioning $h_{j+1}(C)\le h_j(C)$. The posterior is absolutely continuous relative to the frame reference and $R$ is positive definite almost surely. Averaging the conditional second moment around $m^\top g$ gives
\begin{equation}\label{eq:entropy0}
 h_*(R)-h_0(C)=\E_g\KL(p_{C,g}\,\|\,\N(m^\top g,R)),\qquad
                       h_*(R)=r h_{\rm G}+\tfrac12\log\det R .
\end{equation}

\begin{lemma}[Projection estimates]\label{lem:proj}
For fixed $\ell\le d/4$, $\E[(\log^+ p_{C,g}(u))^2]\le C_T$. For randomized $\ell$ at each fixed mesh, with $E=\Theta-m$, and $Q_C$ any context-measurable orthogonal projection of bounded rank,
\begin{align}
 E^\top E/d&=R+o_p(1),\qquad
                   \E\|Q_C E\|_F^2/d\longrightarrow0,\label{eq:rad}\\
 \E\big[\1_{\{R\succeq cI\}}(h_*(R)-h_0(C))\big]&\longrightarrow0
                                      \quad (c>0).\label{eq:pin}
\end{align}
For $0\le j\le d/4-L_0$,
\begin{equation}\label{eq:slide}
          0\le\E[h_0(C)-h_j(C)]\le C_T j/L_0 .
\end{equation}
\end{lemma}
\noindent\textbf{Proof.}
Let $x,x'$ be independent signal draws at a context. For $u=x^\top g$ let $x^+$ be an independent posterior draw given $C,g,u$. For nonnegative measurable $f$ one has the identity
\begin{align}
 \E_C[p_{C,g}(u) f(g,x,x^+)]
    &=\E_{x,x'\mid C}\left[D(x,x')\,
      \E_g[f(g,x,x')\mid (x-x')^\top g=0]\right],\label{eq:pair}\\
 D(x,x')&=(2\pi)^{-r/2}\det\!\big((x-x')^\top(x-x')/d\big)^{-1/2}.\nonumber
\end{align}
Both sides integrate over equal projections. To verify this first test products of bounded continuous functions of $g,x,x'$ separately. Replace the equality condition by a centered Gaussian density of covariance $\epsilon^2 I$ at the difference. At fixed $g$ this is convolution of the two weighted projection densities, converging in their $L^2$ pairing. The ordinary projection density is bounded by a context-dependent constant times $\|\Pi g\|^{-r}$, integrable over $g$. Indeed the posterior is bounded by the reciprocal probability of the record given side data and tape, and the projection of a uniform frame at a fixed nonzero row has the density of the first $r$ coordinates of a uniform spherical point, scaled and linearly transformed. At fixed $x,x'$ ordinary Gaussian conditioning gives the right side in the limit, dominated by a constant times $D(x,x')$, integrable by the determinant estimate below. Equality extends to nonnegative measurable tests by uniqueness of finite measures.

\lead{Integrability.}
Put $u_0=\lfloor d/(32r)\rfloor$. Under $\gamma^{\otimes2}$,
\[
      (\E D(x,x')^{u_0})^{1/u_0}
                            \le C_r \det(S_0/d)^{-1/2}
\]
by the inverse moment calculation in~\eqref{eq:mom}. Thus for any subprobability with density bounded by $A$ relative to $\gamma$, the squared $L^2$ norm of its projection density, averaged over $g$, is at most $C_r A^{2/u_0}\det(S_0/d)^{-1/2}$. Indeed use the same convolution identity for a subprobability and apply H\"older with exponent $u_0$ on the determinant factor, interpolating the other density factors between their mass and cap.

Taking $A$ to be the reciprocal record probability first gives a polynomial bound in $d$ for $\E[(\log^+ p_{C,g}(u))^4]$. Explicitly at each context the conditional tail at $y>0$ is at most $\min(1,C_r A^{2/u_0}\det(S_0/d)^{-1/2}e^{-y})$. Integrate this bound and use the log determinant moments and $\PP(\log A>z\mid\text{side data},U)\le\min(1,N e^{-z})$ for $N=\exp(o(d^2))$ possible records. Now truncate the posterior to $f_H\le e^{A_T d}$ and $S_0/d\succeq I/4$. Its projected subdensity $p^{\rm good}$ has bounded averaged squared $L^2$ norm uniformly at each context. The expected fraction of discarded density at the sampled point equals the average discarded mass, exponentially small by~\eqref{eq:side} and Lemma~\ref{lem:small}. Thus $p_{C,g}(u)\le2p^{\rm good}(u)$ except on an exponentially rare event. On that event use Cauchy--Schwarz and the crude fourth moment, and elsewhere use $(\log^+ w)^2\le Cw$ and the squared-density bound. This proves the stated second moment. It bounds the averaged entropies below uniformly. They are finite on both sides by the second moment of the projection.

Averaging $h_j(C)$ at fixed $\ell$ gives the averaged first increment with $\ell+j$ side rows because the history was generated without them. Telescope this nonincreasing bounded sequence over the random side count to obtain~\eqref{eq:slide}.

\lead{Concentration after an extra projection.}
For one column let $\Sigma$ be its covariance at $C$ and let $\mu,\mu^+$ be its posterior means before and after one more exact vector projection. For this display only, $\mu$ denotes a mean. The posterior mean performs at least as well as linear regression on the extra scalar projection of that column. Consequently
\begin{equation}\label{eq:drop}
 \frac d{L_0}\ge \E\|\mu^+-\mu\|^2
       \ge \E\frac{g^\top\Sigma^2g}{g^\top\Sigma g}
       \ge\frac13 \E\frac{\tr\Sigma^2}{\tr\Sigma}.
\end{equation}
The first bound telescopes the squared mean norms. For the last use Cauchy--Schwarz in $g$ and $\E_g[(g^\top\Sigma^2g)(g^\top\Sigma g)]\le3\tr(\Sigma^2)\tr(\Sigma)/d^2$. Zero variance contributes zero. The same estimate with the side count shifted by one holds for the updated covariance. Since $\tr\Sigma\le d$, in both cases $\E\tr(\Sigma^2)=O_\lambda(d)$. Hence $\E\|\Sigma\|_{\op}=O_\lambda(\sqrt d)$. This proves the projection assertion of~\eqref{eq:rad} column by column. The Gram assertion follows from $E^\top E/d-R=-(m^\top E+E^\top m)/d$ by taking the projection onto $\im m$.
Before density weighting on the left side of~\eqref{eq:pair}, $x,x^+$ have the same marginal given $C$. Conditional on the extra projection they are independent posterior draws. Their cross Gram centered at the updated mean has entries with second moments given by the traces of products of the corresponding updated column covariances, averaging to $O_\lambda(d)$ by Cauchy--Schwarz. Moving the centers back to $m$ costs $o_p(d)$ by~\eqref{eq:drop}. Thus with probability tending to one this pair satisfies the event $\mathcal T$ that the two error Grams divided by $d$ differ from $R$ by at most $\eta_d$ and their cross Gram divided by $d$ has norm at most $\eta_d$, for some deterministic $\eta_d\downarrow0$ sufficiently slowly.

\lead{Entropy of a typical projection.}
Write $p'=p_{C,g}(u)$ and $q'=\phi_R(u-m^\top g)$. Multiply $p'$ by the conditional probability of $\mathcal T$ given $C,g,x$ to obtain $p''$. Then $p''/p'\to1$ in probability. On $R\succeq cI$ apply~\eqref{eq:pair} to $\1_{\mathcal T}/q'$. On the right, for pairs satisfying $\mathcal T$, the Gaussian difference has covariance $2R+o(1)$, and the conditional covariance of $(x-m)^\top g$ at zero difference is $R/2+o(1)$ by the Gaussian conditioning formula. Thus $D$ times the conditional expectation of $1/q'$ is $1+o(1)$ uniformly on these pairs. Indeed at the limiting matrices the latter expectation is $(2\pi)^{r/2}\det(R)^{1/2}2^{r/2}$, by a Gaussian integral with the standardized covariance $I/2$. Consequently
\[
         \E[\1_{\{R\succeq cI\}} p''/q']\le(1+o(1))\PP(R\succeq cI).
\]
Outside an event of vanishing probability $p''\ge(1-o(1))p'$. There use $\log(p'/q')\le p'/q'-1$ and the last inequality. On the exceptional event use the positive-log second moment and the bounded second moment of $\1_{\{R\succeq cI\}}\log q'$ from Gaussian fourth moments. The expected log ratio restricted to $R\succeq cI$ is nonnegative by~\eqref{eq:entropy0} and at most $o(1)$, proving~\eqref{eq:pin}.\fin

\subsection{A block of observations}

Let $G$ consist of the $k$ new rows. Use $q=Gm$, $A=G(\Theta-m)$, and identify rows $q_i,A_i$ with column vectors when used as channel inputs. Denote the true law by $\mathbb P$ and define a null law $\mathbb Q^0$ at the context. It draws $G$ as usual, draws independent $\N(0,R)$ rows of $A$ independently of $G$, and generates responses by the actual gate and induced transition kernels on $q_i+A_i$. A running event $\mathcal A$ is any context-measurable event contained in $\{R\succeq cI\}$, with $c>0$ fixed. Write $\E_{\mathcal A}W=\E[\1_{\mathcal A}W]$ without normalization. By Lemma~\ref{lem:proj},
\begin{align}
 \E_{\mathcal A}\KL(\mathbb P_{G,A\mid C}\|\mathbb Q^0_{G,A\mid C})
   &=\E_{\mathcal A}\left[k h_*(R)-\sum_{j<k} h_j(C)\right]\nonumber\\
   &\le k\big(o_d(1)+C_T k/L_0\big)=o(k).                     \label{eq:blockclean}
\end{align}
Here $o_d(1)$ vanishes at a fixed mesh. This comparison averages over the signal given the context. The next steps will compare laws that include the signal itself.

\subsection{What an arbitrary gate can correlate with}\label{sec:tall}

A gate may use every coordinate of a row. Small errors in individual coordinates could accumulate, so we will need an estimate in vector norm. At a site in a running block let $\mathcal B=\sigma(C,S_{i-1})$ for the current site $i$. Let $\E_-$ condition also on the signal and all past observations. Write
\[
       w=\sqrt d\,g,\qquad B_0=(\Theta-m)/\sqrt d,\qquad A=B_0^\top w .
\]
Here $A$ denotes one missing vector. Under the site average $\E_0$ at $\mathcal B$ the null $A\sim\N(0,R)$ is independent of the standard $w$.

\begin{lemma}[Linear correlations]\label{lem:tall}
For any measurable $f=f(\mathcal B,w,A)$ bounded by one in absolute value,
\begin{align}
        \E_- f&=\E_0 f+o(1),\nonumber\\
        \E_- w f&=\E_0 w f+B_0 R^{-1}\E_0 A f+o(1).             \label{eq:tall}
\end{align}
Errors vanish in mean norm weighted by $\1_{\mathcal A}$, uniformly over tests, sites and blocks as $d\to\infty$ then $\mu\downarrow0$ at fixed $\lambda$. Independent response coins may be integrated out in $f$.
\end{lemma}

\noindent\textbf{Proof.}
First, at $\mathcal B$ the divergence of the actual fresh $(w,A)$ from its null vanishes in running expectation. For this comparison use a new independent row. The entire clean block with independent response coins is more informative than the preceding state. Cross-entropy against the null averages exactly as at $C$, so the divergence is bounded by $\E_{\mathcal A}[h_*(R)-h_k(C)]$. Apply~\eqref{eq:pin} and~\eqref{eq:slide}.

Second, any rank-$l$ projector $Q$ measurable at $\mathcal B$ satisfies
\begin{equation}\label{eq:short}
             \E\|QB_0\|_F^2\le rk/L_0+r\sqrt{3l/L_0}.
\end{equation}
Use unstopped records. Enlarge the conditioning to the whole clean block with independent response coins. The squared shift of the posterior mean from $m$, divided by $d$, averages at most $rk/L_0$ by telescoping over the side count. Each column covariance $\widehat\Sigma$ at this enlarged conditioning has $\E\tr\widehat\Sigma^2\le3d^2/L_0$ by~\eqref{eq:drop} with counts shifted by $k$. Apply Cauchy--Schwarz to its trace against $Q$. This proves~\eqref{eq:short}, which vanishes for $l=o(d)$ after mesh refinement at fixed $\lambda$. For two independent posterior draws $B_0,B_1$ at $\mathcal B$ the individual Grams approach $R$ by~\eqref{eq:rad} and their cross Gram vanishes by~\eqref{eq:short}. Indeed the same estimate holds with extra independent randomization given $\mathcal B$, by averaging over the randomization.
Take a scalar $v=v(\Theta,\mathcal B)$ of magnitude at most one or a vector of norm at most one with $B_0^\top v=0$. Put $\bar v=\E[v\mid\mathcal B]$ and $Z_v=v-\bar v$ in the scalar case, $Z_v=w^\top(v-\bar v)$ in the vector case. We claim
\begin{equation}\label{eq:signed}
    \E_{\mathcal A}\big|\E[Z_v\mid\mathcal B,w,A]\big|=o(1).
\end{equation}
Retain the posterior subprobability where its density at $\mathcal B$ relative to $\gamma$ is at most $\exp(A_Td)$ and $S_0/d\succeq I/4$. The discarded mass is exponentially small on average by Lemma~\ref{lem:small} with one extra record. Keep the original $\bar v$. Write $l(w,u)$ for the resulting signed density in $A=u$ at $w$ weighted by $Z_v$. By~\eqref{eq:pair} its integrated square averaged over $w$ equals the conditional expectation over two retained posterior draws of
\[
      D(\Theta,\Theta')\,\E_w[Z_v Z_{v'}\mid(B_0-B_1)^\top w=0].
\]
Indeed apply the identity to the product of the weights including both retention indicators and separate positive and negative parts. Subtracting $m^\top g$ from both projections translates the densities together. The conditional Gaussian second moments of the linear weights at zero difference are bounded.
The determinant factor on retained pairs is uniformly bounded in second moment by the inverse moment estimate and interpolation used for~\eqref{eq:pair}. Since the difference Gram approaches $2R$, replace the factor in running expectation by $(2\pi)^{-r/2}\det(2R)^{-1/2}$. In the vector case the remaining conditional factor is $(v-\bar v)^\top(I-Q_\Delta)(v'-\bar v)$ for $Q_\Delta$ the projection on the columns of $B_0-B_1$. Its $Q_\Delta$ term vanishes in running expectation. Indeed $B_0^\top v=0$, while $B_1^\top v$ and both products with $\bar v$ vanish by~\eqref{eq:short} and conditional independence, and the difference Gram stays nonsingular with high probability. Removing retention indicators now costs $o(1)$. The remaining product has zero conditional expectation by centering in both cases.

Thus the averaged squared integral tends to zero. On a fixed ball in $u$ this gives a vanishing absolute integral by Cauchy--Schwarz. Outside a large ball use the bounded second moment of $Z_v$ and Gaussian tails of $B_0^\top w$ since $\|B_0\|_F\le2\sqrt r$. Discarded mass costs $o(1)$ by the same bounds. This proves~\eqref{eq:signed}.

For the scalar claim of~\eqref{eq:tall} take $v$ the sign of the discrepancy, a function of $\Theta,\mathcal B$ since these determine the site law. Replace $v$ by $\bar v$ in its pairing with $f$ by~\eqref{eq:signed}, then use total variation from the divergence estimate above. This extends to $Af$ by truncation. For the tall vector project the discrepancy off the columns of $B_0$ and take $v$ to be its unit direction, zero at zero. Apply the vector case of~\eqref{eq:signed} and then the same divergence estimate to $w^\top\bar v f$ by truncating the scalar Gaussian factor. For the parallel component multiply by $B_0^\top$. Use the first claim for $Af$, the Gram approximation and~\eqref{eq:short} for the direction of $\E_0 wf$. Both tall first moments have bounded norm by Bessel's inequality so exceptional ill-conditioned Grams cost $o(1)$.\fin

\section{Smoothing the signal in the comparison}\label{sec:dither}

A learner can make a different measurement on every row. In particular a yes/no query can be the indicator of an arbitrarily fine union of intervals depending on the row. We will compress the \emph{posterior density of a projection} for use in a likelihood argument. There is no uniform small list of such densities at arbitrary resolution. To address this problem, introduce a noisy copy of the signal for the analyst. The training data themselves remain unchanged.

Let $U_0$ be the tape and all the original side data, including the count. In addition to $C$ let $\mathscr H$ record past block summaries. They may use $U_0$ but must be generated at each block from the starting record, that block's data and independent coins. Their joint range given $U_0$ has size $\exp(o(d^2))$ at fixed mesh. Write $M$ for all discrete records, so $(U_0,M)=(C,\mathscr H)$. Let $N$ be a $d\times r$ standard Gaussian matrix, and $\log\delta$ uniform on $[-b\log d,-a\log d]$ for
\[
          0<a<b<\min(1/2,1/r),\qquad
          x=\Theta+\delta\Pi N,\qquad \tau^2=s\delta^2 .
\]
The noise and scale are independent of each other and of all other draws. The \emph{same} $x,\delta$ are used at every block and are excluded from the records.

\begin{lemma}[Noisy copy]\label{lem:dither}
For fresh rows $G$ of a block of length $k$,
\begin{align}
\frac1k \E\KL\big(&\Law(G,G\Theta\mid C,\mathscr H,x,\delta)
              \,\big\|\,\Law(G,Gx+\tau Z_0\mid C,\mathscr H,x,\delta)\big)
                          \nonumber\\
 &=\frac r{2k}\E\sum_{j=0}^{k-1}\log\frac{s}{s-j/d}+o_d(1)
                                         =O_r(k/d)+o_d(1),            \label{eq:noise}
\end{align}
where $Z_0$ is an independent standard Gaussian matrix. Also the expected divergence of the initial law of $x$ given $U_0,\delta$ from $\N(m_0,(1+\delta^2)I_r\otimes\Pi)$ in column stacking is $o(d)$.
\end{lemma}

\noindent\textbf{Proof.}
For $0\le j\le k$ take $j$ extra side rows and exact signal projections $J_j$ independent of the training process given the signal. Let $P_j$ project off all side rows, $p_j=p-j$, $s_j=p_j/d$, $S_j=\Theta^\top P_j\Theta$ and $N_j=P_j N$. Take the mesh fine enough that $p_j\ge3d/4$. Put $\mathscr F_j=(U_0,M,x,\delta,J_j)$. At this conditioning the components of $\Pi N$ along removed directions are known.

\lead{A density bound under refinements.}
By the conditional version of Lemma~\ref{lem:small}, the posterior density $f$ after $M$ relative to the law given $U_0$ exceeds $\exp(A_Td)$ at the sampled signal with exponentially small probability. Hence $I(\Theta;M\mid U_0)=O_T(d)$, using the polynomial second moment of the log reciprocal record mass on the exceptional set. For any refinement $W_*$ conditionally independent of $M$ given $\Theta,U_0$, the updated density relative to the law given $U_0,W_*$ at the sampled point is
\[
             f_*(\Theta)=f(\Theta)
                   \frac{\PP(M\mid U_0)}{\PP(M\mid U_0,W_*)}.
\]
The ratio exceeds $e^z$ with probability at most $e^{-z}$ by summing over the records at fixed $U_0,W_*$. Thus the refined bound holds with $A_T+1$. The chain rule also gives $I(\Theta;M\mid U_0,W_*)\le I(\Theta;M\mid U_0)$.
\lead{The conditional noise mean.}
In residual coordinates given $U_0,J_j$ the signal has law $V S_j^{1/2}$ for a uniform frame $V$. Take $S'$ independently with the Gram law of a $p_j\times r$ standard Gaussian matrix. Compare the laws of $V S_j^{1/2}+\delta N_j$ and $V(S')^{1/2}+\delta N_j$ in these coordinates. The latter is centered Gaussian with covariance $(1+\delta^2)I$. Keeping $V,S'$ and then forgetting them bounds the expected divergence at fixed scale by
\[
  \frac{\E\|S_j^{1/2}-(S')^{1/2}\|_F^2}{2\delta^2}
       \le \frac{\E\|S_j-p_j I\|_F^2+\E\|S'-p_j I\|_F^2}{p_j\delta^2}
       \le C_r\delta^{-2}=o(d).
\]
Compare each root to $\sqrt{p_j}I$ eigenvalue by eigenvalue. The last bound uses Gaussian second moments and the beta variance for each fixed frame direction, with polarization for off-diagonals. For $j=0$ this proves the assertion about the initial law. It also bounds the averaged differential entropy of the smoothed signal below by $-O_r(d)$, since the Gaussian cross-entropy has such a lower bound. Conditioning further on $M$ costs at most $I(\Theta;M\mid U_0,J_j)=O_T(d)$. The upper entropy bound is $O_r(d)$ by the second moment.

Uniformly in $j$ at fixed mesh we now have
\begin{equation}\label{eq:meanNoise}
               \E\|\E[N_j\mid\mathscr F_j]\|_F^2=o(d).
\end{equation}
Indeed, at $u=\log\delta$ the derivative of the averaged entropy in residual coordinates given $U_0,J_j,M$ is the indicated squared mean averaged at that scale. For the conditional density $p_u$ of $P_j\Theta+e^u N_j$ we have $\partial_u p_u=e^{2u}\Delta p_u$ and $e^u\nabla\log p_u$ evaluated there equals minus the conditional mean of $N_j$. Integrate by parts, justified by Gaussian smoothing of a bounded signal at each dimension, and average the nonnegative derivative. The other coordinates of $x$ supply only independent noise and known offsets. The entropy bounds and the interval length $(b-a)\log d$ give~\eqref{eq:meanNoise}.

\lead{Density of a projection of the noise.}
Let $p'$ denote the density of $N_j^\top g$ at its sampled value given $\mathscr F_j$ and a fresh row $g$. We claim $\E[(\log^+p')^2]\le C_T$. It suffices by Jensen for $t(\log^+t)^2$ to prove this after also revealing the projection of $\Theta$ onto the columns of $P_j x$. Without $M$, the law off the side rows and these columns is uniform at its given Gram by invariance. There the signal and noise are proportional. The normalized noise Gram in this complement is
\[
          D_j=N^\top(P_j-\operatorname{proj}_{\im(P_jx)})N/d .
\]
Expanding block Gram determinants before and after adding $\delta P_jN$ to $P_j\Theta$ gives
\[
   \det D_j=\frac{\det(S_j/d)}{\det(x^\top P_j x/d)}
       \det\!\big(N^\top(P_j-\operatorname{proj}_{\im(P_j\Theta)})N/d\big).
\]
Thus $D_j$ has bounded inverse determinant moments of every fixed order for large $d$. It lies between fixed positive multiples of the identity except with exponentially small probability. Use the side beta calculation, the independent Gaussian Gram conditional on the true signal and side design, and the upper norm bound from $P_jN$ for $D_j$ and $P_j x$. All moment bounds here average over the original draws.

Use the refinement bound for $(J_j,x,\delta)$ and the additional projection of $\Theta$. The squared-density estimate after~\eqref{eq:pair} applies to any posterior subprobability capped at $A$ relative to the refined uniform frame. It gives an averaged squared density integral at most $C_r A^{2/u_0}\det(D_j)^{-1/2}$ over $g$, since the known shift does not matter. For the full density take the reciprocal refined record probability as cap. This gives a polynomial fourth moment for the sampled upper log as in Lemma~\ref{lem:proj}. The subdensity below the refined exponential cap and on good Grams has bounded squared integral. The discarded mass is exponentially small on average. The argument of that lemma proves the claimed log bound. Even the full squared integral is finite on average at each fixed sufficiently large dimension, since the reciprocal cap to the power $2/u_0<1$ has finite expectation conditionally on any refinement by the list bound. Mixture Jensen passes this finiteness to $\mathscr F_j$.
\lead{The chain rule at a random site.}
Take $j$ uniform on $0,\ldots,k-1$, recording the count. At $\mathscr F_j$ the next exact projection is equivalent to a projection of $\Pi N$. The proof of~\eqref{eq:drop} for a column covariance $\Sigma$ of this noise now gives $\E[\tr\Sigma^2/\tr\Sigma]\le3d/k$, also with $j$ shifted by one. Only the expected squared column norm is needed to telescope. Thus $\tr\Sigma^2/d^2=o_p(1)$ since $\tr\Sigma/d$ is tight.

In the pair on the left of~\eqref{eq:pair} applied to $N_j$ before density weighting, two draws share the extra fresh projection. Their common posterior mean has expected squared norm $o(d)$ by~\eqref{eq:meanNoise} at $j+1$ and the expected squared norm $r$ in the one newly known direction. Centered cross inner products have conditional second moments bounded by the geometric means of the two covariance square traces. Conditional Chebyshev with the bound truncated at one therefore shows that their cross Gram divided by $d$ vanishes in probability. The individual normalized Grams are $s_j I+o_p(1)$ by the original Gaussian marginal. The equal-projection identity applies here. Indeed the finite averaged squared integral just proved allows Gaussian convolution and $L^2$ convergence for the ordinary density. On the pair side the regularized Gaussian difference density at zero increases to the determinant factor. This proves integrability of the latter by monotone convergence, permitting the bounded product tests and measure extension of~\eqref{eq:pair}.

It follows as in the proof of~\eqref{eq:pin} that
\[
       h(N_j^\top g\mid \mathscr F_j,j,g)
                  =\E[r h_{\rm G}+(r/2)\log s_j]+o_d(1).
\]
Specifically at typical pairs the difference covariance is $2s_jI+o(1)$ and the common projection covariance at equality is $s_jI/2+o(1)$. Thus the determinant factor times the expected reciprocal centered Gaussian density of covariance $s_j I$ is $1+o(1)$. Use the upper log bound for $p'$ and Gaussian fourth moments on exceptional events. Cross-entropy against that Gaussian averages exactly to the leading term.

Finally transform the two clean laws in~\eqref{eq:noise} given $G,x,\delta$ into those of $G\Pi N$ and independent $\N(0,sI)$ rows. The first $j$ rows and values in the entropy chain are equivalent to $J_j$. The removed projection of $\Pi N$ contributes only a known shift. Hence the entropy per row is the last display with the randomized count, whereas the averaged cross-entropy per row is $\E[r h_{\rm G}+(r/2)\log s]$. Subtraction proves~\eqref{eq:noise}.\fin

\section{Information retained from a block}\label{sec:replicas}

Given the context $C$ and data $\mathsf D=(G,Y)$ of one block, the null posterior $\mathsf L$ of the clean residuals $A$ is a product. The likelihood factors through the successive transition kernels, which on a given path depend on the missing vectors only through their respective sites. Write $b_i=b^\circ_i(q_i,Y_i)$ for the mean at site $i$, suppressing its dependence on the row and past. Put
\[
   h_i=R^{-1}b_i,\qquad J_i^\circ=\E_0[h_i h_i^\top]
\]
with the null expectation at the past \emph{before} seeing the current row. Denote the matrix of rows $b_i$ by $b_{\rm mat}$. By the chain rule,~\eqref{eq:blockclean} gives
\begin{equation}\label{eq:post}
  \E_{\mathcal A}\KL(\mathbb P_{\mathsf D\mid C}\|\mathbb Q^0_{\mathsf D\mid C})
       +\E_{\mathcal A}\KL(\mathbb P_{A\mid\mathsf D,C}\|\mathsf L)=o(k).
\end{equation}

\begin{proposition}[Block information]\label{prop:message}
Let $Z$ be a discrete message computed from $\mathsf D,C$ and fresh randomness independent also of the summaries and the added noise, with conditional Shannon entropy $H(Z\mid C)=o(d^2)$ at fixed mesh. With $x,\delta,\mathscr H$ of Section~\ref{sec:dither},
\begin{align}
        \E_{\mathcal A} I_{C,\delta}(x;Z)
                 &\le \tfrac12\E_{\mathcal A}\sum_{i=1}^k\tr(RJ_i^\circ)+o(k),
                                                      \label{eq:message}\\
        \E_{\mathcal A} I_{C,\delta,x}(Z;\mathscr H)&=o(k). \label{eq:previous}
\end{align}
Subscripts mean mutual information at the indicated conditioning.
\end{proposition}

For clean observations the allowance in~\eqref{eq:message} is at most half a nat per latent coordinate per example. The trace discounts what the transition leaves unresolved. Equation~\eqref{eq:previous} is needed because given $x$ the true signal remains uncertain. The past summaries could in principle affect future data even at a specified learner state.

\subsection{A probability law given the noisy copy}

Extend the null at one site by $B=A+\tau z$, with $z$ standard Gaussian independent of all other variables. Write $R_+=R+\tau^2I$ and $L_i$ for the conditional density of $B$ given the full row, past and observed transition under this extended null. It is a mixture of Gaussians of covariance $\tau^2 I$. Write $p(\mathsf D)$ and $l(\mathsf D)$ for the actual and null predictive densities at $C$ against fresh Gaussian rows and counting measure on the answers.

For a given $x$ define an auxiliary law $\widehat{\mathbb Q}_x$ by fresh rows and the original transition kernels using the conditional law of $A$ given $B_i=(x-m)^\top g_i$ in the extended null. By Bayes' formula its density is
\begin{equation}\label{eq:aux}
            l(\mathsf D)\prod_i L_i(B_i)/\phi_{R_+}(B_i).
\end{equation}
Its averaged divergence cost even with the augmented history is $o(k)$. Indeed put $H=RR_+^{-1}$. The conditional input law in~\eqref{eq:aux} is $\N(HB_i,\tau^2 H)$ for the missing vector. Compared to the $\N(B_i,\tau^2 I)$ reference of~\eqref{eq:noise}, the expected negative log density on the true missing vector changes by exactly $\tfrac12\log\det H\le0$ per site, averaged at $C,\delta$. This follows since the second moments of $A_i,B_i$ are $R,R_+$ and their cross moment is $R$, after integrating the summaries and the signal. Apply data processing to the clean block. The running event depends only on $C$, so with
\[
 \kappa=\E_{\mathcal A}\KL(\mathbb P_{\mathsf D\mid C,\delta,x}
                  \,\|\,\widehat{\mathbb Q}_x),\qquad
 \beta=\E_{\mathcal A}\KL(\mathbb P_{\mathsf D\mid C}
                  \,\|\,\mathbb Q^0_{\mathsf D\mid C})
\]
we have by the chain rule
\begin{align}
   \kappa+\E_{\mathcal A} I_{C,\delta,x}(\mathsf D;\mathscr H)
         &=\E_{\mathcal A}\KL(\mathbb P_{\mathsf D\mid C,\delta,x,\mathscr H}
                         \,\|\,\widehat{\mathbb Q}_x)=o(k),\nonumber\\
   \E_{\mathcal A}\log\frac{p(\mathsf D\mid C,\delta,x)}{p(\mathsf D)}
         &=\E_{\mathcal A}\sum_i\log\frac{L_i(B_i)}{\phi_{R_+}(B_i)}
                                                        +\kappa-\beta .\label{eq:auxcost}
\end{align}
The first line proves~\eqref{eq:previous}.
\subsection{One density code shared by many posterior draws}

Given $\tau$, there is a list $\mathcal L_\tau$ of probability densities with $\log|\mathcal L_\tau|=o(d)$ from which each $L_i$ admits a measurable approximation satisfying
\begin{equation}\label{eq:code}
 \log\frac{L_i(u)}{\widetilde L_i(u)}\le
        o_d(1)+C(\log d+\|u\|^2)\1_{\{\|u\|>\log d\}} .
\end{equation}
Round centers of norm at most $2\log d$ to a grid of spacing $\tau/(\log d)^2$ and inflate the variance by $1+1/\log d$. Completing squares bounds each original Gaussian by $1+o(1)$ times its replacement, uniformly in the argument. For $m_d$ grid cells round their mixing masses up in multiples of $1/(m_d\log d)$, add a standard Gaussian with mass $1/\log d$, and normalize. The normalizing divisor is at most $1+2/\log d$. The log list size is $O(m_d\log d)=o(d)$ since $\tau^{-1}\le C d^b$ and $br<1$. Inside $\|u\|\le\log d$ the omitted centers contribute negligibly compared with the added component, since $\tau\le d^{-a}$. Outside use that component and $\sup L_i\le C\tau^{-r}$. This proves~\eqref{eq:code}. Its upper bound costs $o_d(1)$ per site in true expectation at $B_i$ by the bounded fourth moment.

Let $t=\lfloor\nu d\rfloor$ with $r\nu\ll\mu$. Given $\mathsf D,C,\delta$ take $t$ independent draws $x_l$ from the posterior. Each has the joint law of $x$ with the data. Write $\mathscr K$ for the divergence of their joint law given $C,\delta$ from the product of $t$ independent priors at that conditioning. As in \citet{replicas},
\begin{equation}\label{eq:share}
             t I_{C,\delta}(x;Z)\le H_{C,\delta}(Z)+\mathscr K .
\end{equation}
Generate $Z$ independently of the replicas given the data and context. Further conditioning their joint law on $Z$ increases its averaged divergence by at most the entropy shown. The conditional divergence dominates the sum of the marginal divergences.

Let $P_m$ project off $\im m$. Write
\[
 E=[x_l-m]_{l\le t},\quad \mathsf B=GE,\quad V=E^\top P_m E/d,\quad
 A_0=q(m^\top m)^\dagger m^\top E .
\]
For independent prior draws and fresh $G$, given $q,E$ the rows of $\mathsf B$ are Gaussian with mean matrix $A_0$ and covariance $V$. The latter is positive definite almost surely since $rt<p-r$ and the noisy copies have densities on their residual spaces. Finite answers preserve absolute continuity for posterior draws given the rows.
Take the product prior for the replicas and use a finite reference measure on the data at these replicas with density
\begin{equation}\label{eq:repref}
   l(\mathsf D)\prod_i
       \frac{\prod_{l\le t}\widetilde L_i(\mathsf B_{il})}
                   {\phi_V(\mathsf B_i-A_{0,i})}.
\end{equation}
Here $\mathsf B_{il}$ denotes the $r$ entries of replica $l$ at site $i$. Conditional on the replicas this reference has mass at most $|\mathcal L_\tau|^k$. Indeed at each site fix a single density code, draw $q_i$ from its usual law and the $t$ projected vectors independently from the code. Complete the row by Gaussian conditioning. Only then apply the actual gate to this row and draw the answer from its null predictive law. Retain the part consistent with the code and sum over codes. Relative to drawing the original row the projection density changed by the ratio in~\eqref{eq:repref}. This is one list cost per site regardless of how many channels can be selected.

The actual joint density against the same base of product prior and data is $p(\mathsf D)\prod_l [p(\mathsf D\mid C,\delta,x_l)/p(\mathsf D)]$. Compare with~\eqref{eq:repref} and project on the replicas by the log-sum inequality. The expected log ratio is at least $\mathscr K-k\log|\mathcal L_\tau|$ at the given context and scale. Use~\eqref{eq:auxcost} for each replica and~\eqref{eq:code} in running expectation. The predictive contribution $t\kappa-(t-1)\beta$ is at most $o(kt)$. The log list cost is also $o(kt)$ at fixed $\nu$. Expanding the remaining Gaussian densities gives
\begin{align}
 \E_{\mathcal A}\mathscr K
    \le{}& \tfrac{k}{2}\E_{\mathcal A}[t\log\det R_+-\log\det V]+o(kt)
                                                            \nonumber\\
      &+\tfrac12 \E_{\mathcal A}\tr\!\big(\mathsf B(I_t\otimes R_+^{-1})\mathsf B^\top\big)
       -\tfrac12 \E_{\mathcal A}\tr\!\big((\mathsf B-A_0)V^{-1}(\mathsf B-A_0)^\top\big).
                                                        \label{eq:replica}
\end{align}
Zero null predictive mass is harmless by~\eqref{eq:post}. The last quadratic is integrable even for small eigenvalues of $V$, since the matrix inside the trace is $dG\operatorname{proj}_{\im(P_m E)}G^\top\preceq d GG^\top$. We verify integrability and then a sharp estimate for the log determinant next.

\subsection{Heights from future projections}

We prove
\begin{equation}\label{eq:height}
               \E_{\mathcal A}[t\log\det R_+-\log\det V]\le o(t)
\end{equation}
in the successive limits through $\mu\downarrow0$ at fixed $\lambda$. For replica $l$ let $F$ be the span of the columns of $m$ and of the previous replicas. Its dimension is at most $rt$. The Gram--Schmidt heights of the $r$ columns of $x_l$ successively projected off $F$ and earlier columns of this replica give its contribution to $\det V$, as subtracting $m$ does not change the heights. Write $H_j$ for the $j$th such squared height divided by $d$.

Take $k$ independent future test rows $G'$. At $C,\delta$, consider the entropy of $G'x_l$ given $G',\mathsf D$ and the earlier replicas. Each $x_l$ can be generated by independently perturbing a posterior signal draw $\Theta_l$ with noise $\delta\Pi N_l$. Conditional independence makes this the entropy for a true posterior draw. Revealing $N_l$ and $G\Theta_l$ can only decrease it. The responses then give no more information about the signal, even with adaptive choices. Each $H_j$ has integrable negative log already at fixed dimension. Further project onto the intersection of $\im\Pi$ with the complement of the preceding span and the current unperturbed column. With $a$ the dimension of the preceding span, the independent noise column gives a lower bound in stochastic order of $\delta^2\chi^2_{p-a-1}/d$. Thus the height logarithms can be used in entropy comparisons. The resulting lower bound on future entropy from revealing $N_l,G\Theta_l$ is $\sum_{i=k}^{2k-1} h_i(C)$.

For an upper bound use the chain rule over the $r$ columns of $G'x_l$. At column $j$ the span of $G'F$ and the earlier projected columns is known, with dimension $a=\dim F+j-1$ almost surely, fixed at $C$ since $a=\rank m+r(l-1)+j-1$ by the independent noise columns. Use an orthonormal basis adapted to that span. For the first $a$ entries use a centered Gaussian reference with covariance $(k/a)I_a$, omitting the term when $a=0$. The expected energy there, averaged also over the replicas and data at $C,\delta$, is at most $k(1+\delta^2)$ by the single-column second moment. This costs at most $a h_{\rm G}+(a/2)\log(k/a)+a\delta^2/2$ in cross-entropy. In the complementary dimension $u=k-a$ use the density
\[
                  \frac{\|z\|^{2-u}}{u|\mathbb S^{u-1}|}
                                      \exp(-\|z\|^2/(2u)).
\]
It integrates to one. Before conditioning on $G'$, the squared norm there has law $H_j\chi^2_u$ given the frames, by independence of $G'$ on the two orthogonal subspaces of the input. Jensen on $\log\chi_u^2$ and Stirling's bound give conditional cross-entropy at most
\[
                    u h_{\rm G}+\tfrac12(u-2)\log H_j+ H_j/2 + O(\log k)
\]
after averaging over $G'$ with these frames fixed. These calculations evaluate a reference whose density uses only conditioning variables of each entropy, without giving the frame being predicted to the reference. The finite lower entropy bound and integrable positive part of each negative log reference imply integrability of $-\log H_j$ by nonnegativity of relative entropy.

Replace each coefficient $u-2$ by $k-rt-r-2$ for an upper bound, charging also $(rt+r)\log^+ H_j/2$. The conditional expectation of $H_j$ at $C,\delta$ is at most $1+\delta^2$, so the extra cost is $O_r(t)$. Summing over columns and comparing to the lower bound gives
\[
 \frac{k-rt-r-2}{2}\,\E_{C,\delta}\sum_{j=1}^r\log H_j
   \ \ge\ \sum_{i=k}^{2k-1} h_i(C)-krh_{\rm G}
                -O_r(t\log(ek/t)+\log k).
\]
On running contexts, $|\log\det R|$ is bounded, $\log\det R_+-\log\det R=O_{r,c}(\delta^2)$ and the averaged gaps $h_*(R)-h_i(C)$ are at most $o_d(1)+O_T(k/L_0)$ by~\eqref{eq:pin} and~\eqref{eq:slide}. The remaining error per replica is $O_{r,c}((t/k)\log(ek/t)+(\log k)/k)$. Since the product of the normalized squared heights over replicas is $\det V$, this proves~\eqref{eq:height}.
\subsection{Subtracting what the labels leave unresolved}

The positive quadratic term in~\eqref{eq:replica} averages to $(krt/2)\PP(\mathcal A)$ after weighting by $\1_{\mathcal A}$. Each replica has the original joint marginal with $G,Y$ and $\E_{C,\delta}[(x-m)^\top(x-m)/d]=R_+$. For the negative term we prove
\begin{equation}\label{eq:negative}
 \E_{\mathcal A}\tr\!\big((\mathsf B-A_0)V^{-1}(\mathsf B-A_0)^\top\big)
    \ge t\,\E_{\mathcal A}\sum_{i\le k}
                        \big(r-\tr(RJ_i^\circ)\big)-o(kt).
\end{equation}

We use the entropy inequality $\E_P f\le(\KL(P\|Q)+\log\E_Q e^{v f})/v$ for $v>0$. In particular consider a sum of $k$ terms each with uniformly bounded conditional exponential moments near zero under $Q$, given the past before drawing the current row. After subtracting their conditional means under $Q$, the sum has log moment generating function bounded by $Ckv^2$ by iteration. An averaged divergence $o(k)$ therefore changes the expectation of the centered sum by $o(k)$, taking both signs and then $v\to0$. The centering is a function of the realized past even when evaluated under $P$. For exponential tails the normalized sums of absolute values are uniformly integrable in these limits. Indeed apply the same inequality at a fixed small exponent to the parts above a large threshold per site. Their conditional exponential moments tend uniformly to one. All these statements allow conditioning before averaging and bounded context weights.

Factor the Gaussian density with covariance $V$ successively by replica blocks of size $r$. For block $l$ the conditional covariance is the normalized Gram of the residual frame columns projected off $m$ and prior replicas. It is at most $(x_l-m)^\top(x_l-m)/d$, which is $R+o_p(1)$ by~\eqref{eq:rad} and $\delta\to0$. The predicted $k\times r$ block lies columnwise in the span of $q$ and the earlier projected replica blocks. Write $\mathcal P$ for projection in $\R^k$ onto this span enlarged by the columns of $b_{\rm mat}$. Write $\mathsf B_l$ for this replica's block and $\mathsf A_l=G(\Theta_l-m)$. On the event that the conditional covariance is at most $R+\epsilon I$, its contribution to the quadratic form is at least
\[
   \left\|(I-\mathcal P)(\mathsf B_l-b_{\rm mat})(R+\epsilon I)^{-1/2}\right\|_F^2.
\]
This follows by using the inverse order and projecting off the predicted columns. For this lower bound replace $\mathsf B_l$ by $\mathsf A_l$ at averaged cost $o(k)$ per replica. Indeed the expected squared norm of the difference is $O(kd^{-2a})$, and that of the clean centered term is $O(k)$ as shown next. Apply Cauchy--Schwarz with the bounded multiplier, also with event restrictions. Without $I-\mathcal P$ the clean expression has running expectation
\[
      \E_{\mathcal A}\sum_{i\le k}
                \tr\big((R+\epsilon I)^{-1}(R-RJ_i^\circ R)\big)+o(k),
\]
by~\eqref{eq:blockclean} and the preceding moment argument. Indeed conditional on the past before the current row the null score uses the induced transition kernel, with $\E_0[A_i b_i^\top]=\E_0[b_i b_i^\top]=RJ_i^\circ R$ by conditional expectation. The Gaussian residual and its conditional mean have uniform exponential moments of their squared norms near zero. For a sum $S$ of $k$ nonnegative site energies $S_i$, one can use $S\1_{\{S>kM\}}\le2\sum_i S_i\1_{\{S_i>M/2\}}$ and transfer the latter tails by the entropy inequality. Thus the normalized unprojected expression is uniformly integrable, so restriction to the covariance event costs $o(k)$ per replica.

It remains to show that $\E_{\mathcal A}\|\mathcal P(\mathsf A_l-b_{\rm mat})\|_F^2=o(k)$. Condition on $C,\delta,\mathsf D$ and the earlier replicas. Then $\mathcal P$ is fixed, of rank at most $r(t+1)$, and the law of $\mathsf A_l$ has averaged divergence $o(k)$ from $\mathsf L$ by~\eqref{eq:post}. For each column clip the entries to $[-M,M]$ and center by their conditional means under $\mathsf L$ to obtain $z$. For fixed $M$ and some $c_M>0$,
\[
              \log\E_{\mathsf L}\exp(c_M\|\mathcal P z\|^2)
                                                    \le C_r(t+1).
\]
Indeed write the exponential as the mean of $\exp(\sqrt{2c_M}\,\xi^\top z)$ for a standard Gaussian $\xi$ on the projected space. Conditional independence across sites and the bounded-variable exponential inequality give an upper bound $\exp(Cc_M M^2\|\xi\|^2)$ before Gaussian integration. The entropy inequality now bounds the true averaged projected energy by $O_{M,r}(t+1)+o(k)$. The discarded entries and discarded conditional centers have total expected squared norms at most $\eta_M k+o(k)$ with $\eta_M\to0$. For entries use the tail argument above under the Gaussian null and~\eqref{eq:blockclean}. For centers use conditional Jensen under the null, then~\eqref{eq:post}. These estimates are uniform in $l$. Taking the limits with fixed $M$ and then making $M$ large gives the claimed bound, since $t/k\to0$.

Consequently the projection loss is negligible also with the bounded right multiplier. Sending $\epsilon$ to zero proves~\eqref{eq:negative}. Combining~\eqref{eq:share},~\eqref{eq:replica},~\eqref{eq:height} and~\eqref{eq:negative} proves Proposition~\ref{prop:message}. The entropy cost $H(Z\mid C)/t$ is $o(k)$ at fixed $\nu,\mu$.\fin

\section{Comparing the record to a Gaussian model}\label{sec:comparison}

Stop the analysis before the first block whose starting residual fails $R\succeq cI$, for a constant chosen in Section~\ref{sec:finish}. Include that starting boundary among those reached. Stopping uses only~\eqref{eq:context}. Evaluate $m,R$ as the original conditional functions of that context, extending them measurably on null histories under other laws with $R=I-m^\top m/d\succeq0$, for example by $m=0$. The summaries used below do not affect stopping.

\subsection{A bounded code and a quadratic likelihood}

At each running site truncate $h_i=R^{-1}b_i$ to the ball of radius $L$ and round each component on a grid of step $1/L$ for a fixed integer $L\ge2$. Also set the result to zero if $\|w_i\|>d$, where $w_i=\sqrt d\,g_i$. Write $z_i$ for this code and $\mathcal Z_L$ for its fixed finite alphabet. Conditional on the full row and past under the null, the score has mean zero and $\E_0[\exp(b'\|h_i\|^2)\mid g_i]\le C$ for some $b'>0$, by Jensen for the independent Gaussian residual. Thus $z_i-h_i$ tends to zero in every fixed null moment as $d,L$ increase.

Using Lemma~\ref{lem:tall} at fixed $L$, in running mean norm we get
\begin{equation}\label{eq:means}
  \E_- z_i z_i^\top=J_i^\circ+o(1),\qquad
  \E_- w_i z_i^\top=B_0 J_i^\circ+o(1),
          \qquad B_0=(\Theta-m)/\sqrt d ,
\end{equation}
where $L\to\infty$ after the small-mesh limits. Indeed $\E_0[A_i h_i^\top]=R J_i^\circ$ and $\E_0[w_i h_i^\top]=0$. In replacing $h_i$ by $z_i$ under the null use Cauchy--Schwarz for the fixed-dimensional moments and Bessel for the tall moment. The same bounded-test argument for $\|z_i\|^4$ bounds its running expectation uniformly in the successive limits.

The comparison will tilt the null law by a linear term in the row and a quadratic correction. Since the code itself depends on the row, the tilt need not integrate to one. We identify a few directions to discard to control this cost.

\lead{A projection from the code probabilities.}
Let $f_z(q_i,w_\perp)$ be the null conditional probability of code $z$ at the given past and row, with $w_\perp=P_m w_i$ standard on $(\im m)^\perp$ independently of $q_i=m^\top g_i$. In $w_\perp$ expand each $f_z$ in normalized symmetric Hermite tensors $T_{zn}(q_i)$ of degrees $n\ge0$, so the squared $L^2$ norm is the sum of squared Frobenius norms. Define a PSD matrix $G_{\rm H}$ on this complement by
\[
     u^\top G_{\rm H}u=\sum_{z\in\mathcal Z_L}\sum_{n\ge1}
          \E_{q_i}\|T_{zn}(q_i)(u,\cdot,\ldots,\cdot)\|_F^2 .
\]
Its trace is at most one by $\sum_z f_z^2\le1$. For any orthogonal projection $D$ on the complement,
\begin{equation}\label{eq:leg}
 \sum_z\E_0\left(\E_0[f_z\mid q_i,Dw_\perp]-\E_0[f_z\mid q_i]\right)^2
                    \le\tr(DG_{\rm H}).
\end{equation}
Indeed conditional expectation projects every tensor leg onto $D$, as seen in coordinates adapted to $D$ by orthogonality of Hermite polynomials. Projecting just the first leg keeps at least as much energy. The formula uses no degree cutoff or smoothness of the gate. The Gram is measurable at $\mathcal B$ by the series, using any measurable orthonormal basis of the complement. Let $Q_i$ be its spectral projector above $d^{-1/2}$, of rank at most $\sqrt d$, and $P_i=P_m-Q_i$.
\lead{The finite measure.}
For a proposed signal $x$ multiply the site law under $\mathbb Q^0$ by the exponential of
\begin{equation}\label{eq:tilt}
          \Lambda_{i,x}=w_i^\top P_i xz_i/\sqrt d-\|P_m xz_i\|^2/(2d).
\end{equation}
The negative quadratic uses $P_m$ throughout the block. Thus the full log tilt $\Lambda_x$ depends on the observations at a given context only through two statistics,
\begin{equation}\label{eq:log}
     \Lambda_x=\su{x,W}_F-(2d)^{-1}\tr(x^\top P_m x H_b),\qquad
     W=\sum_{i\le k}P_i g_i z_i^\top,\qquad H_b=\sum_{i\le k}z_i z_i^\top.
\end{equation}

For $\|x\|_F\le M\sqrt d$ the site mass is at most $1+o_d(1)$ uniformly over the histories at fixed $M,L$. For each fixed proposed $x$, the shifts $s_z=P_i xz/\sqrt d$ lie in one subspace with projector $D_x$ of rank at most $r$ and $\tr(D_xG_{\rm H})\le r/\sqrt d$. Using the smaller penalty $\|s_z\|^2/2$ in~\eqref{eq:tilt} gives an upper bound. The mass at fixed $q_i$ for code $z$ then equals the expectation of $f_z$ under a Gaussian shift by $s_z$. Its difference from the unshifted probability is bounded in magnitude by
\[
       \sqrt{e^{\|s_z\|^2}-1}\,
       \left\|\E_0[f_z\mid q_i,D_xw_\perp]-\E_0[f_z\mid q_i]\right\|_2
\]
at that $q_i$, by Cauchy--Schwarz against the centered shift likelihood. Sum over the finite codes and average over $q_i$ using~\eqref{eq:leg}. With an extra weight $\exp(b''\|z_i\|^2)$ for small fixed $b''>0$ the same proof gives mass at most $C+o_d(1)$ with $C$ independent of $L$, using the null score bound. For arbitrary $x$ either mass is at most $|\mathcal Z_L|\exp(C_r b'' L^2)$ by the bound one per shifted probability.

At the true frame,~\eqref{eq:means} and~\eqref{eq:short} imply
\begin{equation}\label{eq:cost}
       \E_{\mathcal A}\Lambda_\Theta
               =\tfrac12\E_{\mathcal A}\sum_{i\le k}\tr(R J_i^\circ)+o(k).
\end{equation}
Indeed $P_i\Theta=P_i(\Theta-m)$, and $B_0^\top P_i B_0=R+o(1)$ in running mean since the omitted predictable rank is at most $r+\sqrt d$. The linear and quadratic contributions per site are therefore $\tr(R J_i^\circ)$ and minus half this quantity up to vanishing mean error. The same holds with $P_m$ in the quadratic. Replacing $\Theta$ by the noisy copy $x$ in the expected log tilt changes the result by
\[
     -\E_{\mathcal A}\left[\frac{\delta^2}{2d}\tr(\Pi P_m\Pi)\tr H_b\right]=o(k)
\]
since the actual data do not use the noise.

\subsection{A change of measure on a short record}

In $Z$ include the ending state, category counts and the entries of $W,H_b$ rounded down on grids of step $d^{-4}$. The last two statistics are for analysis alone. The cutoff makes the entries polynomially bounded at fixed $L$, so their code costs $O_{r,L}(d\log d)$ bits per block. Thus the sequence of preceding messages is an admissible $\mathscr H$ in Section~\ref{sec:dither}. For the stopped path use constant messages and no likelihood changes after stopping. In applying bounds to a running block we may use the unstopped discrete records with dummy summaries after a stop.
Let $\mathcal R$ contain $U_0,\delta$ and all stopped messages. Our finite reference $\mathbb Q$ takes $U_0,\delta$ with their true marginal and $x$ with the Gaussian prior in Lemma~\ref{lem:dither}. Conditional on $x$ it uses the tilted transitions above, without renormalizing, to generate the data and messages. We have the upper bound
\begin{equation}\label{eq:path}
      \E_{\mathbb P}\log
        \frac{\dd\mathbb P_{x,\mathcal R}}{\dd\mathbb Q_{x,\mathcal R}}
                        \le o(d)
\end{equation}
in the successive limits through $L\to\infty$ at fixed $\lambda$. Indeed at fixed $x,C$ write $\mathbb Q_{x,Z}$ for the tilted message kernel. Its density relative to $\mathbb Q^0_Z$ is the null conditional mean of $e^{\Lambda_x}$ in the cell of the message. The oscillation of $\Lambda_x$ in the cell is bounded by $C_r d^{-4}(\sqrt d\|x\|_F+\|x\|_F^2/d)$. Multiplying likelihood ratios gives
\begin{align}
 \E_{\mathcal A}\log
    \frac{\mathbb P(Z\mid C,\mathscr H,x,\delta)}{\mathbb Q_{x,Z}(Z)}
     ={}&\E_{\mathcal A} I_{C,\delta,x}(Z;\mathscr H)+
           \E_{\mathcal A} I_{C,\delta}(x;Z)\nonumber\\
       &+\E_{\mathcal A}\KL(\mathbb P_{Z\mid C}\|\mathbb Q^0_{Z\mid C})
                -\E_{\mathcal A}\Lambda_x+o(k)\ \le\ o(k).
                                                       \label{eq:onekl}
\end{align}
The first term is controlled by~\eqref{eq:previous} and the third by~\eqref{eq:post}. The leading terms of~\eqref{eq:message} and~\eqref{eq:cost} cancel. The conditioning of the first term matters because the true signal is only partially specified by the noisy copy. Summing and including the initial divergence from Lemma~\ref{lem:dither} proves~\eqref{eq:path}.

\subsection{A transferable test of the Gaussian score}

Use block subscripts $j$ starting at zero. Boundary $l$ follows the first $l$ blocks. Define
\begin{equation}\label{eq:scorepath}
 V_l^\delta(x)=\Pi\left[\frac{x}{1+\delta^2}-\sum_{j<l}
                    \big(W_j-P_{m_j}x H_{b,j}/d\big)\right].
\end{equation}
We first show
\begin{equation}\label{eq:test}
 \max_{l\ \rm reached}
       \left\|d^{-1}(x-m_l)^\top V_l^\delta(x)-sI\right\|_F=o_p(1)
                   \quad\text{under the true law}.
\end{equation}

Consider the finite reference built only through a given boundary. Given the tape, side data, scale and \emph{unrounded} observations there, the conditional $x$ is Gaussian on the residual affine space by~\eqref{eq:log}. Its precision on that space, stacking columns, is
\[
            \mathcal J_l=(1+\delta^2)^{-1}I+\sum_{j<l}
                   H_{b,j}\otimes(\Pi P_{m_j}\Pi)/d ,
\]
with feature operators restricted to $\im\Pi$. The gradient of its negative log density is~\eqref{eq:scorepath}. The cross covariance of $x$ with this score is the identity on the residual space, so $d^{-1}(x-m_l)^\top V_l^\delta(x)$ has conditional expectation $sI$.

Here are details of the probability bounds for a finite measure. At each fixed $L$ split the prior at $\|x\|_F=M_L\sqrt d$ with $M_L$ sufficiently large. The outer integral is exponentially small even using the crude product of the arbitrary-$x$ bounds for all $n$ sites and an extra weight $\exp(c'\|x\|_F^2)$ for small fixed $c'>0$. This follows from the Gaussian prior with $\|m_0\|_F\le\sqrt{rd}$. Inside use the bounded-$x$ mass estimates. Thus every prefix measure has mass at most $e^{o_d(d)}$, and its integral of
\[
            \exp\!\left(c'\|x\|_F^2+b''\sum_{j<l}\tr H_{b,j}\right)
\]
is at most $e^{C'd}$ with $C'$ independent of $L$ and small mesh fractions. Hence the conditional mean of $x$ has norm at most $C''\sqrt d$ by Jensen and $\mathcal J_l$ has operator norm at most $C''$, except on sets of exponentially small mass, with constants independent of the clip.
Under these bounds every unnormalized pairing entry is a quadratic form plus a linear term in independent standard normals. The symmetric quadratic coefficient has bounded operator norm and squared Frobenius norm $O(d)$, since it inserts a column selector between $\mathcal J_l^{-1/2}$ and $\mathcal J_l^{1/2}$. The linear coefficient has norm $O(\sqrt d)$. Diagonalization and the Gaussian exponential moment give probability $e^{-\Omega(d)}$ for a discrepancy of any fixed fraction of $d$.

Rounding $W_j,H_{b,j}$ changes the normalized pairings by $o_d(1)$ inside the split at fixed mesh. For violations at one boundary use its prefix bound, then bound the mass of every continuation inside the split by $e^{o_d(d)}$. Charge the outer tail once. A union over the fixed number of boundaries now gives full reference mass at most $e^{-c_{\rm tol}d+o_d(d)}$ for the rounded violation event, with $c_{\rm tol}>0$ independent of the clip and mesh. This order avoids using the Gaussian posterior under a prefix reweighted by its future continuations. The event is measurable in $(x,\mathcal R)$. If its reference mass is $q_0$ and its true probability is $p_0$, binary log-sum bounds the left side of~\eqref{eq:path} below by $p_0\log(1/q_0)-\log2-o_d(d)$, since total mass is at most $e^{o_d(d)}$. Transfer, then restore the unrounded statistics using the true norm bound in probability. This proves~\eqref{eq:test}.

\lead{Return to the real signal.}
For sites in block $j$ let $W_{ji}=P_i g_i z_i^\top$ and set
\begin{equation}\label{eq:mart}
     \widetilde V_l=\Pi\Theta-\sum_{j<l}\sum_{i\in j}
                             \Pi(W_{ji}-\E_- W_{ji}),
\end{equation}
with increments zero after stopping. We center at each site given the signal, tape, side data and past. Equations~\eqref{eq:means} and~\eqref{eq:short} give in running mean norm
\[
      \E_- W_{ji}=d^{-1}P_{m_j}\Theta\,\E_- z_i z_i^\top+o(d^{-1/2}).
\]
This cancels the quadratic drift in $V_l^0(\Theta)$. The centered part of each quadratic term costs $O_L(1/d)$ in mean square since $\|\Theta\|_F=\sqrt{rd}$. Martingale orthogonality and the maximal inequality at fixed $L$ therefore give
\[
       \E_{\mathbb P}\max_l\|V_l^0(\Theta)-\widetilde V_l\|_F/\sqrt d=o(1)
\]
in the successive limits. The centered increments of~\eqref{eq:mart} have total second moment $O(d)$ in these limits by Gaussian row fourth moments and the averaged fourth moment following~\eqref{eq:means}. Thus $\max_l\|\widetilde V_l\|_F/\sqrt d$ has bounded second moment in the same limits. Also
\[
 \max_l\|V_l^\delta(x)-V_l^0(\Theta)\|_F
 \le \delta^2\sqrt{rd}+
       \left(1+\sum_j\tr H_{b,j}/d\right)\|x-\Theta\|_F=o_p(\sqrt d).
\]
Use $\sum_j\tr H_{b,j}/d=O_p(1)$ by~\eqref{eq:means}. Substituting into~\eqref{eq:test} gives a martingale version in probability. Since $\|\Theta-m_l\|_F\le2\sqrt{rd}$, uniform integrability gives
\begin{equation}\label{eq:realtest}
    \E_{\mathbb P}\max_{l\ \rm reached}
       \left\|d^{-1}(\Theta-m_l)^\top\widetilde V_l-sI\right\|_F=o(1).
\end{equation}

\section{The working memory of an adaptive Gaussian sum}\label{sec:working}

The information calculation above would allow an unlimited workspace throughout a block. We now impose the bit limit after each example. For $L\succeq0$ write
\[
        \sigma_\alpha(L)=\max_{D\in\cD_\alpha}\tr(LD).
\]
This is the sum of the top $\alpha$ eigenvalues, using the corresponding fraction of the last one. It is the support function of~\eqref{eq:price} in the sense that, for $U\succeq0$,
\begin{equation}\label{eq:support}
  \max_{C\in\cA_\alpha(J)}\tr(UC)=\sigma_\alpha(U^{1/2}JU^{1/2}).
\end{equation}
Indeed the two Gram products of $U^{1/2}J^{1/2}$ have the same nonzero spectrum. In this section only, $U$ denotes a matrix test. The independent tape, if present, is fixed.

\begin{lemma}[Adaptive sum]\label{lem:sum}
Suppose $k/d\to\mu>0$. Start from a fixed state. At each date draw a fresh standard Gaussian $w_i\in\R^d$ and independent coins. Compute a vector $z_i$ from a fixed finite subset of $\R^r$ using these inputs and the current state, and perform any state transition using the same information. Write $\E_-$ for conditional expectation before this step, $G_i=\E_- z_i z_i^\top$ and $Y_i=w_i z_i^\top-\E_- w_i z_i^\top$. With memory~\eqref{eq:asym}, ending state $S$ and $M=\E[\sum_i Y_i\mid S]$, for every $0\preceq U\preceq I$
\begin{equation}\label{eq:sum}
 \E\left[\frac{\|M U^{1/2}\|_F^2}{dk}
          -\E\left[\frac1k\sum_i\sigma_\alpha(U^{1/2}G_i U^{1/2})\,
                                      \middle|\, S\right]\right]_+
                           \longrightarrow0 .
\end{equation}
The convergence is uniform over such processes with the given alphabet and budgets. In particular the amplitudes may depend on the entire fresh row.
\end{lemma}

\noindent\textbf{Proof.}
We first prove a bound for $0<\mu\le1$ with a small cost for revealing a list of amplitudes and approximate second moments. The last step removes this cost at any fixed $\mu$. Take $0<\rho,\epsilon\le1$. The old state determines a code $u_i$ for $G_i$ from a finite PSD net of accuracy $\rho$ in operator norm. Denote representatives by $G_u$. They need not be stored by the algorithm.

\subsection{A spectral threshold at each step}

Write $L_u=U^{1/2}G_u U^{1/2}$. Let $b_u$ be its $\lceil\alpha\rceil$th largest eigenvalue, using the largest for $\alpha=0$. With positive parts taken spectrally,
\begin{equation}\label{eq:threshold}
       \sigma_\alpha(L_u)=\alpha b_u+\tr(L_u-b_u I)_+ .
\end{equation}
For analysis add to $w_i z_i^\top U^{1/2}$ an independent Gaussian matrix with independent rows of covariance $E_{u_i}=(b_{u_i} I-L_{u_i})_++(\epsilon+2\rho)I$, generated from fresh noise hidden from the learner. Call the result $Z_i$. For a list of pairs $(z_i,u_i)$ define
\[
 K_i=U^{1/2} z_i z_i^\top U^{1/2}+E_{u_i},\qquad
 v_i=b_{u_i}+\epsilon.
\]
The matrices $K_i$ will be row covariances in an \emph{independent reference} given a list. The actual law given the list need not be Gaussian. The added noise has zero projection on the ending state and list.

Call the list good if on every interval $I'$ of length at least $m=\lceil(\log k)^2\rceil$,
\[
 \left\|\sum_{i\in I'}(K_i-L_{u_i}-E_{u_i})\right\|_{\op}
                                \le(\rho+(\log k)^{-1/4})|I'|.
\]
This holds with probability tending to one. Apply the bounded martingale exponential inequality to each centered matrix entry and use the net error. The failure probability on one interval is at most $C_r\exp(-c|I'|/\sqrt{\log k})$, sufficient for a union bound. In particular on long intervals $\sum K_i\succeq(\sum v_i) I$ for large $k$ since $L_u+E_u\succeq (b_u+\epsilon+2\rho)I$.

\subsection{Independent inputs at a fixed list}

Freeze a good list. Consider for now independent Gaussian matrices $Z_i$ with row covariances $K_i$ as inputs. The entire list may be given to the algorithm in advance. Allow independent fresh randomization at each site. Let $M_i$ be the conditional mean of the partial sum given the state at time $i$, and $M_0=0$. The streaming property gives $M_i=\E[M_{i-1}+Z_i\mid S_i]$. The losses $D_i=\E\|M_{i-1}+Z_i-M_i\|_F^2$ satisfy
\begin{equation}\label{eq:loss}
               \sum_i D_i=d\sum_i\tr K_i-\E\|M_k\|_F^2 .
\end{equation}

We use Gaussian smoothing and summation over endpoints following \citet{wu}. For a random vector $Y$, its conditional mean $\widehat Y$ given a finite state, and independent $N\sim\N(0,V)$ with $V\succ0$,
\[
      h(Y+N)-h(\widehat Y+N)
              \le\tfrac12\|V^{-1}\|_{\op}\,\E\|Y-\widehat Y\|^2.
\]
For completeness, here is a direct mixture proof. Put $X=\widehat Y+N$, $\Delta=Y-\widehat Y$ and denote the densities of $Y+N$ and $X$ by $f$ and $q$. If $a$ ranges over the possible state means, let $p_a(x)$ be the posterior weights in the Gaussian mixture $q$ at $x$. Comparing Gaussian densities gives
\[
 \frac{q(X+\Delta)}{q(X)}
   =\sum_a p_a(X)\exp\big(t_a-c\big),\qquad
 t_a=\Delta^\top V^{-1}(a-X),\qquad c=\tfrac12\Delta^\top V^{-1}\Delta .
\]
Concavity of the logarithm bounds the log ratio below by $\sum_a p_a(X)t_a-c$. The linear term has mean zero by conditioning on the state and noise. Also $\E[q(Y+N)/f(Y+N)]=1$, so the expected log of this last ratio is nonpositive. Combining these bounds and using $c\le\tfrac12\|V^{-1}\|_{\op}\|\Delta\|^2$ proves the inequality. The smoothed densities are positive and bounded above. Their negative logs grow at most quadratically by restricting each mixing law to a ball of positive mass. All variables used here have finite second moments before smoothing.

For each endpoint $e$ smooth the vectorized state mean at time $i\le e$ with covariance $(mI+\sum_{i<j\le e}K_j)\otimes I_d$. Adding $Z_i$ changes the smoothing covariance to that at $i-1$. Telescope the inequality and use that $M_e$ adds at most $B\log2$ to the entropy of the final noise. This gives
\[
 d\log\det\!\left(I+\sum_{j\le e}K_j/m\right)
       \le 2B\log2+\sum_{i\le e} D_i
                       \left\|\left(mI+\sum_{i<j\le e}K_j\right)^{-1}\right\|_{\op}.
\]
\lead{Summing the costs.}
Here is a finite bound that explains why the coefficient of the bit budget is sharp. Denote the last display's left side by $W_e$, the coefficient of $D_i$ by $c_{ie}$ (zero for $i>e$), and set $H=2B\log 2$. Fix an upper bound $V$ for the $v_e$, independent of $k$. Put
\[
 \Gamma=V+\log(1+kV/m),\qquad
 j_0=\lceil k/\log k\rceil,\qquad
 \ell=\log(1+\epsilon j_0/m).
\]
Every $W_e$ is nonnegative, and $W_e\ge dr\ell$ for $e>j_0$ since $K_j\succeq\epsilon I$.
For each $i$ the first $m$ endpoints from $i$ onward contribute at most $V$ to $\sum_e v_e c_{ie}$. For $e\ge i+m$ the good-list condition gives
$c_{ie}\le(m+\sum_{i<j\le e}v_j)^{-1}$. Summing this part costs at most $\log(1+kV/m)$, by summing $y/(x+y)\le\log(x+y)-\log x$ for successive masses $y=v_e$ starting from $x=m$. Thus, with $S=\sum_e v_e$,
\begin{equation}\label{eq:aggregate}
 dr\ell(S-j_0 V)\le \sum_e v_e W_e
                \le H S+\Gamma\sum_i D_i.
\end{equation}
For each $\delta>0$ we claim, for all sufficiently large dimensions, that
\begin{equation}\label{eq:discard}
     \sum_i D_i\ge d\big[(r-\alpha-\delta)S-r j_0 V\big].
\end{equation}
This is immediate from nonnegative losses if $\alpha+\delta\ge r$. Otherwise $H/(d\log k)\to\alpha$ by~\eqref{eq:asym}, while $\Gamma/\log k$ and $\ell/\log k$ both tend to one. Hence $H+d(r-\alpha-\delta)\Gamma\le dr\ell$ eventually. Using $\ell\le\Gamma$ in~\eqref{eq:aggregate} proves~\eqref{eq:discard}.

The whole-interval good-list bound gives $\sum_i\tr K_i\le\sum_i\tr(L_{u_i}+E_{u_i})+kr(\rho+o(1))$. For the exact finite statement, denote the actual tolerance $\rho+(\log k)^{-1/4}$ by $\rho'$. Combining~\eqref{eq:loss} and~\eqref{eq:discard}, and using $S\le kV$ and~\eqref{eq:threshold}, gives
\begin{equation}\label{eq:finitecharge}
 \frac{\E\|M_k\|_F^2}{dk}\le
 \frac1k\sum_i \sigma_\alpha(L_{u_i})
 +\alpha\epsilon+2r\rho+r\rho'+\delta V+r j_0 V/k .
\end{equation}
Here the eigenvalue identity used at each date is
$\tr(L_u+E_u)-(r-\alpha)(b_u+\epsilon)=\sigma_\alpha(L_u)+\alpha\epsilon+2r\rho$.
Taking $d\to\infty$ and then $\delta\downarrow0$, we obtain
\begin{equation}\label{eq:fixedlist}
 \frac{\E\|M_k\|_F^2}{dk}\le
 \frac1k\sum_i\sigma_\alpha(L_{u_i})+\alpha\epsilon+3r\rho+o(1).
\end{equation}
Here and below these dimension errors are at fixed $\epsilon,\rho$. We used the whole-interval trace estimate and~\eqref{eq:threshold}. Raising the eigenvalues below $b_u$ before the entropy bound produces a separate price at each date.

\subsection{Information in the list}

Write $\widetilde M=\E[\sum_i Z_i\mid S,\text{list}]$ in the actual process. The normalized squared norm $\|\widetilde M\|_F^2/(dk)$ has bounded second moment by Jensen. Indeed each centered entry sum has fourth moment $O(k^2)$ by bounded conditional fourth moments and the martingale fourth moment inequality. The drift has Frobenius norm $O(k)$ since $\|\E_- w_i z_i^\top\|_F=O(1)$ by Bessel. Use $k/d\le 1+o(1)$. Bad lists therefore give vanishing contribution.

Consider the event $A$ of a good list and positive excess of $\|\widetilde M\|_F^2/(dk)$ above the last line of~\eqref{eq:fixedlist} omitting $o(1)$. It depends only on the list and terminal state. If its probability $a$ is positive condition the whole process on $A$. As reference draw the pairs independently uniformly from the pair alphabet of size $N_\rho$, independently of all rows and coins. Apply the original transitions using the fresh rows and coins. Use the supplied pairs for the transformed sum and its added noise. The actual process enforces agreement of the supplied pairs with the codes computed from the old state and local inputs. Its law conditioned on $A$ has density $N_\rho^k/a$ on exactly the consistent paths satisfying $A$, zero elsewhere. Thus the chain rule bounds its averaged conditional divergence at a given list from the independent reference there by $k\log N_\rho+\log(1/a)$.

Fix a list under this tilt and denote the conditional divergence by $D$. The conditional process can be generated using only the current state and the list. The likelihood relative to a product law imposes consistency checks at successive states and one terminal-state condition. For the fixed list, let $c_i(s)$ be the probability under the fresh law of passing all remaining checks from state $s$ just before step $i$. Use the terminal indicator as $c_{k+1}$. Given $s$ with $c_i(s)>0$, multiply the fresh law by the current consistency indicator and by $c_{i+1}(s')/c_i(s)$, where $s'$ is the next state. This is a probability kernel by backward recursion. States with $c_i(s)=0$ are never reached under the tilt and may use an arbitrary transition. Hence the sum of the expected divergences of its local conditional kernels from the fresh laws is $D$. Under the reference at fixed list the Gaussian coordinates producing $w_i$ and the additional noise are independent standard normals before the indicated linear maps. Couple their tilted laws to fresh standard normals at each state by the Gaussian transportation inequality \citep{talagrand}, with squared cost at most twice the site's divergence, by data processing. Sample the remaining data conditionally. The dates, states and lists at fixed dimension are finite, so the couplings can be chosen separately. This gives a hypothetical algorithm receiving fresh independent normals, with the same finite state count, whose transitions simulate the tilted states. The mean bound~\eqref{eq:fixedlist} applies to its fresh sum, since any extra Gaussian coordinates can be drawn conditionally on the fresh transformed input by independent randomization.

The site map from these normals to $Z_i$ has squared operator norm $\|K_i\|_{\op}$. Thus by Cauchy--Schwarz over sites the tilted and fresh transformed sums have squared mean discrepancy at most $2D\sum_i\|K_i\|_{\op}$. The same holds for their projections on the common simulated state. At states selected by $A$ the tilted projection equals the original revealed projection. After division by $dk$ and averaging over lists under the tilt, the squared discrepancy costs at most
\[
                    C\big(k\log N_\rho+\log(1/a)\big)/d.
\]
Compare squared norms using~\eqref{eq:fixedlist} for the fresh projection and Cauchy--Schwarz on the cross term. Multiply by $a$, using $a\log(1/a)\le1$. Hence the expected positive excess has upper bound
\[
       C\sqrt{(k\log N_\rho+1)/d}+C(k\log N_\rho+1)/d+o(1).
\]
Centering the raw products $w_i z_i^\top$ costs another $O(\sqrt\mu+\mu)+o(1)$ in normalized squared norms by the drift estimate and Cauchy--Schwarz. Replacing $G_{u_i}$ by $G_i$ costs at most $r\rho$ in the spectral price. Project onto $S$ alone using Jensen on the joint convex function of the matrix and price given by the positive part of squared norm minus price. The result is precisely the expression in~\eqref{eq:sum}, bounded above by
\[
               C_\rho(\sqrt\mu+\mu)+\alpha\epsilon+4r\rho+o(1).
\]
Constants may depend on the amplitude alphabet.

\subsection{Removing the error at a fixed block length}

Split the $k$ observations into $b$ consecutive pieces of nearly equal lengths $l_j$, with any fixed integer $b>\mu$. Let $\cH_j$ contain the states at the first $j$ piece endpoints, $Y'_j$ the sum of $Y_i U^{1/2}$ in piece $j$, and $A_j=\E[Y'_j\mid\cH_j]$. The state property gives $\E[Y'_j\mid\cH_b]=A_j$. For $D=\sum_{i<j} A_i$, conditional Jensen and martingale orthogonality imply
\[
    \E[\su{D,A_j}_F^2\mid\cH_{j-1}]
        \le \E[\su{D,Y'_j}_F^2\mid\cH_{j-1}]
        \le C l_j\|D\|_F^2 .
\]
For each summand use the bounded amplitude and the Gaussian second moment of $D^\top w_i$ given the past. Also $\E\|D\|_F^2\le Cdk$ by contraction. Thus all cross terms divided by $dk$ vanish in $L^1$ at fixed $b$. Apply the preliminary estimate to each piece given $\cH_{j-1}$. Its price conditioned on $\cH_j$ is unchanged by conditioning on $\cH_b$ instead, again by the state property. Therefore the bound for the projection onto $\cH_b$ holds with the conditional average price there. By Jensen project onto $S$ alone. The resulting limsup in~\eqref{eq:sum} is at most $C_\rho(\sqrt{\mu/b}+\mu/b)+\alpha\epsilon+4r\rho$. Let $b\to\infty$ and then $\epsilon,\rho\downarrow0$.\fin

\section{From the retained score to prediction}\label{sec:finish}

\subsection{The projected martingale}

Let $\mathcal F_l$ consist of the signal and the context at boundary $l$, and set
\[
       U_l=\E_{\mathbb P}[\widetilde V_l\mid\mathcal F_l],
                       \qquad v_l=U_l^\top U_l/d .
\]
The additional summaries $W_j,H_{b,j}$ are excluded from this projection. Use stopped processes and extend constantly beyond the first excluded boundary. At each reached boundary, conditioning instead on the signal, tape, side data and the entire stopped history of boundary states and cumulative category counts through the final boundary gives the same $U_l$. Indeed the record determines all previous stop decisions. Given that record up to $l$, the signal, tape and side information, future boundary observations are conditionally independent of the earlier raw innovations. Within-block states are never included in this conditioning. In particular $U_{j+1}-U_j$ is the projection of the corresponding martingale increment on $\mathcal F_{j+1}$.

By Jensen at this common terminal conditioning, the test~\eqref{eq:realtest} holds with $U_l$ in place of $\widetilde V_l$, including the maximum over boundaries. The maximum $\|U_l\|_F/\sqrt d$ is tight by the same argument and the martingale maximal inequality. Apply~\eqref{eq:rad} at the fixed number of reached boundaries in the dimension limit. The joint Gram of $\Theta-m_l$ and $U_l$, divided by $d$, is PSD, with first diagonal block $R_l+o_p(1)$ and cross block $sI+o_p(1)$ uniformly in the successive limits. Since $R_l\preceq I$, the second diagonal block satisfies $v_l\succeq s^2I-o_p(1)I$ by Cauchy--Schwarz, so its inverse is bounded with probability tending to one. The Schur complement implies
\begin{equation}\label{eq:rv}
                 R_l\succeq s^2 v_l^{-1}-o_p(1)I
\end{equation}
simultaneously at all reached boundaries, including the first excluded start.

\subsection{Affordable slopes}

At a running start $j$ write $k_j$ for its block length. Form the increment Gram and category fractions
\[
        C_j=(U_{j+1}-U_j)^\top(U_{j+1}-U_j)/k_j,\qquad
        p_{aj}=\#\{i\in j:c(a_i)=a\}/k_j .
\]
The cross terms with $U_j$ in $v_{j+1}$ vanish in probability at fixed mesh and clip. Before projection, a pairing of a centered block score column with a column of $U_j$ has conditional second moment at most $C_L k_j\|U_j\|_F^2/d$ by martingale orthogonality, predictability of $P_i$ and bounded codes. Projection only decreases this bound and we divide the cross terms by $d$. Hence
\begin{equation}\label{eq:increments}
                 v_{j+1}=v_j+(k_j/d) C_j+o_p(1)
\end{equation}
at fixed mesh and clip.

Condition on $\mathcal F_j$. In~\eqref{eq:mart} replace the centered $P_i g_i z_i^\top$ by the centered $g_i z_i^\top$. The mean squared error of the block sum is $O_L(k_j(r+\sqrt d)/d)$ by predictable rank and martingale orthogonality. The mean squared norm before replacement is $O_L(k_j)$. Projection onto $\mathcal F_{j+1}$ and left multiplication by $\Pi$ are contractions, so the resulting error in normalized squared norms is $o(1)$ at fixed mesh and clip.

The rounded summaries in Section~\ref{sec:comparison} served to transfer the score test. They are absent from the state in the next step. Apply Lemma~\ref{lem:sum} with inputs $w_i=\sqrt d\,g_i$ and amplitudes $z_i$. With starting parameters fixed these can be computed from the old state, row and fresh response coins. Augment the states with category counters for $O(\log d)$ additional bits. They give the terminal fractions, so the ending state with the starting context realizes the conditioning $\mathcal F_{j+1}$. For any $0\preceq U\preceq I$ the lemma bounds $\tr(UC_j)$, up to errors vanishing in running mean positive part, by the conditional expectation at this boundary of the average of
\[
               \sigma_\alpha(U^{1/2}G_i U^{1/2}),\qquad
                      G_i=\E_- z_i z_i^\top .
\]
Replace $G_i$ by $J_i^\circ$ by~\eqref{eq:means} and Lipschitz continuity of $\sigma_\alpha$. This incurs vanishing running mean error in the successive limits, uniformly over blocks. For a vector $l$ of category prices replace $l^\top p_j$ likewise by the conditional expectation of the average of $l^\top p_i^0$, with $p_i^0$ the predictable category distribution given the past before the current row. This costs $O_l(k_j^{-1/2})$ in mean by martingale orthogonality.

For each site at the actual past,
\begin{equation}\label{eq:tests}
  l^\top p_i^0+\sigma_\alpha(U^{1/2}J_i^\circ U^{1/2})
     \le\max_{(p,C)\in\mathcal C_\alpha(R_j)}(l^\top p+\tr(UC)).
\end{equation}
Indeed at each row the induced response is a function of the selected channel output. Its conditional score covariance under the null is bounded by the full channel's at $q_i$ by Jensen. For before-row choice average at that fixed channel. For after-row choice use~\eqref{eq:pricebody}, maximizing over $D$ outside the expectation, then bounding the particular choice inside by the pointwise supremum. This uses a pointwise inequality for each fixed row and an upper envelope that is continuous in the prediction. Only the induced finite transition probabilities and this envelope need to be integrated, even for mutually singular channel laws. The right side is measurable at the starting context.

The resulting inequalities imply that for each running block there exists $(\widehat p_j,B_j)\in\mathcal C_\alpha(R_j)$ satisfying
\begin{equation}\label{eq:major}
  \|\widehat p_j-p_j\|\le e_j,\qquad C_j\preceq B_j+e_j I,\qquad
                     \sum_{j\ {\rm running}}(k_j/d)e_j=o_p(1)
\end{equation}
in the successive limits. Indeed take the distance of $(p_j,C_j)$ to the body enlarged downwards by subtracting arbitrary PSD matrices. This closed convex set has distance given by the maximum positive violation of supporting inequalities over unit tests $(l,U)$ with $U\succeq0$. This follows by nearest-point separation, since any finite upper support requires a PSD direction. For a fixed finite net of tests, the weighted sum of positive violations vanishes in mean. For the remaining error use the mesh of the net times a bounded multiple of $1+\sum(k_j/d)\tr C_j$, tight by the same bound for the identity test and $R_j\succeq cI$. Refine the net. Testing only positive matrix directions is sufficient for domination, and would not by itself show membership in the body.

\subsection{Taking the limits}

We show that for the terminal posterior in~\eqref{eq:context},
\begin{equation}\label{eq:terminal}
  \dist\big(R_{\rm end},\{R:\exists P\in\cE,\ P\preceq R\preceq I\}\big)
                                                     \longrightarrow0
\end{equation}
in probability in the successive limits. We give the compactness argument including stopping, with $c<e^{-T-1}$.

Suppose first that stopping occurs with probability bounded below in these limits. Choose a sequence of meshes and realizations exhibiting stopping with the following properties. The uniform errors in~\eqref{eq:rv} vanish, $\lambda\to0$, $v_0=S_0/d=sI+o(1)$, the sum of absolute cross errors in~\eqref{eq:increments} vanishes and the weighted error in~\eqref{eq:major} vanishes. Such a choice follows from the successive limits of Table~\ref{tab:limits}. The cross errors vanish in dimension at each fixed mesh. The score test controls all reached boundaries directly. The observed counts obey any quotas.

Up to stopping form a continuous polygonal path starting at $I$ with slopes $B_j$ over intervals of length $k_j/d$. Extend constantly after stopping. At each reached boundary it dominates $v_j$ up to uniformly vanishing slack by~\eqref{eq:increments}--\eqref{eq:major}. The slopes are bounded since $R_j\succeq cI$ at running starts. Take a uniformly convergent subsequence with limiting path $v$ and converging stopping times. The discrepancy of $n/d$ from $T$ has vanishing effect. Pass also to weak-* limits of the piecewise constant pairs $(\widehat p_j,B_j)$, extended by zero after stopping, obtaining $(p,\dot v)$.

Before the limiting stop we have $(p(t),\dot v(t))\in\mathcal C_\alpha(v(t)^{-1})$ almost everywhere. In fact along any sequence of running starts tending to $t$, every cluster point of $R_j$ dominates $v(t)^{-1}$ by~\eqref{eq:rv} and the majorant, since $s\to1$. By monotonicity and continuity from Section~\ref{sec:stability}, the representing pairs therefore lie within uniformly vanishing distance of the limiting allowed sets at the same times. Test them against any category prices and any symmetric matrix, now allowing indefinite matrices. Integrate their support inequalities against nonnegative continuous tests supported before the limiting stop and pass to the weak-* limit. A countable dense family suffices.

Thus the limiting $v$ obeys the velocity constraint in~\eqref{eq:control} up to the limiting stopping time $t_0$, and $v(t_0)\preceq e^{t_0}I$. But~\eqref{eq:rv} holds at the first excluded boundary itself. Every cluster point of its residual dominates $e^{-t_0}I$, contradicting exclusion even at $t_0=0$. Stopping has vanishing probability. If~\eqref{eq:terminal} fails, repeat the argument with a fixed positive violation and no stopping. The limits of the proportions now satisfy the required integral constraints, by the realized counts and the weighted proportion error in~\eqref{eq:major}. This produces an endpoint in $\cE$ dominated by a cluster point of $R_{\rm end}$ and proves~\eqref{eq:terminal} by contradiction.
\subsection{Removing the auxiliary data}

For any estimate $f$ let $Q_f$ project onto its columns. At the original terminal context without stopping, $Q_f$ is context-measurable and has rank at most $r$. Hence by~\eqref{eq:rad},
\[
 (\Theta-f)^\top(\Theta-f)/d
    \succeq I-\Theta^\top Q_f\Theta/d
    \succeq I-m^\top m/d-o_p(1)I=R_{\rm end}-o_p(1)I .
\]
No bound on the size of $f$ is needed. This proves~\eqref{eq:errors} by~\eqref{eq:terminal} since the induced response generates exactly the learner's states. Since the event in~\eqref{eq:errors} has no auxiliary parameters, the successive-limit argument proves the ordinary assertion.

For the reader comparison apply~\eqref{eq:entropy0}--\eqref{eq:slide} at the terminal context to $h$ fixed test rows. The averaged divergence on $R=R_{\rm end}\succeq cI$ from drawing the context, the test rows, and then the latents independently with means $m^\top g$ and covariance $R$ is at most
\[
        h\,\E[\1_{\{R\succeq cI\}}(h_*(R)-h_0(C))]
                          +C_T h^2/L_0 .
\]
This vanishes at fixed mesh, and the complement becomes negligible by~\eqref{eq:terminal}. Thus the joint law is approximated in total variation by this conditional Gaussian experiment.

In the latter experiment the latents given the context are iid standard normal, since $m^\top m/d=I-R$. The context can therefore be drawn independently of the latents. At a fixed context, using~\eqref{eq:experiment} with residual $R$, form $q=(I-R)^{1/2}Z_R$ for a single observation in column notation. This is the posterior mean of the latent. Generate its test row by
\[
                 g=m(m^\top m)^\dagger q+P_m w/\sqrt d
\]
with independent standard $w$. This draws exactly the desired joint law even if $I-R$ is singular.

By~\eqref{eq:terminal} choose a pair $(P,\widehat R)$ with $P\in\cE$, $P\preceq\widehat R\preceq I$ and $\|R-\widehat R\|_F=o_p(1)$. Use finite nets on this compact set of pairs with measurable tie breaking. Draw the finite index according to its marginal and use its $P$ for the revealed experiment. Where several indices share this $P$, the simulation kernel resamples the index conditionally on $P$, independently of the observation and latent. Draw the context conditionally on the index. The reader at $P$ can degrade its observation to that at $\widehat R$ by the contraction in Section~\ref{sec:compare}. The joint laws at $\widehat R$ and $R$ differ by vanishing average total variation, by uniform Gaussian continuity for residuals bounded below by $cI$. Apply the actual context kernel for $R,m$ above \emph{after} this comparison, avoiding any continuity requirement on the pseudoinverse. Return the terminal state, tape and simulated rows. This gives the revealed mixture and kernel in Theorem~\ref{th:decision}, taking a diagonal sequence in the auxiliary limits. Together with Section~\ref{sec:writer} this finishes both main proofs.\fin

\section{Quadratic memory for a second-order signal}\label{sec:phase}

We prove sufficiency in Theorem~\ref{th:phase}. It is tempting to store every original row and appeal to a spectral recovery result. Those rows are real, so this alone does not show that $O(d^2)$ \emph{bits} suffice. We give an explicit sufficient constant. For $T\kappa_2>1$ the construction works whenever
\begin{equation}\label{eq:phasebits}
          \liminf_{d\to\infty}\frac{B}{d^2}>
                 \inf_{1/\kappa_2<t\le T}\ \frac t2\log_2\frac{1}{1-1/\sqrt{t\kappa_2}} .
\end{equation}
The infimum concerns this particular construction. We do not know the best constant.

Choose $t\le T$ and $0<\rho_1<1$ with $t\rho_1^4\kappa_2>1$. Use just the first $\min(n,\lfloor td\rfloor)$ examples. There is a finite quantization $Y'$ of the response for which the strict inequality still holds with $\kappa_2$ computed from $Y'$, by $L^2$ approximation of the conditional expectation by simple functions. For an idealized proxy $\widehat g$ let the coordinate pairs $(\sqrt d\,g_j,\sqrt d\,\widehat g_j)$ be independent standard Gaussian pairs of correlation $\rho_1$. Use independent proxy draws conditionally on the original rows. Given a fixed signal on the sphere, the original scalar projection $x$ and the proxy projection $\widehat x$ are standard Gaussian with correlation $\rho_1$. Therefore
\[
      \E[\widehat x^2-1\mid Y']=\rho_1^2\,\E[x^2-1\mid Y'] .
\]
This is a single-index channel even conditional on the whole proxy row, since $x$ given that row and the signal is Gaussian with mean $\rho_1\widehat x$ and variance $1-\rho_1^2$. The effective channel from $\widehat x$ to $Y'$ satisfies the strict spectral inequality of \citet[Theorem 4 of the full version, equations (42)--(46)]{mondelli}. In their notation the sufficient sampling threshold is the reciprocal of the mean square of this conditional expectation. To give the label a density one may add independent uniform jitter on disjoint unit intervals. The quantized symbol, and hence its conditional second moment, is preserved. More explicitly let $h_c=\E[\widehat x^2-1\mid Y'=c]$ on each positive-mass cell and set $D=\E h_{Y'}^2$. Then $tD>1$ and $1+h_c\ge1-\rho_1^2$. Take a unit eigenvector for the largest algebraic eigenvalue of
\[
                       \sum_i\frac{h_{Y'_i}}{\sqrt{tD}+h_{Y'_i}}
                                             \widehat g_i\widehat g_i^\top .
\]
The signed weights are bounded and constant on the jitter intervals. Their maximum is positive and has positive probability because the $h_c$ are centered, nonzero in mean square and finite in number. The jitter need not be generated. The theorem gives absolute correlation bounded away from zero with probability tending to one. For $Y=x^2$ or $|x|$, $\kappa_2=2$. This is the real Gaussian threshold.

It remains to generate the proxy from a finite index. Let $L(g,\widehat g)$ be the likelihood ratio of the desired conditional proxy to its marginal and put $b_0=-\frac12\log(1-\rho_1^2)$. Under the desired joint law write $X_j=\sqrt d\,g_j$ and
$W_j=\sqrt d\,\widehat g_j=\rho_1 X_j+\sqrt{1-\rho_1^2}\,Z_j$, with $X_j,Z_j$ independent standard normals. Then
\[
 \log L=d b_0+\tfrac12\sum_{j=1}^d(W_j^2-Z_j^2).
\]
The centered summands are independent across coordinates and have finite exponential moments near zero. Thus for fixed $\epsilon>0$ the probability of $L>M=\exp(d(b_0+\epsilon))$ is at most $e^{-c_\epsilon d}$ for some $c_\epsilon>0$.

On the public tape take a fresh list of $N=\lceil e^{d(b_0+2\epsilon)}\rceil$ independent marginal proxies at each date and independent uniform coins. Accept the first successful candidate, with acceptance probability $\min(1,L/M)$ on each trial. Use a fixed fallback if all trials fail.

\lead{Error for a whole list.}
Fix the original row and write $\nu$ for the marginal proxy law. Given an event $A$ for the proxy, put
\[
 x=\int_A L\,\dd\nu,\quad
 p=\int\frac{\min(L,M)}M\,\dd\nu,\quad
 q=\int_A\frac{\min(L,M)}M\,\dd\nu,\quad
 r_0=1-Mp .
\]
The probability $f_j$ of returning a proxy in $A$ with $j$ trials satisfies $f_{j+1}=q+(1-p)f_j$, starting at the fallback probability.
Since $0\le x-Mq\le r_0$ and $0\le q\le p$, the identity
$q-px=q r_0-p(x-Mq)$ yields $|q-px|\le p r_0$. Induction gives
\begin{equation}\label{eq:proxyerror}
 |f_N-x|\le r_0+(1-p)^N\le 3r_0+\exp(-N/(2M)).
\end{equation}
Indeed $p\ge1/(2M)$ when $r_0\le1/2$, and $2r_0$ covers the failure probability otherwise. Averaging $r_0$ costs at most the desired-law probability of $L>M$.

Condition first on the signal and all original examples. Replacing one ideal proxy by the corresponding list output adds at most the expected conditional error in~\eqref{eq:proxyerror} to joint total variation. To see this, apply the bound to each section of a joint event at the old history, then use the old total variation bound on the conditional event probability in $[0,1]$. The independent lists have no effect on the marginal of the original examples. The total error after $O(d)$ replacements is therefore at most
\[
 O(d)\big(3e^{-c_\epsilon d}+\exp(-e^{d\epsilon}/2)\big)=o(1).
\]
This comparison averages over the tape. The spectral estimator uses only the reconstructed proxies and quantized labels, so its success probability transfers.

Store only the indices, quantized responses and a failure symbol. At the end reconstruct the proxies using the tape and compute the spectral estimate. This is a valid one-pass algorithm in the stated model, albeit with exponential search in this proof. Its bit count per used row is at most $d(b_0+2\epsilon)/\log 2+O(1)$. Taking the strict parameter choices arbitrarily close to the boundary proves~\eqref{eq:phasebits}. Combined with the necessity proof after Theorem~\ref{th:phase}, this gives the claimed order. \fin

\section{Verification and reproducibility}\label{sec:checks}

The proofs above are mathematical arguments with partial formal verification.
The \href{https://github.com/joshnunley/one-pass-learning/tree/v1.0.0}{companion} contains Lean sources, a build script, records of the compiler
and axiom checks, and a guide matching the formal statements to the paper.

\lead{Which implications are checked?}
The decision results use two hypotheses about the streaming model, corresponding
to the two simulations in Theorem~\ref{th:decision}. The development proves the
passage to optimal risks and to shared-state regret under the assumptions
specified in the guide. It also checks the scalar precision calculation,
the terminal variation and trace argument for the universal threshold, and
the two signed tests for inaccessible directions.

On the constructive side, the checks include the finite cyclic allocation, the
bit bound for its encoding, the target drift identities and a matrix factor
estimate used at changes of rank. In the converse, they include the spectral
threshold, the finite-mixture smoothing argument and the weighted entropy summation through~\eqref{eq:finitecharge},
the change of measure for a selected list, and the construction of a simulator
from conditional bounds and residual control. In Section~\ref{sec:phase}
the checks include the likelihood truncation bound~\eqref{eq:proxyerror}
and the accumulation of conditional errors.

The paper supplies the statistical inputs to these implications. They include
the conditional score identities and trajectory tracking for the writer,
the posterior and block information estimates, the comparison with the true
adaptive stream and the limiting control argument. The proofs of the general
simulations, as well as the applications to measurement design and active
learning, therefore still require the text.

\lead{Numerical illustrations.}
The programs reproduce Figure~\ref{fig:flip} and Table~\ref{tab:stream}.
They check the displayed data and quantify finite-size effects. No inequality
in a proof takes a simulation or numerical quadrature as a premise.

\lead{Contributions.}
Joshua Nunley directed the research program. OpenAI Codex contributed to the
mathematical arguments, proofs, numerical programs, writing and technical
reviews. Codex (GPT-6) developed the accompanying Lean proofs and helped
prepare this version, including Corollary~\ref{cor:shared}. The automated
reviews do not constitute independent human verification.


\begin{thebibliography}{43}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[{acprk}(2026)]{acprk}
{acprk}.
\newblock {Leading constant for the memory--sample tradeoff in noiseless
  Gaussian regression}.
\newblock \href{https://github.com/acprk/memory-sample-leading-constant}{Online
  note and independent checks}, Theorem 2 and Corollary 4, accessed December
  19, 2026.

\bibitem[Arnaboldi et~al.(2024)Arnaboldi, Dandi, Krzakala, Pesce, and
  Stephan]{arnaboldi}
Luca Arnaboldi, Yatin Dandi, Florent Krzakala, Luca Pesce, and Ludovic Stephan.
\newblock Repetita iuvant: Data repetition allows {SGD} to learn
  high-dimensional multi-index functions.
\newblock \href{https://arxiv.org/abs/2405.15459}{arXiv:2405.15459}, 2024.

\bibitem[Balcan and Long(2013)]{balcan}
Maria-Florina Balcan and Phil Long.
\newblock Active and passive learning of linear separators under log-concave
  distributions.
\newblock In \emph{Conference on Learning Theory}, volume~30 of
  \emph{Proceedings of Machine Learning Research}, pages 288--316, 2013.

\bibitem[Baraniuk et~al.(2014)Baraniuk, Foucart, Needell, Plan, and
  Wootters]{baraniuk}
Richard Baraniuk, Simon Foucart, Deanna Needell, Yaniv Plan, and Mary Wootters.
\newblock Exponential decay of reconstruction error from binary measurements of
  sparse signals.
\newblock \href{https://arxiv.org/abs/1407.8246}{arXiv:1407.8246}, 2014.

\bibitem[{Ben Arous} et~al.(2021){Ben Arous}, Gheissari, and
  Jagannath]{benarous}
G{\'e}rard {Ben Arous}, Reza Gheissari, and Aukosh Jagannath.
\newblock Online stochastic gradient descent on non-convex losses from
  high-dimensional inference.
\newblock \emph{Journal of Machine Learning Research}, 22\penalty0
  (106):\penalty0 1--51, 2021.

\bibitem[Bhatia et~al.(2017)Bhatia, Jain, and Lim]{bures}
Rajendra Bhatia, Tanvi Jain, and Yongdo Lim.
\newblock On the {Bures--Wasserstein} distance between positive definite
  matrices.
\newblock \href{https://arxiv.org/abs/1712.01504}{arXiv:1712.01504}, 2017.

\bibitem[Blackwell(1953)]{blackwell}
David Blackwell.
\newblock Equivalent comparisons of experiments.
\newblock \emph{Annals of Mathematical Statistics}, 24:\penalty0 265--272,
  1953.
\newblock \doi{10.1214/aoms/1177729032}.

\bibitem[Bui et~al.(2026)Bui, Huang, and Ying]{bui}
Ngoc Bui, Tinglin Huang, and Rex Ying.
\newblock {Kalman Delta Networks}: Uncertainty-aware associative memory.
\newblock \href{https://arxiv.org/abs/2609.07816}{arXiv:2609.07816}, 2026.

\bibitem[Cui et~al.(2026)Cui, Mignacco, and Mori]{cui}
Hugo Cui, Francesca Mignacco, and Francesco Mori.
\newblock Towards optimal selection schedules for online active learning.
\newblock \href{https://arxiv.org/abs/2610.23477}{arXiv:2610.23477}, 2026.

\bibitem[Dagan et~al.(2019)Dagan, Kur, and Shamir]{dagan}
Yuval Dagan, Gil Kur, and Ohad Shamir.
\newblock Space lower bounds for linear prediction in the streaming model.
\newblock In \emph{Conference on Learning Theory}, volume~99 of
  \emph{Proceedings of Machine Learning Research}, pages 929--954, 2019.

\bibitem[Damian et~al.(2024)Damian, Pillaud-Vivien, Lee, and Bruna]{damian}
Alex Damian, Loucas Pillaud-Vivien, Jason~D. Lee, and Joan Bruna.
\newblock Computational-statistical gaps in {Gaussian} single-index models.
\newblock \href{https://arxiv.org/abs/2403.05529}{arXiv:2403.05529}, 2024.

\bibitem[Damian et~al.(2025)Damian, Lee, and Bruna]{leap}
Alex Damian, Jason~D. Lee, and Joan Bruna.
\newblock The generative leap: Sharp sample complexity for efficiently learning
  {Gaussian} multi-index models.
\newblock \href{https://arxiv.org/abs/2506.05500}{arXiv:2506.05500}, 2025.

\bibitem[Dasgupta et~al.(2009)Dasgupta, Kalai, and Monteleoni]{dasgupta}
Sanjoy Dasgupta, Adam~Tauman Kalai, and Claire Monteleoni.
\newblock Analysis of perceptron-based active learning.
\newblock \emph{Journal of Machine Learning Research}, 10\penalty0
  (11):\penalty0 281--299, 2009.

\bibitem[Dowling et~al.(2026)Dowling, Jeon, Savin, and Park]{dowling}
Matthew Dowling, Hyungju Jeon, Cristina Savin, and Il~Memming Park.
\newblock Memory by design: {Bayesian} layers for sequence modeling.
\newblock \href{https://arxiv.org/abs/2605.31163}{arXiv:2605.31163}, 2026.

\bibitem[Gou and Long(2026)]{gou}
Yutong Gou and Cheng Long.
\newblock The optimal three-point quantizer of the standard {Gaussian}.
\newblock \href{https://arxiv.org/abs/2611.36858}{arXiv:2611.36858}, 2026.

\bibitem[ichi Inoue et~al.(1997{\natexlab{a}})ichi Inoue, Nishimori, and
  Kabashima]{inouepassive}
Jun ichi Inoue, Hidetoshi Nishimori, and Yoshiyuki Kabashima.
\newblock Generalization ability of a perceptron with non-monotonic transfer
  function.
\newblock
  \href{https://arxiv.org/abs/cond-mat/9705190}{arXiv:cond-mat/9705190},
  1997{\natexlab{a}}.

\bibitem[ichi Inoue et~al.(1997{\natexlab{b}})ichi Inoue, Nishimori, and
  Kabashima]{inouequery}
Jun ichi Inoue, Hidetoshi Nishimori, and Yoshiyuki Kabashima.
\newblock On-line learning of non-monotonic rules by simple perceptron.
\newblock
  \href{https://arxiv.org/abs/cond-mat/9703020}{arXiv:cond-mat/9703020},
  1997{\natexlab{b}}.

\bibitem[Jandhyala(2026)]{jandhyala}
Vamshi Jandhyala.
\newblock The regular tetrahedron is the optimal four-point quantiser of the
  standard {Gaussian} in $\mathbb{R}^3$.
\newblock \href{https://hexagonmath.org/2612.02577v1}{Hexagon 2612.02577v1},
  2026.
\newblock Contributing author.

\bibitem[Kamilov et~al.(2012)Kamilov, Bourquard, Amini, and Unser]{kamilov}
Ulugbek Kamilov, Aur{\'e}lien Bourquard, Arash Amini, and Michael Unser.
\newblock One-bit measurements with adaptive thresholds.
\newblock \emph{IEEE Signal Processing Letters}, 19\penalty0 (10):\penalty0
  607--610, 2012.
\newblock \doi{10.1109/LSP.2012.2209640}.

\bibitem[Kinouchi and Caticha(1992)]{kinouchi}
Osame Kinouchi and Nestor Caticha.
\newblock Optimal generalization in perceptions.
\newblock \emph{Journal of Physics A: Mathematical and General}, 25\penalty0
  (23):\penalty0 6243--6250, 1992.
\newblock \doi{10.1088/0305-4470/25/23/020}.

\bibitem[Krzakala et~al.(2026)Krzakala, Mergny, and Piccolo]{spectral}
Florent Krzakala, Pierre Mergny, and Vanessa Piccolo.
\newblock Spectral phase transitions in {Gaussian} multi-index models.
\newblock \href{https://arxiv.org/abs/2608.12183}{arXiv:2608.12183}, 2026.

\bibitem[Manoel et~al.(2017)Manoel, Krzakala, Tramel, and
  Zdeborov{\'a}]{manoel}
Andre Manoel, Florent Krzakala, Eric~W. Tramel, and Lenka Zdeborov{\'a}.
\newblock Streaming {Bayesian} inference: Theoretical limits and mini-batch
  approximate message-passing.
\newblock In \emph{Allerton Conference on Communication, Control, and
  Computing}, pages 1048--1055, 2017.
\newblock \href{https://arxiv.org/abs/1706.00705}{Full version}.

\bibitem[Mignacco and Mori(2025)]{mignacco}
Francesca Mignacco and Francesco Mori.
\newblock A statistical physics framework for optimal learning.
\newblock \href{https://arxiv.org/abs/2507.07907}{arXiv:2507.07907}, 2025.

\bibitem[Mondelli and Montanari(2018)]{mondelli}
Marco Mondelli and Andrea Montanari.
\newblock Fundamental limits of weak recovery with applications to phase
  retrieval.
\newblock In \emph{Conference on Learning Theory}, volume~75 of
  \emph{Proceedings of Machine Learning Research}, pages 1445--1450, 2018.
\newblock \href{https://arxiv.org/abs/1708.05932}{Full version,
  arXiv:1708.05932}.

\bibitem[Mori et~al.(2025)Mori, {Sarao Mannelli}, and Mignacco]{mori}
Francesco Mori, Stefano {Sarao Mannelli}, and Francesca Mignacco.
\newblock Optimal protocols for continual learning via statistical physics and
  control theory.
\newblock In \emph{International Conference on Learning Representations}, 2025.
\newblock \href{https://arxiv.org/abs/2409.18061}{arXiv:2409.18061}.

\bibitem[Msechu et~al.(2008)Msechu, Roumeliotis, Ribeiro, and
  Giannakis]{msechu}
Eric~J. Msechu, Stergios~I. Roumeliotis, Alejandro Ribeiro, and Georgios~B.
  Giannakis.
\newblock Decentralized quantized {Kalman} filtering with scalable
  communication cost.
\newblock \emph{IEEE Transactions on Signal Processing}, 56\penalty0
  (8):\penalty0 3727--3741, 2008.
\newblock \doi{10.1109/TSP.2008.925931}.

\bibitem[{OpenAI}(2026{\natexlab{a}})]{positivecap}
{OpenAI}.
\newblock Projection moments, positive cap domination, and {Riesz} estimates on
  the sphere.
\newblock
  \href{https://github.com/openai/math/tree/main/preprints/Projection-moments-positive-cap-domination-and-Riesz-estimates-on-the-sphere-September-27-2026}{Preprint,
  September 27}, 2026{\natexlab{a}}.

\bibitem[{OpenAI}(2026{\natexlab{b}})]{precision}
{OpenAI}.
\newblock Memory and precision in noiseless {Gaussian} regression.
\newblock
  \href{https://github.com/openai/math/tree/main/preprints/Memory-and-precision-in-noiseless-Gaussian-regression-September-27-2026}{Preprint,
  September 27}, 2026{\natexlab{b}}.

\bibitem[{OpenAI}(2026{\natexlab{c}})]{replacing}
{OpenAI}.
\newblock Replacing {Gaussian} observations in memory-constrained inference.
\newblock
  \href{https://github.com/openai/math/tree/main/preprints/Replacing-Gaussian-observations-in-memory-constrained-inference-September-27-2026}{Preprint,
  September 27}, 2026{\natexlab{c}}.

\bibitem[{OpenAI}(2026{\natexlab{d}})]{replicas}
{OpenAI}.
\newblock Posterior replicas and conditional information in {Gaussian}
  regression.
\newblock
  \href{https://github.com/openai/math/tree/main/preprints/Posterior-replicas-and-conditional-information-in-Gaussian-regression-September-27-2026}{Preprint,
  September 27}, 2026{\natexlab{d}}.

\bibitem[{OpenAI}(2026{\natexlab{e}})]{subsphere}
{OpenAI}.
\newblock Subsphere methods for memory-sample lower bounds in noiseless
  {Gaussian} regression.
\newblock
  \href{https://github.com/openai/math/tree/main/preprints/Subsphere-methods-for-memory-sample-lower-bounds-in-noiseless-Gaussian-regression-September-27-2026}{Preprint,
  September 27}, 2026{\natexlab{e}}.

\bibitem[Opper(1999)]{opper}
Manfred Opper.
\newblock A {Bayesian} approach to on-line learning.
\newblock In David Saad, editor, \emph{On-Line Learning in Neural Networks},
  pages 363--378. Cambridge University Press, 1999.
\newblock \doi{10.1017/CBO9780511569920.017}.

\bibitem[Ribeiro et~al.(2006)Ribeiro, Giannakis, and Roumeliotis]{ribeiro}
Alejandro Ribeiro, Georgios~B. Giannakis, and Stergios~I. Roumeliotis.
\newblock {SOI-KF}: Distributed {Kalman} filtering with low-cost communications
  using the sign of innovations.
\newblock \emph{IEEE Transactions on Signal Processing}, 54\penalty0
  (12):\penalty0 4782--4795, 2006.
\newblock \doi{10.1109/TSP.2006.882059}.

\bibitem[Saglietti et~al.(2021)Saglietti, {Sarao Mannelli}, and
  Saxe]{saglietti}
Luca Saglietti, Stefano {Sarao Mannelli}, and Andrew Saxe.
\newblock An analytical theory of curriculum learning in teacher-student
  networks.
\newblock \href{https://arxiv.org/abs/2106.08068}{arXiv:2106.08068}, 2021.

\bibitem[Sharan et~al.(2019)Sharan, Sidford, and Valiant]{sharan}
Vatsal Sharan, Aaron Sidford, and Gregory Valiant.
\newblock Memory-sample tradeoffs for linear regression with small error.
\newblock \href{https://arxiv.org/abs/1904.08544}{arXiv:1904.08544}, 2019.

\bibitem[Silverman and Balser(1954)]{wagner}
R.~Silverman and M.~Balser.
\newblock Coding for constant-data-rate systems.
\newblock \emph{Transactions of the IRE Professional Group on Information
  Theory}, 4:\penalty0 50--63, 1954.

\bibitem[Solla and Winther(1999)]{solla}
Sara Solla and Ole Winther.
\newblock Optimal perceptron learning: An on-line {Bayesian} approach.
\newblock In David Saad, editor, \emph{On-Line Learning in Neural Networks},
  pages 379--398. Cambridge University Press, 1999.
\newblock \doi{10.1017/CBO9780511569920.018}.

\bibitem[Talagrand(1996)]{talagrand}
Michel Talagrand.
\newblock Transportation cost for {Gaussian} and other product measures.
\newblock \emph{Geometric and Functional Analysis}, 6:\penalty0 587--600, 1996.
\newblock \doi{10.1007/BF02249265}.

\bibitem[Tan and Vershynin(2023)]{tan}
Yan~Shuo Tan and Roman Vershynin.
\newblock Online stochastic gradient descent with arbitrary initialization
  solves non-smooth, non-convex phase retrieval.
\newblock \emph{Journal of Machine Learning Research}, 24\penalty0
  (58):\penalty0 1--47, 2023.

\bibitem[Tanaka(2026)]{tanaka}
Toru Tanaka.
\newblock Tarpey's {Gaussian} simplex conjecture in every dimension.
\newblock \href{https://hexagonmath.org/2612.03848v1}{Hexagon 2612.03848v1,
  December 18}, 2026.
\newblock Sponsor and submitter.

\bibitem[Troiani et~al.(2024)Troiani, Dandi, Defilippis, Zdeborov{\'a},
  Loureiro, and Krzakala]{troiani}
Emanuele Troiani, Yatin Dandi, Leonardo Defilippis, Lenka Zdeborov{\'a}, Bruno
  Loureiro, and Florent Krzakala.
\newblock Fundamental computational limits of weak learnability in
  high-dimensional multi-index models.
\newblock \href{https://arxiv.org/abs/2405.15480}{arXiv:2405.15480}, 2024.

\bibitem[Wu et~al.(2026)Wu, Wang, and Deng]{wu}
Zeyu Wu, Zihao Wang, and Minghua Deng.
\newblock The cost of working memory in streaming mean estimation.
\newblock \href{https://arxiv.org/abs/2610.39540}{arXiv:2610.39540}, 2026.

\bibitem[Zhou et~al.(2017)Zhou, Tan, and Motani]{zhou}
Lin Zhou, Vincent Y.~F. Tan, and Mehul Motani.
\newblock Refined asymptotics for rate-distortion using {Gaussian} codebooks
  for arbitrary sources.
\newblock \href{https://arxiv.org/abs/1708.04778}{arXiv:1708.04778}, 2017.

\end{thebibliography}
\end{document}